\documentclass[10pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\ifdefined\XeTeXversion\else\usepackage[utf8]{inputenc}\fi
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{cite}
\usepackage{enumerate}
\usepackage[expansion=false]{microtype}
\usepackage[
colorlinks=true,
linkcolor=blue,
citecolor=blue,
urlcolor=blue,
]{hyperref}

\AtBeginDocument{\lefthyphenmin=3\relax\righthyphenmin=3\relax}
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\theoremstyle{definition}
\newtheorem{sourceproblem}{Problem}

\theoremstyle{plain}
\makeatletter
\@ifundefined{subjclassname@2020}{\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\makeatother

\hypersetup{pdftitle={Hereditary approximation, the Lidskii trace formula and Hilbertian structure in Banach spaces},
 pdfauthor={Kairui Tong, Longfa Sun, Gang Cai}}
\calclayout

\newcommand{\N}{\mathbb N}
\newcommand{\U}{\mathcal U}
\newcommand{\F}{\mathcal F}
\newcommand{\A}{\operatorname{Alg}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Id}{I}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\calK}{\mathcal K}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\title[Hereditary approximation, traces and Hilbertian structure]{Hereditary approximation, the Lidskii trace formula and Hilbertian structure in Banach spaces}
\author[K. Tong]{Kairui Tong}
\address[K. Tong]{School of Mathematics and Physics, North China Electric Power University, \mbox{Baoding} 071003, China}
\email{tongrui2006517@gmail.com}
\author[L. Sun]{Longfa Sun}
\address[L. Sun]{Hebei Key Laboratory of Physics and Energy Technology, School of Mathematics and Physics, North China Electric Power University, Baoding 071003, China}
\email{sun.longfa@ncepu.edu.cn}
\author[G. Cai]{Gang Cai}
\address[G. Cai]{School of Mathematical Sciences, Chongqing Normal University, Chongqing 401331, China}
\email{caigang-aaaa@163.com}

\thanks{
This work is supported by the National Natural Science Foundation of China (Grant No. 12571141),
the Natural Science Foundation of Chongqing (Grant No. CSTB2026NSCQ-GPX308), and the Fundamental Research Funds for the Central Universities (Grant No. 2025MS178).}

\date{}
\begin{document}

\begin{abstract}
In this paper, we answer seven questions of Johnson and Szankowski and one of Johnson concerning approximation properties, the Lidskii trace formula and Hilbertian structure in Banach spaces.

We first construct a separable reflexive Banach space $X$ with a \mbox{$1$-symmetric} basis and the hereditary approximation property (HAP) such that a quotient $Q$ of $X$ and its dual $Q^*$ both fail the approximation property. Moreover, $X$ admits a nuclear operator $T$ satisfying
\[
 T^2=0,\qquad \tr T=1.
\]

We also give an explicit growth condition on the local Euclidean distances of a Banach space $E$ along a subsequence that ensures the Lidskii trace formula on every subquotient of $E$ or $E^*$. This yields a Lidskii space with a symmetric basis that is not asymptotically Hilbertian. Together, our constructions establish the strict inclusions
\[
 \{\Gamma\text{-spaces}\}\subsetneq
 \{\text{Lidskii spaces}\}\subsetneq
 \{\text{spaces with the HAP}\}.
\]

Let $G_n(X)$ denote the supremum of $|\det[f_i(x_j)]_{i,j=1}^n|$ over $x_j\in B_X$ and $f_i\in B_{X^*}$. We show that $G_n(X)\le n$ for all sufficiently large $n$ forces $X$ to be isomorphic to a Hilbert space, whereas $G_n(X)^{1/n}\to1$ does not.

Finally, we obtain quantitative rank estimates for finite-rank projections on complementably asymptotically Hilbertian spaces. In particular, polynomial bounds on the codimensions of the witnessing subspaces yield polynomial rank bounds. We also deduce that an asymptotically Hilbertian space need not be complementably asymptotically Hilbertian.
\end{abstract}
\maketitle
\vspace{-2.15\baselineskip}
\setcounter{tocdepth}{2}
{\small\tableofcontents\par}

\section{Introduction}\label{s-intro}
All Banach spaces in this paper are complex unless explicitly stated otherwise, and all operators are linear over the underlying scalar field.
\subsection{Approximation properties and quotients}
A Banach space $X$ has the \emph{approximation property} (AP) if for every compact set $K\subseteq X$ and every $\varepsilon>0$ there is a bounded finite-rank operator $S:X\to X$ such that
\[
 \sup_{x\in K}\|Sx-x\|<\varepsilon.
\]
If one can always choose $S$ with $\|S\|\le\lambda$ for a fixed $\lambda\ge1$, then $X$ has the \emph{bounded approximation property} (BAP). For $\lambda=1$ this is the \emph{metric approximation property} (MAP). On reflexive spaces the AP and the MAP are equivalent by Grothendieck's Theorem~\cite[Corollary to Theorem~9]{Groth52}.

The AP need not pass to closed subspaces. We say that $X$ has the \emph{hereditary approximation property} (HAP) if every closed subspace $Y\subseteq X$ has the AP. The approximants on $Y$ may then be chosen independently of those on $X$. For a fixed closed subspace $Y$ of a space $X$ with the HAP, can we approximate the identity on $X$ uniformly on compact sets by finite-rank operators that leave $Y$ invariant? Such operators restrict to finite-rank operators on $Y$ and induce finite-rank operators on $X/Y$.

Traces of nuclear operators provide a way to detect when simultaneous approximation fails. An operator $T$ on $X$ is \emph{nuclear} if there are $x_j\in X$ and $f_j\in X^*$ such that
\[
 Tx=\sum_j f_j(x)x_j\quad(x\in X),\quad \sum_j\|x_j\|\|f_j\|<\infty.
\]
Grothendieck~\cite{Groth52} proved that if $X$ has the AP, then the trace
\[
 \tr_X T=\sum_j f_j(x_j)
\]
is independent of the representation. When do the eigenvalues of $T$ determine this sum?

Lidskii~\cite{Lidskii} proved that on a Hilbert space the trace of a trace-class operator equals the sum of its eigenvalues, counted with algebraic multiplicity. By the Johnson--K\"onig--Maurey--Retherford Theorem~\cite[Theorem~3.11]{JKMR}, a Banach space on which every nuclear operator has absolutely summable eigenvalues is already isomorphic to a Hilbert space. We therefore impose absolute summability on the individual operator. Following Johnson and Szankowski~\cite{JS14}, we call $X$ a \emph{Lidskii space} if it has the AP and every nuclear operator $T$ on $X$ with absolutely summable eigenvalues satisfies
\begin{equation}\label{trace-eq}
                     \tr T=\sum_j\lambda_j(T).
\end{equation}
Here and below we list the nonzero eigenvalues with algebraic multiplicity. For spectral estimates under additional assumptions on the nuclear representation, see Reinov~\cite{Reinov}.

The link between quotients and traces is particularly simple for an operator $T$ with $T^2=0$. All its eigenvalues vanish, so~\eqref{trace-eq} requires $\tr T=0$. We shall see how a quotient without the AP leads to such an operator with trace one.

We address seven questions of Johnson and Szankowski and one of Johnson. We retain the original question numbers in the headings of Problems~\ref{prob-quot-ap}--\ref{prob-cah}. We begin with two questions of Johnson and Szankowski~\cite[Section~5]{JS12}.

\begin{sourceproblem}[Johnson and Szankowski~\cite{JS12}, 2012, Question~2]\label{prob-quot-ap}
If $X$ has the HAP, must every quotient of $X$ have the AP?
\end{sourceproblem}

\begin{sourceproblem}[Johnson and Szankowski~\cite{JS12}, 2012, Question~10]\label{prob-quot-hap}
If $X$ has the HAP, must every quotient of $X$ have the HAP?
\end{sourceproblem}

As assertions about all spaces with the HAP, these two statements are equivalent. Indeed, assume an affirmative answer to Problem~\ref{prob-quot-ap}. If $X$ has the HAP and $q:X\to X/Y$ is the quotient map, each closed subspace $F$ of $X/Y$ is isometric to $q^{-1}(F)/Y$. Since $q^{-1}(F)$ inherits the HAP, the assumption gives the AP for $F$. The reverse implication follows by taking $F=X/Y$.

An operator on $X$ induces an operator on $X/Y$ precisely when it leaves $Y$ invariant. Accordingly, a pair $(X,Y)$, with $Y$ a closed subspace of $X$, has the \emph{approximation property} if for every compact set $K\subseteq X$ and every $\varepsilon>0$ there is a bounded finite-rank operator $S:X\to X$ such that
\[
 S(Y)\subseteq Y,\quad \sup_{x\in K}\|Sx-x\|<\varepsilon.
\]
Following Johnson~\cite{J17}, we say that $X$ is \emph{jointly HAP} if $(X,Y)$ has the AP for every closed subspace $Y\subseteq X$. Restricting the approximants to $Y$ shows that every jointly HAP space has the HAP. Johnson asked about the converse.

\begin{sourceproblem}[Johnson~\cite{J17}, 2017, Question~3]\label{prob-joint}
Is every Banach space with the HAP jointly HAP?
\end{sourceproblem}

Johnson and Szankowski~\cite{JS12} proved that every Lidskii space has the HAP and asked whether the converse holds. The question reappears in~\cite[Question~3]{JS14} and~\cite[Question~4]{J17}.

\begin{sourceproblem}[Johnson and Szankowski~\cite{JS12}, 2012, Question~6]\label{prob-hap}
Is every Banach space with the HAP a Lidskii space?
\end{sourceproblem}

The link between these questions is a lifting argument of Johnson~\cite{J11}. Suppose that $X$ has the AP and let $q:X\to Q=X/Y$ be the quotient map. If $Q$ fails the AP, the zero operator on $Q$ has a nuclear representation with diagonal sum one. Lifting its vectors to $X$ produces a nuclear map $A:Q\to X$ for which $qA=0$ and $\tr_X(Aq)=1$. Proposition~\ref{factor} establishes the converse. The difficulty is to realize these identities on a space with the HAP.

\begin{theorem}\label{main}
There exist a separable reflexive complex Banach space $X$ with the HAP and a $1$-symmetric basis, a closed subspace $Y\subseteq X$ and a nuclear operator $A:X/Y\to X$ with the following properties. For $Q=X/Y$ and the quotient map $q:X\to Q$, we have
\begin{equation}\label{factor-eq}
            qA=0,\quad \tr_X(Aq)=1,\quad \ker(Aq)=Y.
\end{equation}
Consequently $Q$ and $Q^*$ both fail the AP. On $X$ the nuclear operator $T=Aq$ satisfies $T^2=0$ and $\tr_X T=1$.
\end{theorem}

Theorem~\ref{main} answers Problems~\ref{prob-quot-ap} and~\ref{prob-quot-hap} in the negative, since $Q$ fails even the AP. Both answers remain negative over $\R$ by Remark~\ref{real-quotients}. By Proposition~\ref{factor}, the pair $(X,Y)$ fails the AP, so the answer to Problem~\ref{prob-joint} is also negative. Since $T^2=0$, the operator $T$ has no nonzero eigenvalues. Hence
\[
 \sum_j\lambda_j(T)=0\ne1=\tr_X T.
\]
This answers Problem~\ref{prob-hap} in the negative.

For real $\ell_p$ with $1<p<2$, Szankowski~\cite[Section~2]{Sz09} obtained a subspace $Y$ isomorphic to $\ell_p$ such that $\ell_p/Y$ and its dual fail the AP. For $2<p<\infty$, Cai and Sun~\cite[Theorem~1.2]{CS26} constructed a subspace $Y$ of $\ell_p$ isomorphic to $\ell_p$ such that both $\ell_p/Y$ and its dual fail the AP. In Theorem~\ref{main} the ambient space has the AP on \emph{every} closed subspace.

The requirement that $A:Q\to X$ be nuclear is essential to the conclusion about $Q$. When $X$ has the AP, Figiel and Johnson~\cite[Theorem~2.2]{FJ15} proved that $(X,Y)$ has the AP if and only if $\tr_X T=0$ for every nuclear $T:X\to X$ with $T(X)\subseteq Y$ and $T|_Y=0$. Cai and Sun~\cite[Theorem~1.1 and Proposition~3.5]{CS26} constructed an example in which $X$, $Y$ and $X/Y$ all have the MAP and such a $T$ has trace one. By Proposition~\ref{factor}, the induced map $X/Y\to X$ in that example cannot be nuclear. As Johnson~\cite{J17} observed, it follows from the Figiel--Johnson Theorem that a space with the AP is jointly HAP if and only if every square-zero nuclear operator on it has trace zero.

A single sequence of weights in Section~\ref{bands} controls both sides of the construction. On $X$ the weights give bounds for truncations of a singular value expansion, which we use to prove the HAP. On $X^*$ they make the row norms of a block matrix summable. We build the matrix by adapting the Enflo--Davie construction~\cite{Enflo,Davie} in the form used by Casazza, Garc\'ia and Johnson~\cite[Section~2]{CGJ} and Szankowski~\cite[(1)]{Sz09}. Each row annihilates $Y$ and so defines a functional of the same norm on $Q$. These functionals give a nuclear representation of $A$.

\subsection{The Lidskii trace formula}
We now ask what local geometric assumptions ensure the trace formula. For isomorphic Banach spaces $E$ and $F$, let $d(E,F)$ denote their Banach--Mazur distance, the infimum of $\|U\|\|U^{-1}\|$ over all isomorphisms $U$ from $E$ onto $F$. Define the local Euclidean distances of $X$ by
\begin{equation}\label{dn-def}
 d_n(X)=\sup_{\substack{E\subseteq X\\1\le\dim E\le n}}
                d(E,\ell_2^{\dim E}).
\end{equation}

For the space $X$ in Theorem~\ref{main}, Proposition~\ref{fast} implies
\[
 \lim_{n\to\infty}\frac{d_n(X)}{\log n}=\infty.
\]
This raises the question of how slowly $d_n(X)$ can grow when the trace formula fails.

Under a slow growth assumption on $d_n(X)$, Johnson and Szankowski~\cite[Theorem~2.1]{JS12} obtained the uniform approximation property for all subspaces of $X$, with common rank bounds. Johnson~\cite{J17} later announced that sufficiently slow growth also implies that $X$ is jointly HAP.

For the trace formula one must preserve an entire chain of subspaces simultaneously. A \emph{nest} is a family of closed subspaces totally ordered by inclusion. By the Figiel--Johnson Theorem~\cite[Theorem~3.2]{FJ}, a space with the AP is a Lidskii space if and only if, for each nest, the identity can be approximated uniformly on compact sets by finite-rank operators leaving every member of the nest invariant.

Johnson and Szankowski~\cite[Section~6]{JS14} asked whether slow growth suffices for the trace formula. Johnson~\cite[Question~5]{J17} later posed the same question.

\begin{sourceproblem}[Johnson and Szankowski~\cite{JS14}, 2014, Question~5]\label{prob-trace}
If $d_n(X)$ tends to infinity sufficiently slowly, must $X$ be a Lidskii space?
\end{sourceproblem}

We shall also consider \emph{subquotients} of $X$ and $X^*$. By a subquotient of $X$ we mean a space $W/Y$ with $Y\subseteq W\subseteq X$ closed. We allow $W=X$ and $Y=\{0\}$.

Guo, L.~Sun and Y.~Sun~\cite[Theorem~1.1]{GSS26} constructed a space $X$ for which both $d_n(X)$ and $d_n(X^*)$ tend to infinity as slowly as prescribed. Neither $X$ nor $X^*$ admits a finite-dimensional decomposition, yet all their subquotients have the MAP and, for each $\lambda>1$, the $\lambda$-uniform approximation property with a common rank bound. We seek a growth condition on $d_n(X)$ alone that ensures the trace formula on every subquotient of $X$ or $X^*$.

Set $T_0=2$ and $T_{k+1}=2^{T_k}$ for $k\ge0$. Define
\begin{equation}\label{tower-rate}
 L(n)=\min\{k\ge0:n\le T_k\},\qquad
 h(n)=\lfloor\log_2(2+L(n))\rfloor .
\end{equation}
Thus $L(n)$ counts the successive base-two logarithms needed to reach a value at most $2$. Both $L$ and $h$ are nondecreasing and tend to infinity.

\begin{theorem}\label{trace-main}
Let $h$ be given by~\eqref{tower-rate}. If a complex Banach space $X$ satisfies
\[
                 \liminf_{n\to\infty}\frac{d_n(X)}{h(n)}<\infty,
\]
then every subquotient $Z$ of $X$ or $X^*$ is a Lidskii space. In particular, $Z$ has the AP and for every nuclear operator $T:Z\to Z$,
\[
 \sum_j|\lambda_j(T)|<\infty\quad\Longrightarrow\quad
 \tr T=\sum_j\lambda_j(T).
\]
\end{theorem}

Taking $Z=X$ in Theorem~\ref{trace-main} answers Problem~\ref{prob-trace} affirmatively. In fact, the growth bound need hold only along a subsequence, and the conclusion extends to every subquotient of $X$ or $X^*$.

The main point is to control the rank needed to approximate the identity on a given finite-dimensional subspace while preserving every member of a nest. We obtain two estimates. The ultraproduct argument in Proposition~\ref{transfer} bounds the operator norm linearly in the local Euclidean distortion $D$. Proposition~\ref{quant-transfer} allows a norm bound of $16D^2$ and specifies the dimension needed for the estimate. Its proof constructs a common range for a finite nest and uses duality to pass from finite-dimensional restrictions to the whole space.

We then adapt the averaging argument of Lindenstrauss and Tzafriri~\cite{LT76} in the form used by Johnson and Szankowski~\cite[Section~2]{JS12}. At each step the rank bound increases and the distortion-dependent term in the norm estimate is multiplied by a fixed factor $\beta<1$. After sufficiently many steps the norm is bounded by $8$. Tracking the ranks through the sequence $(T_k)$ leads to the function $h$ in~\eqref{tower-rate}.

To compare the slow growth assumption with the determinant condition of Johnson and Szankowski, we recall the pairing determinants in Grothendieck's expansion of the Fredholm determinant~\cite{Groth56}. Let $B_X$ denote the closed unit ball of $X$. We define
\begin{equation}\label{det-def}
 G_n(X)=\sup_{\substack{x_1,\ldots,x_n\in B_X\\ f_1,\ldots,f_n\in B_{X^*}}}
       \big|\det[f_i(x_j)]_{i,j=1}^n\big|,
 \quad \Gamma_n(X)=G_n(X)^{\frac{1}{n}}.
\end{equation}
Pisier~\cite{Pisier} characterized weak Hilbert spaces by the condition $\sup_n\Gamma_n(X)<\infty$. Johnson and Szankowski~\cite{JS14} call $X$ a \emph{$\Gamma$-space} if
\[
 \liminf_{n\to\infty}\Gamma_n(X)<\infty.
\]

Recall that $X$ is \emph{asymptotically Hilbertian} (AH) if there is a constant $C$ such that for each $n$ some finite-codimensional subspace $Y_n\subseteq X$ satisfies
\[
 d_n(Y_n)\le C.
\]
If one can choose these subspaces together with projections $P_n$ such that
\[
 P_n(X)=Y_n,\quad \sup_n\|P_n\|<\infty,
\]
then $X$ is \emph{complementably asymptotically Hilbertian} (CAH).

Johnson and Szankowski~\cite[Theorem~3.1 and Corollary~4.1]{JS14} proved that every $\Gamma$-space is CAH and is a Lidskii space. Applying Theorem~\ref{trace-main} to a complexification of the Orlicz space constructed by Johnson and Szankowski~\cite[Theorem~3.1]{JS12}, we obtain a Lidskii space that fails even the AH condition.

\begin{corollary}\label{sym}
There exists a complex Banach space $X$ with a symmetric basis such that every subquotient of $X$ or $X^*$ is a Lidskii space, yet $X$ is not asymptotically Hilbertian and hence is not isomorphic to $\ell_2$. Together with Theorem~\ref{main}, this yields the strict inclusions
\[
 \{\Gamma\text{-spaces}\}\ \subsetneq\ \{\text{Lidskii spaces}\}
 \ \subsetneq\ \{\text{spaces with the HAP}\}.
\]
\end{corollary}

Both inclusions are strict even among spaces with symmetric bases. The example in Corollary~\ref{sym} lies outside the class of $\Gamma$-spaces because it fails the AH condition, although $d_n(X)\le4(1+h(n))$. For the example in Theorem~\ref{main}, Proposition~\ref{fast} shows that even $\Gamma_n(X)/\log n$ tends to infinity.

\subsection{Determinants and Hilbertian structure}
On an infinite-dimensional Hilbert space, $G_n=1$ for all $n$. Johnson and Szankowski~\cite[Section~6]{JS14} asked how much of this behavior characterizes Hilbert space up to isomorphism. Johnson~\cite[Questions~1 and~2]{J17} also listed the following two questions. In both, $X$ is infinite dimensional.

\begin{sourceproblem}[Johnson and Szankowski~\cite{JS14}, 2014, Question~1]\label{prob-det}
Does boundedness of $G_n(X)$ imply that $X$ is isomorphic to a Hilbert space? Does the weaker condition $\Gamma_n(X)\to1$ suffice?
\end{sourceproblem}

\begin{sourceproblem}[Johnson and Szankowski~\cite{JS14}, 2014, Question~2]\label{prob-renorm}
If $X$ is isomorphic to a Hilbert space, must $G_n(X)$ be bounded, or at least must $\Gamma_n(X)\to1$?
\end{sourceproblem}

For an infinite-dimensional space $X$, we have $G_n(X)\ge1$ for every $n$. Thus the eventual bound $G_n(X)\le n$ implies $\Gamma_n(X)\to1$. The next theorem shows that these two conditions have different geometric consequences.

\begin{theorem}\label{det-main}
Let $X$ be an infinite-dimensional complex Banach space.
\begin{enumerate}
\item Suppose $M=\sup_{n\ge1}G_n(X)<\infty$. For every finite-dimensional subspace $E\subseteq X$ there is an operator $P_E:X\to X$ such that
\[
 P_E^2=P_E,\quad P_E(X)=E,\quad \|P_E\|\le1+M .
\]
Consequently $X$ is isomorphic to a Hilbert space.
\item There are finite-dimensional spaces $E_j$ such that, with $X_0=(\bigoplus_{j\ge1}E_j)_2$,
\[
 d(E_j,\ell_2^{\dim E_j})\ge j\quad(j\ge1),\quad
 \lim_{n\to\infty}\Gamma_n(X_0)=1 .
\]
In particular, $X_0$ is not isomorphic to a Hilbert space. It is separable and reflexive and has a normalized $1$-unconditional basis.
\item For each $L\ge1$ we can equip $\ell_2$ with an equivalent norm to obtain a space $X_L$ and choose an integer $m\ge2$ such that
\[
 d(X_L,\ell_2)=L,\quad G_{km}(X_L)=L^{km}\quad(k\ge1),
 \quad\lim_{n\to\infty}\Gamma_n(X_L)=L.
\]
\item If $G_n(X)\le n$ for all sufficiently large $n$, then $X$ is isomorphic to a Hilbert space.
\end{enumerate}
\end{theorem}

Parts~(1) and~(2) of Theorem~\ref{det-main} answer the first and second parts of Problem~\ref{prob-det} affirmatively and negatively, respectively. Part~(4) shows that the eventual bound $G_n(X)\le n$ already suffices for the Hilbert space conclusion of part~(1).

Part~(1) uses the bordered determinant argument of Maurey and Pisier recorded by Mascioni~\cite[Appendix]{Mascioni}. In part~(2) we choose the interpolation parameters to control the roots and the block dimensions to force the Euclidean distances to diverge.

Both parts of Problem~\ref{prob-renorm} have negative answers, as one can already see by applying the repeated-block argument of Johnson and Szankowski~\cite[Proposition~3.2]{JS14} to the $\ell_2$-sum of copies of $\ell_1^2$. In part~(3) we prescribe any finite limit $L\ge1$ for $\Gamma_n(X_L)$ and attain the upper bound $G_n(X_L)=L^n$ at every multiple of the block dimension.

To prove part~(4), we select orders $m$ for which $G_{m+3}/G_m$ is close to one. A nearly maximizing determinant of order $m$ then determines a projection onto a subspace of codimension $m$ on which $G_2$ and $G_3$ are both close to one. These two bounds control the Euclidean distances of finite-dimensional subspaces. We then iterate the decomposition. In particular, the space $X_0$ in part~(2) satisfies $G_n(X_0)>n$ for infinitely many $n$, although $\log G_n(X_0)=o(n)$.

\subsection{Complementation and finite-rank projections}
The space $X_0$ of Theorem~\ref{det-main}(2) is CAH because $\Gamma_n(X_0)\to1$. Yet its finite-dimensional subspaces cannot all be uniformly complemented, since that would force $X_0$ to be isomorphic to a Hilbert space~\cite{LT}. What does the complementation requirement in the definition of CAH add to the AH condition?

\begin{sourceproblem}[Johnson and Szankowski~\cite{JS14}, 2014, Question~4]\label{prob-cah}
Is every asymptotically Hilbertian space CAH?
\end{sourceproblem}

Johnson and Szankowski~\cite[Theorem~5.1]{JS14} proved that a CAH space is a $\Gamma$-space if the codimensions of the subspaces $Y_n$ grow at most polynomially along an unbounded sequence of dimensions. We study how the codimensions of the $Y_n$ affect the ranks of projections fixing a given finite-dimensional subspace.

A space $X$ has the \emph{uniform approximation property} (UAP) \emph{with projections} if each finite-dimensional subspace $E$ is fixed pointwise by a projection whose norm is uniformly bounded and whose rank is bounded in terms of $\dim E$ alone. The range may strictly contain $E$. In Theorem~\ref{det-main}(1) the range is exactly $E$.

\begin{theorem}\label{cah-main}
Suppose $X$ is CAH. For each $n$ let $Y_n\subseteq X$ be a finite-codimensional subspace with $d_n(Y_n)\le C$ and let $P_n$ be a projection onto $Y_n$ with $\|P_n\|\le K$, where $C,K\ge1$ are independent of $n$. There is a constant $\lambda=\lambda(C,K)\ge1$ such that for every finite-dimensional subspace $E\subseteq X$ there is an operator $S_E:X\to X$ satisfying
\[
 \rk S_E<\infty,\quad S_E^2=S_E,\quad
 S_E|_E=I_E,\quad \|S_E\|\le\lambda .
\]
If $X$ is infinite dimensional and $\operatorname{codim}Y_n\le\varphi(n)$ for the witnessing subspaces, we may choose $S_E$ so that
\[
 \rk S_E\le s+\varphi(s+\lceil4C^2s\rceil)\quad(s=\dim E\ge1).
\]
In particular, $X$ has the UAP with projections and also the MAP. There exists an asymptotically Hilbertian space that is not CAH.
\end{theorem}

The last assertion of Theorem~\ref{cah-main} answers Problem~\ref{prob-cah} in the negative. Indeed, every CAH space has the AP by the projection estimate, whereas Casazza, Garc\'ia and Johnson~\cite[Section~2]{CGJ} constructed an AH space without the AP.

The projection estimate of Johnson and Szankowski~\cite[Corollary~1]{JS12}, combined with the construction below, already yields the UAP with projections for CAH spaces. Indeed, for $s=\dim E\ge1$ it suffices to take $n=s+5^{2s}$, project $Y_n$ onto $P_n(E)$ and keep the identity on $\ker P_n$. The latter summand contributes $\operatorname{codim}Y_n$ to the rank.

In Lemma~\ref{sample-projection} we combine the trace duality in the proof of Milman's Lemma~\cite[Lemma~3]{JS12} with sampling. This allows us to take $n$ proportional to $s$. Consequently a polynomial bound on the codimensions yields a polynomial rank bound, as stated in Corollary~\ref{polynomial-rank}.

The paper is organized as follows. Sections~\ref{s-pre} and~\ref{bands} contain the quotient argument and the construction of Theorem~\ref{main}. Section~\ref{s-slow} proves Theorem~\ref{trace-main} with the explicit rate~\eqref{tower-rate} and derives Corollary~\ref{sym}. Sections~\ref{s-geometry} and~\ref{s-projections} treat determinants and projections, respectively. Section~\ref{s-app} characterizes nest approximation on reflexive spaces by finite tests and shows that if the trace formula fails on a reflexive space with the HAP, it already fails on a separable closed subspace.

\section{Preliminaries}\label{s-pre}

Subspaces are closed unless otherwise indicated. We write $X_{\R}$ for the underlying real space of a complex Banach space $X$. Unless a base is specified, $\log$ denotes the natural logarithm. We take inner products to be linear in the first variable. Let $I$ denote the identity operator and $X^*$ the continuous dual of $X$. In~\eqref{dn-def} we use $d_n(\{0\})=1$. If $\dim X\ge n$, it suffices to take subspaces of dimension $n$, since we can extend a smaller subspace and restrict a Hilbert norm.

In~\eqref{det-def} we take $G_0(X)=1$. If $n>\dim X$, then $G_n(X)=0$. For $1\le n\le\dim X$ we have
\[
  1\le G_n(X)\le n^{\frac{n}{2}}.
\]
For the lower bound, fix coordinates on an $n$-dimensional subspace $E$. By compactness we may choose $e_1,\ldots,e_n\in B_E$ maximizing the modulus of their coordinate determinant. The maximum is positive. If $f_i$ is the $i$th coordinate functional for this basis, then for $x\in B_E$,
\[
 |f_i(x)|=\frac{|\det(e_1,\ldots,e_{i-1},x,e_{i+1},\ldots,e_n)|}
 {|\det(e_1,\ldots,e_n)|}\le1.
\]
Since $f_i(e_i)=1$, we have $\|e_i\|=\|f_i\|=1$. Thus $(e_i)_{i=1}^n$ is an Auerbach basis of $E$. By the Hahn--Banach Theorem, each $f_i$ extends to a norm-one functional on $X$. The resulting pairing matrix is the identity, so $G_n(X)\ge1$. Hadamard's Determinant Inequality gives the upper bound, since each column of a test matrix has Euclidean norm at most $\sqrt n$. On a Hilbert space $H$, the Gram Determinant Inequality gives $G_n(H)\le1$. For an isomorphism $U:X\to Y$, transporting the test vectors by $U$ and the functionals by $(U^{-1})^*$ preserves their pairings. Rescaling gives the estimate in~\cite[Lemma~2.1]{JS14}
\begin{equation}\label{det-iso}
 \Gamma_n(X)\le\|U\|\|U^{-1}\|\,\Gamma_n(Y).
\end{equation}
For a subspace $E\subseteq X$, the Hahn--Banach Theorem gives a norm-preserving extension to $X$ of each test functional on $E$. Consequently $G_n(E)\le G_n(X)$. We use this monotonicity together with the characterization of weak Hilbert spaces recalled in Section~\ref{s-intro}.

For $x\in X$ and $g\in W^*$, let $(x\otimes g)w=g(w)x$. An operator $A:W\to X$ is \emph{nuclear} if it has a representation
\[
 A=\sum_j x_j\otimes g_j,\quad
 x_j\in X,\quad g_j\in W^*,\quad
 \sum_j\|x_j\|\|g_j\|<\infty.
\]
If $W=X$ and $X$ has the AP, then $\tr_X A=\sum_j g_j(x_j)$.

For a nest $\F$ in $X$, the \emph{nest algebra} consists of the bounded operators that leave all members of $\F$ invariant. Thus
\[
 \A(\F)=\{S\in\mathcal L(X): S(Y)\subseteq Y\text{ for every } Y\in\F\}.
\]
We adjoin $0$ and $X$ to each nest. We can also close a nest under intersections and closed linear spans without changing its algebra. Indeed, the subspaces invariant under every operator in $\A(\F)$ are closed under both operations. By Zorn's Lemma there is a maximal chain of such subspaces containing $\F$. The intersection and the closed span of any subchain are comparable with every member of the maximal chain, so both belong to it. The smallest complete nest containing $\F$ is therefore contained in this chain and has algebra $\A(\F)$.

The \emph{nest approximation property} requires that for every nest $\F$, every compact $K\subseteq X$ and every $\varepsilon>0$ there be an operator $S$ with
\[
 S\in\A(\F),\quad \rk S<\infty,\quad \sup_{x\in K}\|Sx-x\|<\varepsilon.
\]
The trivial nest $\{0,X\}$ tests the ordinary AP, and the nest $\{0,Y,X\}$ tests the AP of the pair $(X,Y)$. On a space with the AP, the nest approximation property is equivalent to the Lidskii trace property~\cite[Theorem~3.2]{FJ}. If $X$ is reflexive and approximation holds for a fixed nest, the approximants for that nest can be chosen to be contractions, by Lemma~\ref{contractive-nest}.

We use the following characterization of the AP~\cite{Groth52}, \cite[Chap.~I, \S5]{Groth}, with the nonzero sum in~\cite[(1)]{JS12} normalized to one. A Banach space $W$ fails the AP if and only if there are $u_i\in W$ and $g_i\in W^*$ such that
\begin{equation}\label{zero-series}
 \sum_i\|u_i\|\|g_i\|<\infty,\quad
 \sum_i g_i(w)u_i=0\quad(w\in W),\quad
 \sum_i g_i(u_i)=1 .
\end{equation}
The last sum is attached to the representation. In particular, it is not a trace of the zero operator. The middle identity gives
\[
 \sum_i g_i((y\otimes f)u_i)= f\Big(\sum_i g_i(y)u_i\Big)=0
 \quad (y\in W,\ f\in W^*).
\]
By linearity, $\sum_i g_i(Su_i)=0$ for every finite-rank operator $S$ on $W$. The next proposition formulates the lifting argument in~\cite{J11} in terms of the two products $qA$ and $Aq$.

\begin{proposition}\label{factor}
Suppose $X$ has the AP and $q:X\to Q=X/Y$ is the quotient map. Then $Q$ fails the AP if and only if there is a nuclear operator $A:Q\to X$ such that
\[
 qA=0,\quad \tr_X(Aq)=1.
\]
In this case $Q^*$ fails the AP, $T=Aq$ has square zero and trace one, and approximation fails for the nest $\{0,Y,X\}$.
\end{proposition}
\begin{proof}
Suppose first that $Q$ fails the AP. Choose a representation~\eqref{zero-series} on $Q$ and lift each $u_i$ to $x_i\in X$ with $qx_i=u_i$ and $\|x_i\|\le 2\|u_i\|$. Then
\[
 A:=\sum_i x_i\otimes g_i:Q\to X,\quad
 \sum_i\|x_i\|\|g_i\|\le 2\sum_i\|u_i\|\|g_i\|<\infty.
\]
The two products have the representations
\[
 qA=\sum_i u_i\otimes g_i=0,\quad
 Aq=\sum_i x_i\otimes q^*g_i.
\]
Since $X$ has the AP, $\tr_X(Aq)=\sum_i g_i(qx_i)=1$.

Conversely, suppose $A$ satisfies the two identities in the proposition. Let $A=\sum_i x_i\otimes g_i$ be a nuclear representation and let $u_i=qx_i$. Then $\sum_i\|u_i\|\|g_i\|<\infty$ and
\[
 \sum_i g_i(v)u_i=qAv=0\quad(v\in Q),\quad
 \sum_i g_i(u_i)=\tr_X(Aq)=1.
\]
Thus~\eqref{zero-series} holds on $Q$. Let $J_Q:Q\to Q^{**}$ be the canonical isometry. The transposed series with terms $g_i\otimes J_Q u_i$ is nuclear since $\sum_i\|g_i\|\|J_Q u_i\|<\infty$. Moreover,
\[
 \sum_i f(u_i)g_i=(qA)^*f=0\quad(f\in Q^*),\quad
 \sum_i (J_Q u_i)(g_i)=1.
\]
Thus~\eqref{zero-series} also holds on $Q^*$, which therefore fails the AP.

Finally, $T^2=A(qA)q=0$. To exclude approximation preserving $Y$, we show that $S\mapsto\tr_X(ST)$ is continuous for uniform convergence on compact sets. Choose $c_i\uparrow\infty$ with $\sum_i c_i\|x_i\|\|g_i\|<\infty$. For instance, take increasing cutoffs $N_j$ for which the tails starting at $N_j$ have mass at most $2^{-j}$, and use $c_i=1+\#\{j:N_j\le i\}$. After omitting zero terms, let
\[
 z_i=\frac{x_i}{c_i\|x_i\|},\quad h_i=c_i\|x_i\|g_i,\quad
 K=\{0\}\cup\{z_i:i\ge1\}.
\]
Since $z_i\to0$ and $\sum_i\|h_i\|<\infty$, the set $K$ is compact and for every bounded operator $S$ on $X$ we have
\[
 |\tr_X(ST)|=\Big|\sum_i h_i(qSz_i)\Big|
 \le\Big(\sum_i\|h_i\|\Big)\sup_{z\in K}\|Sz\|.
\]
Every finite-rank $S$ preserving $Y$ induces a finite-rank $\bar S$ on $Q$ with $\bar S q=qS$. The rank-one test applied to $\bar S$ now shows that
\[
 \tr_X(ST)=\sum_i g_i(qSx_i)=\sum_i g_i(\bar S u_i)=0.
\]
At the identity this functional takes the value one. Hence the identity does not belong to the closure of the finite-rank operators preserving $Y$.
\end{proof}

Every quotient of a Lidskii space therefore has the AP. Indeed, if a quotient failed the AP, Proposition~\ref{factor} would produce a square-zero nuclear operator of trace one on the original space, contradicting~\eqref{trace-eq}. We now construct a space with the HAP that admits such an operator.

\section{Hereditary approximation and quotients}\label{bands}

We construct a sequence space $X\subseteq\ell_2$ by imposing two requirements on the same norm. On the one hand, we need uniform bounds for certain finite-rank truncations of matrices with columns in $X$. These bounds will rule out a representation of zero as in~\eqref{zero-series} on any closed subspace of $X$. On the other hand, we need a small dual norm for functionals whose coefficients are spread over many coordinates. This will make the rows of the block matrix defining $Aq$ summable in $X^*$.

To explain the first estimate, suppose that a closed subspace of $X$ admits a representation as in~\eqref{zero-series}. After rescaling, we use its vectors as the columns of a matrix $B$. We seek finite-rank truncations $T_m$ of the singular expansion of $B$ and a sequence $(m_n)$ such that
\[
\sum_i\|Be_i\|_X^2\le1
\quad\Longrightarrow\quad
\sup_n\sum_i\|T_{m_n}e_i\|_X^2\le C.
\]
For each $m$ we compare $T_m$ with a matrix obtained by multiplying the rows of $B$ by scalars in $[0,1]$. We group the row norms and the singular values in dyadic intervals. For widely separated intervals we estimate the error in Hilbert--Schmidt norm. For nearby intervals we approximate the error by a matrix whose columns have controlled $\ell_1$ norms. These estimates determine the scales $m_n$ and the weights in the norm of $X$. The order of the choices matters. Lemma~\ref{strip} gives an approximation bound before the weights are fixed, so we can use that bound to choose the next scale in~\eqref{choice}.

In this section only, $\log$ denotes the logarithm to base two. The letter $C$ denotes a positive constant that may change from line to line.

\subsection{Estimates for singular value decompositions}

For $j\ge1$ and $x\in\ell_2$ we use the $K$-functional of the couple $(\ell_2,\ell_1)$ at $2^{-j}$ \cite[Section~3.1]{BL}, namely
\[
K_j(x):=\inf_{y\in\ell_1}\{\|x-y\|_2+2^{-j}\|y\|_1\}.
\]
For a Hilbert--Schmidt matrix $B$ on $\ell_2$ with columns $a_i:=Be_i$, let
\[
\|B\|_{\HS}^2:=\sum_i\|a_i\|_2^2,\quad
\calK_j(B)^2:=\sum_i K_j(a_i)^2,\quad L(B)^2:=\sum_i\|a_i\|_1^2.
\]
The row and column index sets may be different countable sets, and $L(B)$ may be infinite. If $L(G)<\infty$, we take $y=Ge_i$ in the definition of $K_j(a_i)$. The triangle inequality in $\ell_2$ then yields
\begin{equation}\label{K}
\calK_j(B)\le\|B-G\|_{\HS}+2^{-j}L(G).
\end{equation}
Conversely, for each $i$ we choose $Ge_i\in\ell_1$ so that
\[
\|a_i-Ge_i\|_2+2^{-j}\|Ge_i\|_1\le2K_j(a_i).
\]
We take $Ge_i=0$ if $a_i=0$. Since $\calK_j(B)\le\|B\|_{\HS}$, these columns define a Hilbert--Schmidt matrix satisfying
\begin{equation}\label{K-choice}
\|B-G\|_{\HS}\le2\calK_j(B),\quad L(G)\le2^{j+1}\calK_j(B).
\end{equation}
Multiplying the rows by scalars of modulus at most one cannot increase $\calK_j$ and $L$. Indeed, for such a diagonal multiplier $D$, replacing $x,y$ by $Dx,Dy$ in the definition of $K_j$ yields
\[
 K_j(Dx)\le\|D(x-y)\|_2+2^{-j}\|Dy\|_1
 \le\|x-y\|_2+2^{-j}\|y\|_1 .
\]

Assume that $\|B\|_{\HS}\le1$. For each $p\ge0$ let $R_p$ be the coordinate projection onto the rows indexed by
\[
\{i:2^{-p-1}<r_i\le2^{-p}\},\quad r_i:=\|B^*e_i\|_2.
\]
Fix a nonnegative $\chi\in C_c^\infty((\frac{1}{2},2))$, extended by zero outside this interval, such that
\[
 \sum_{l\in\mathbb Z}\chi(2^lt)=1\quad(t>0).
\]
For instance, take $\chi(t)=\psi(t)-\psi(2t)$ for $t\ge0$, where $\psi$ is smooth and nonincreasing, equal to one on $[0,5/4]$ and zero on $[7/4,\infty)$. The intermediate terms cancel in the partial sums. We define the singular bands of $B$ by
\[
|B|:=(B^*B)^{\frac{1}{2}},\quad B_l:=B\chi(2^l|B|)\quad(l\ge0).
\]
By the Spectral Theorem for compact self-adjoint operators, there are orthonormal systems $(v_k)$ and $(u_k)$ corresponding to the positive singular values $\sigma_k$ of $B$ such that
\[
Bv_k=\sigma_k u_k,\quad B^*u_k=\sigma_k v_k,\quad
\sum_k\sigma_k^2=\|B\|_{\HS}^2,\quad B_l v_k=\chi(2^l\sigma_k)\sigma_k u_k.
\]
The closed span of the $v_k$ is $(\ker B)^\perp$. Each $B_l$ has finite rank, since $\chi(2^l\sigma_k)\ne0$ implies $\sigma_k>2^{-l-1}$. For $0<\sigma_k\le1$, at most two terms in the partition of unity are nonzero, and their indices are nonnegative. By the Dominated Convergence Theorem applied to the sum over the singular values, $B=\sum_l B_l$ in Hilbert--Schmidt norm. Moreover,
\[
\sum_{p,l}\|R_p B_l\|_{\HS}^2
=\sum_k\sigma_k^2\sum_l\chi(2^l\sigma_k)^2\le\|B\|_{\HS}^2.
\]
For bounded scalars $b_{pl}$ and fixed $p,k$, at most two summands in
\[
 \sum_l b_{pl}R_pB_l v_k
 =\sigma_k\Big(\sum_l b_{pl}\chi(2^l\sigma_k)\Big)R_pu_k
\]
are nonzero. Applying the Cauchy--Schwarz Inequality to these terms and using the orthogonality of the row groups, we obtain
\begin{equation}\label{overlap}
\left\|\sum_{p,l} b_{pl}R_p B_l\right\|_{\HS}^2
\le 2\sum_{p,l}|b_{pl}|^2\|R_p B_l\|_{\HS}^2 .
\end{equation}
The estimate for finite sums and the preceding square sum imply convergence in Hilbert--Schmidt norm.

We begin with a bound for the contribution of pairs $(p,l)$ for which the row norm and the singular value differ by a large factor.

\begin{lemma}\label{far}
If $\|B\|_{\HS}\le1$, then for every integer $s\ge8$ we have
\[
\sum_{|p-l|\ge s}\|R_p B_l\|_{\HS}^2
\le C\big(2^{-s}+\calK_{\lfloor \frac{s}{4}\rfloor}(B)^2\big).
\]
\end{lemma}
\begin{proof}
Suppose first that $l\ge p+s$. If row $i$ belongs to group $p$, then
\[
 \chi(2^l\sigma_k)\ne0\ \Longrightarrow\
 \sigma_k<2^{1-l}\le2^{1-p-s}<4r_i2^{-s}.
\]
Using $\sum_l\chi(2^l\sigma_k)^2\le1$ and Bessel's Inequality, we obtain
\[
\sum_{l\ge p+s}\|B_l^*e_i\|_2^2
\le 16r_i^2\,2^{-2s}\sum_k|u_k(i)|^2
\le16r_i^2\,2^{-2s}.
\]
We sum over the rows and use $\sum_i r_i^2\le1$.

We now consider $p\ge l+s$. Let $j:=\lfloor s/4\rfloor$. In each column of $B$ we retain the $2^s$ largest entries in modulus (or the entire column if it has fewer than $2^s$ nonzero entries), breaking ties arbitrarily, and replace the others by zero. Let $U$ denote the resulting matrix. For $y\in\ell_1$ let $y^*$ denote the decreasing rearrangement of $|y|$. Then
\[
\sum_{i>2^s}(y_i^*)^2\le y^*_{2^s+1}\|y\|_1\le2^{-s}\|y\|_1^2.
\]
Since $Ue_i$ is a best $2^s$-term approximation to $a_i$ in $\ell_2$, we may compare it with the corresponding truncation of $y$. We first estimate the error in each column. Since $j\le s/2$, we can then take the infimum over $y$ and sum the squared errors to conclude that
\[
\|a_i-Ue_i\|_2\le\|a_i-y\|_2+2^{-\frac{s}{2}}\|y\|_1
\quad\Longrightarrow\quad \|B-U\|_{\HS}\le\calK_j(B).
\]
For any unit vector $v$, we apply the Cauchy--Schwarz Inequality to each row of $U$ and use the bound on the number of nonzero entries in each column to obtain
\[
\sum_{i:r_i>0}\frac{|(Uv)_i|^2}{r_i^2}
\le\sum_i\sum_{k:U_{ik}\ne0}|v_k|^2\le2^s .
\]
If $\chi(2^l\sigma_k)\ne0$, then $r_i\le2^{1-s}\sigma_k$ in groups $p\ge l+s$. For $v=v_k$ the preceding estimate therefore implies
\[
\sum_{p\ge l+s}\|R_pUv_k\|_2^2\le4\cdot2^{-s}\sigma_k^2.
\]
We now split $Bv_k=Uv_k+(B-U)v_k$ and use $\sum_l\chi(2^l\sigma_k)^2\le1$ once more. Thus
\begin{align*}
\sum_{l\ge0}\sum_{p\ge l+s}\|R_p B_l\|_{\HS}^2
&= \sum_{k,l}\chi(2^l\sigma_k)^2\sum_{p\ge l+s}\|R_p Bv_k\|_2^2\\
&\le  2\sum_k\left(4\cdot2^{-s}\sigma_k^2+\|(B-U)v_k\|_2^2\right)\\
&\le  8\cdot2^{-s}+2\calK_j(B)^2.
\end{align*}
\end{proof}

For the nearby bands we need an approximation independent of the norm yet to be chosen on $X$. We therefore impose only the conditions $\|B\|_{\HS}\le1$ and $\calK_j(B)\le C_0/j$. Lemma~\ref{column-est} will verify both conditions with $C_0=2$ for matrices satisfying~\eqref{budget}.

For $|p-l|\le r$ we seek an approximating matrix $G$ with uniform control of $L(G)$. We first discard small entries within each column and then remove rows according to their norms. The next lemma controls how these operations affect each singular band and the sum of the squared errors over all bands.

\begin{lemma}\label{band-perturb}
Let $V,W$ be Hilbert--Schmidt matrices between the same two Hilbert spaces. For $l\ge0$, let
\[
t_l:=2^{-l},\quad F_l(V):=V\chi(2^l|V|).
\]
There is a constant $C$ depending only on $\chi$ such that
\begin{equation}\label{lip}
\sum_{l\ge0}\|F_l(V)-F_l(W)\|_{\HS}^2\le C\|V-W\|_{\HS}^2.
\end{equation}
For each $l\ge0$ we also have
\begin{equation}\label{rank}
\|F_l(V)-F_l(W)\|_{\HS}\le Ct_l\sqrt{\rk(V-W)}
\quad\text{if }\rk(V-W)<\infty,
\end{equation}
and, without the rank restriction,
\begin{equation}\label{op}
\|F_l(V)-F_l(W)\|_{\op}\le C\|V-W\|_{\op}.
\end{equation}
\end{lemma}
\begin{proof}
We pass to self-adjoint matrices. Let
\[
H_V:=\begin{pmatrix}0&V\\ V^*&0\end{pmatrix},\quad
f(x):=x\chi(|x|),\quad f_l(x):=t_l f\left(\frac{x}{t_l}\right).
\]
Since $H_V^2=\diag(VV^*,V^*V)$, the upper right block of $f_l(H_V)$ is $F_l(V)$. For fixed $x,y\in\mathbb R$, at most four indices $l$ satisfy $f_l(x)\ne0$ or $f_l(y)\ne0$. As $\|f_l'\|_\infty=\|f'\|_\infty$,
\[
\sum_l|f_l(x)-f_l(y)|^2\le4\|f'\|_\infty^2|x-y|^2 .
\]
Let $(e_i')$ and $(e_j'')$ be orthonormal eigenbases of $H_V$ and $H_W$, including the kernels, with eigenvalues $x_i$ and $y_j$, respectively. The $(i,j)$ entry of $f_l(H_V)-f_l(H_W)$ in these bases has modulus $|f_l(x_i)-f_l(y_j)|\,|\langle e_i',e_j''\rangle|$. Summing the scalar inequality over these entries yields
\[
\sum_{l,i,j}|f_l(x_i)-f_l(y_j)|^2
|\langle e_i',e_j''\rangle|^2
\le C\|H_V-H_W\|_{\HS}^2=2C\|V-W\|_{\HS}^2.
\]
The left side is $\sum_l\|f_l(H_V)-f_l(H_W)\|_{\HS}^2$, proving~\eqref{lip}.

For the remaining estimates fix $t:=t_l$. For a self-adjoint $H$ let
\[
U_H:=(H-itI)(H+itI)^{-1},\quad
g\left(\frac{x-i}{x+i}\right):=f(x),\quad g(1):=0.
\]
Then $U_H$ is unitary and $t g(U_H)=f_l(H)$. The function $g$ is smooth on the circle and vanishes near $1$. Three integrations by parts show that $|\widehat g(k)|\le C|k|^{-3}$ for $k\ne0$. For $H=H_V$ and $J=H_W$ we have
\[
 U_H^k-U_J^k=\sum_{h=0}^{k-1} U_H^h(U_H-U_J)U_J^{k-1-h}\quad(k\ge1).
\]
The estimate for negative powers follows by taking adjoints. We subtract the two Fourier series term by term. Since $\sum_k |k|\,|\widehat g(k)|<\infty$ and $U_H-U_J$ is Hilbert--Schmidt by the resolvent identity below, the series of differences converges absolutely in both norms. In either the operator norm or the Hilbert--Schmidt norm we have
\[
\|g(U_H)-g(U_J)\|
\le\sum_k|\widehat g(k)|\,|k|\,\|U_H-U_J\|.
\]
By the resolvent identity,
\[
U_H-U_J=2it(H+itI)^{-1}(H-J)(J+itI)^{-1}.
\]
Since $\|(H+itI)^{-1}\|_{\op}\le1/t$ and the same holds for $J$,
\[
\|U_H-U_J\|_{\op}\le\min\left\{2,\frac{2\|V-W\|_{\op}}{t}\right\},\quad
\rk(U_H-U_J)\le\rk(H-J)=2\rk(V-W).
\]
In the finite-rank case, $\|U_H-U_J\|_{\HS}\le2\sqrt{2\rk(V-W)}$. Multiplying the Fourier series estimate by $t$ and taking the upper right block proves~\eqref{rank} and~\eqref{op}.
\end{proof}

We use~\eqref{lip} to discard small entries in each column,~\eqref{rank} to remove the few large rows at each scale, and~\eqref{op} to remove small rows. The resulting matrices admit polynomial approximations with a uniform bound on $L(G)$.

\begin{lemma}\label{strip}
For $C_0>0$, an integer $r\ge1$ and $\varepsilon>0$, there is a finite $M=M(C_0,r,\varepsilon)$ with the following property. For every matrix $B$ satisfying $\|B\|_{\HS}\le1$ and $\calK_j(B)\le C_0/j$ for all $j\ge1$, and for every family of scalars with $|b_{pl}|\le r$, the matrix
\[
Z:=\sum_{|p-l|\le r}b_{pl}R_p B_l
\]
admits an approximation $G$ satisfying
\[
\|Z-G\|_{\HS}\le\varepsilon,\quad L(G)\le M .
\]
\end{lemma}
\begin{proof}
The proof is divided into three steps.

Let $R_p=0$ and $b_{pl}=0$ for $p<0$. For each integer $d$ with $|d|\le r$ let
\[
\beta_l:=\frac{b_{l+d,l}}{r},\quad Z_d:=\sum_l\beta_l R_{l+d}F_l(B),\quad
\eta=\frac{\varepsilon}{r(2r+1)} .
\]
Since $Z=r\sum_{|d|\le r} Z_d$, it suffices to approximate each $Z_d$ to within $\eta$ in Hilbert--Schmidt norm, uniformly in $|\beta_l|\le1$. Throughout the proof we use the row projections $R_p$ of the original matrix $B$.

\emph{Step 1.} For an integer $s\ge8$, we decompose each column $a$ of $B$ as $a=u+z$, where
\[
 u_h:=a_h\mathbf1_{\{|a_h|\ge 2^{-\frac{s}{2}}\|a\|_2\}},\quad z:=a-u.
\]
We take $u$ as the corresponding column of $U$. Since $\|z\|_2^2=\langle z,a\rangle$, for $y\in\ell_1$ we have
\[
\|z\|_2^2\le\|z\|_2\|a-y\|_2+2^{-\frac{s}{2}}\|a\|_2\|y\|_1.
\]
For $j=\lfloor s/4\rfloor$, choose $y$ with $\|a-y\|_2+2^{-j}\|y\|_1\le 2K_j(a)$. Since $j\le s/4$, Young's Inequality yields
\begin{align*}
 \|z\|_2^2
 &\le  2\|z\|_2 K_j(a)+2^{1-\frac{s}{4}}\|a\|_2 K_j(a)\\
 &\le  \frac{1}{2}\|z\|_2^2+3K_j(a)^2+2^{-\frac{s}{2}}\|a\|_2^2 .
\end{align*}
The sum over all columns satisfies
\[
\|B-U\|_{\HS}^2\le 6\calK_j(B)^2+2^{1-\frac{s}{2}}\|B\|_{\HS}^2
\le 6\frac{C_0^2}{j^2}+2^{1-\frac{s}{2}}.
\]
By orthogonality of the output groups and~\eqref{lip}, we may therefore fix $s$ so that
\[
\left\|Z_d-\sum_l\beta_l R_{l+d} F_l(U)\right\|_{\HS}
\le C\|B-U\|_{\HS}\le\frac{\eta}{3}.
\]
Each nonzero entry retained from a column $a_i$ contributes at least $2^{-s}\|a_i\|_2^2$ to its squared norm. Thus each column of $U$ has at most $q:=2^s$ nonzero entries. By the Cauchy--Schwarz Inequality in each column, $L(U)\le\sqrt q\,\|B\|_{\HS}\le\sqrt q$. The same argument and the choice of the threshold yield
\begin{equation}\label{sparse}
\|Ue_i\|_1\le\sqrt q\|a_i\|_2\le q|U_{ji}|\quad(U_{ji}\ne0).
\end{equation}

\emph{Step 2.} Let $a\ge1$ be an integer. For each $l$ let $t:=t_l$. We define $W_l,V_l$ by
\[
 \rho_j:=\|U^*e_j\|_2,\quad
 W_l^*e_j:=\mathbf1_{\{\rho_j\le2^at\}}U^*e_j,\quad
 V_l^*e_j:=\mathbf1_{\{\rho_j\ge2^{-a}t\}}W_l^*e_j .
\]
Only finitely many rows of $U$ have norm greater than $2^at$. For each $j$,
\[
 \sum_{l:t_l<2^{-a}\rho_j}t_l^2\le\frac{4}{3}\,2^{-2a}\rho_j^2.
\]
By~\eqref{rank} and summation over the rows,
\[
\sum_l\|F_l(U)-F_l(W_l)\|_{\HS}^2
\le C\sum_l t_l^2\,\#\{j:\|U^*e_j\|_2>2^at_l\}
\le C'2^{-2a}\|U\|_{\HS}^2.
\]
As in Lemma~\ref{far}, for any matrix $D$ with at most $q$ nonzero entries per column,
\[
\|Dv\|_2^2\le \sup_j\|D^*e_j\|_2^2
\sum_j\sum_{i:D_{ji}\ne0}|v_i|^2\le q\sup_j\|D^*e_j\|_2^2\|v\|_2^2.
\]
In particular $\|W_l-V_l\|_{\op}\le\sqrt q\,2^{-a}t_l$. By~\eqref{op} and $\|R_pD\|_{\HS}\le\sqrt{\rk R_p}\|D\|_{\op}$,
\[
\sum_l\|R_{l+d}(F_l(W_l)-F_l(V_l))\|_{\HS}^2
\le C q 2^{-2a}\sum_l 2^{-2l}\rk R_{l+d}
\le C' q 2^{2r-2a}.
\]
Indeed, $2^{-2p}<4r_i^2$ on the $p$th row group, so
\[
 \sum_{l\ge0}2^{-2l}\rk R_{l+d}
 \le 2^{2d}\sum_{p\ge0}2^{-2p}\rk R_p
 \le4\cdot2^{2d}\|B\|_{\HS}^2\le4\cdot 2^{2r}.
\]
By orthogonality of the row groups we can now fix $a$ so that the two deletions together change the sum by at most $\eta/3$ in Hilbert--Schmidt norm.

\emph{Step 3.} We approximate the cutoff by a polynomial to control the $\ell_1$ norms of the columns. Let
\[
 P_l:=t_l^{-2}V_lV_l^*,\quad D_0:=q2^{2a}.
\]
By the row estimate in Step~2, $\|P_l\|_{\op}=t_l^{-2}\|V_l\|_{\op}^2\le D_0$. For each retained entry of $V_l$,~\eqref{sparse} still holds with $U$ replaced by $V_l$. Hence
\[
\sum_h|(P_l)_{hj}|
\le t_l^{-2}\sum_i |(V_l)_{ji}|\|V_l e_i\|_1
\le q t_l^{-2}\|V_l^*e_j\|_2^2\le D_0.
\]
By the Weierstrass Approximation Theorem, we can choose a polynomial $p(x)=\sum_k p_kx^k$ such that
\[
\sup_{0\le x\le D_0}|\chi(\sqrt x)-p(x)|\le\delta:=\frac{\eta}{3\sqrt{2a+1}}.
\]
By the singular expansion, $F_l(V_l)=\chi(\sqrt{P_l})V_l$. A row of norm $\rho_j>0$ occurs in $V_l$ only when $|\log\rho_j+l|\le a$, hence for at most $2a+1$ indices $l$. It follows that
\[
\sum_l\|F_l(V_l)-p(P_l)V_l\|_{\HS}^2
\le\delta^2\sum_l\|V_l\|_{\HS}^2\le\frac{\eta^2}{9}.
\]
The bound on the column sums of $P_l$ implies $\|p(P_l)\|_{\ell_1\to\ell_1}\le C_p:=\sum_k|p_k|D_0^k$. Counting the occurrences of each row once more, we obtain
\[
\sum_l\|R_{l+d}p(P_l)V_l e_i\|_1
\le C_p\sum_l\|V_l e_i\|_1\le C_p(2a+1)\|Ue_i\|_1.
\]
Thus the series $G_d:=\sum_l\beta_l R_{l+d}p(P_l)V_l$ converges absolutely in $\ell_1$ in each column. Let $G_d^{(L)}$ be the partial sum over $l\le L$. Since $|\beta_l|\le1$, we have
\[
 \|(G_d-G_d^{(L)})e_i\|_2
 \le C_p\sum_{l>L}\|V_l e_i\|_1
 \le C_p(2a+1)\|Ue_i\|_1 .
\]
The middle term tends to zero for each $i$, and the sum of the squares of the last terms is at most $C_p^2(2a+1)^2q$. By the Dominated Convergence Theorem for the sum over $i$, $\|G_d-G_d^{(L)}\|_{\HS}\to0$. Combining the three error estimates and using the orthogonality of the ranges of $R_{l+d}$ for fixed $d$, we obtain
\[
\|Z_d-G_d\|_{\HS}\le\eta,\quad
L(G_d)\le C_p(2a+1)\sqrt q.
\]
Taking
\[
 G:=r\sum_{|d|\le r}G_d,\quad M:=r(2r+1)C_p(2a+1)\sqrt q,
\]
we obtain $\|Z-G\|_{\HS}\le r(2r+1)\eta=\varepsilon$ and $L(G)\le M$. Once $\chi,C_0,r,\varepsilon$ are fixed, Step~1 determines $s$ and $q=2^s$. Step~2 then fixes $a$, and Step~3 determines the polynomial $p$ and hence $M$. None of these choices depends on $B$ or the coefficients $b_{pl}$. In particular, we can use this bound to choose the scales $m_n$ before defining the norm of $X$.
\end{proof}

\subsection{The construction of the space}\label{estimates}
The bound $M(C_0,r,\varepsilon)$ in Lemma~\ref{strip} is uniform over the matrices under consideration. This allows us to choose the scales without knowing the final norm of $X$. Set $m_0:=1$. Once $m_{n-1}$ has been chosen, put
\[
s_n:=2^{n+4}m_{n-1},\quad r_n:=16s_n\quad(n\ge1)
\]
and choose an integer
\begin{equation}\label{choice}
m_n\ge\max\{r_n^2,M(2,r_n,n^{-2})\}.
\end{equation}
For $j\ge1$ we define
\begin{equation}\label{weight-functions}
c(j):=\inf_{n\ge0}(n+1)^2\left(1+\left|\log\frac{j}{m_n}\right|\right)^2,\quad
w_j:=\sqrt j\,c(j).
\end{equation}
The sequence norm is
\begin{equation}\label{space}
\|x\|_X^2:=\|x\|_2^2+\sum_{j\ge1}w_j^2 K_j(x)^2,\quad
X:=\{x\in\ell_2:\|x\|_X<\infty\}.
\end{equation}
Each $K_j$ is a norm on $\ell_2$, with $2^{-j}\|x\|_2\le K_j(x)\le\|x\|_2$. A Cauchy sequence $(x_i)$ in $X$ thus converges in $\ell_2$ to some $x$, and $K_j(x_i-x_k)\to K_j(x_i-x)$ as $k\to\infty$ for fixed $i,j$. Fatou's Lemma gives
\[
\|x_i-x\|_X^2\le\liminf_{k\to\infty}\|x_i-x_k\|_X^2\longrightarrow0\quad(i\to\infty).
\]
Thus $x\in X$ and $X$ is complete. The choice $n=0$ in~\eqref{weight-functions} implies
\[
1\le c(j)\le(1+\log j)^2,\quad \sum_j4^{-j}w_j^2<\infty.
\]
Since $K_j(x)\le2^{-j}\|x\|_1$ for $x\in\ell_1$, the coordinate inclusion $\ell_1\to X$ is bounded. For the tail $x_{>N}$ after the first $N$ coordinates, contractivity of coordinate restrictions and the Dominated Convergence Theorem give
\[
K_j(x_{>N})\le\min\{K_j(x),\|x_{>N}\|_2\}
\quad\Longrightarrow\quad \|x_{>N}\|_X\to0\quad(x\in X).
\]
Permutations and changes of phase preserve both norms in the definition of $K_j$. Thus the normalized coordinate vectors form a $1$-symmetric basis, and $X$ is separable. The map
\[
x\longmapsto (x,(w_jx)_{j\ge1})\quad\text{into}\quad
\ell_2\oplus_2\Big(\bigoplus_{j\ge1}(\ell_2,K_j)\Big)_2
\]
is an isometry with closed range. Each summand is reflexive, so $X$ is reflexive.

The weights must satisfy two competing requirements. Estimates~\eqref{dy-lower}--\eqref{shift} control the truncated columns in Lemma~\ref{column-est}. The summability assertion will control the rows of $Aq$ in Subsection~\ref{operator}.

\begin{lemma}\label{weights}
For $m=m_n$, $n\ge1$, we have, with absolute constants,
\begin{equation}\label{dy-lower}
c(j)\ge n^2\quad(j\ge s_n),
\end{equation}
\begin{equation}\label{dy-head}
\sum_{j\le5m}w_j^2\le C(n+1)^4m^2,
\end{equation}
\begin{equation}\label{shift}
w_j\le Cw_{j-2m}\quad(j>5m).
\end{equation}
Moreover,
\[
\sum_{j\ge1}\frac{1}{j c(j)}<\infty.
\]
\end{lemma}
\begin{proof}
If $j\ge s_n$, each index $i$ in~\eqref{weight-functions} satisfies either $i\ge n$ or $j/m_i\ge2^{n+4}$. This proves~\eqref{dy-lower}. For each $k\ge0$, the term $i=n$ in the infimum yields
\[
\sum_{2^{-k-1}m<j\le2^{-k}m}w_j^2
\le C(n+1)^4m^2\,4^{-k}(1+k)^4.
\]
Summing in $k$ and adding the terms with $m<j\le5m$ proves~\eqref{dy-head}. Applying $1+|u+v|\le(1+|u|)(1+|v|)$ to $\log(j/m_i)=\log(j/k)+\log(k/m_i)$ and taking infima, we obtain
\begin{equation}\label{weight-comparison}
c(j)\le\left(1+\left|\log\frac{j}{k}\right|\right)^2c(k)\quad(j,k\ge1).
\end{equation}
For $j>5m$ the choice $k=j-2m$ yields~\eqref{shift}, since $j/k<2$. Finally,
\[
\sum_{j\ge1}\frac{1}{j c(j)}
\le\sum_{n\ge0}\frac{1}{(n+1)^2}\sum_{j\ge1}\frac{1}{j(1+|\log\frac{j}{m_n}|)^2}<\infty,
\]
since $\sum_{2^k m_n\le j<2^{k+1}m_n}j^{-1}\le2$ for each $k\in\mathbb Z$, and $1+|\log(j/m_n)|\ge(1+|k|)/2$ there.
\end{proof}

\subsection{The hereditary approximation property}
For $m=m_n$ we estimate the columns of a finite-rank truncation $T_m$ in two ranges. When $j>5m$, the factor $2^{-j}$ in $K_j$ offsets the rank of the singular multiplier. When $j\le5m$, we compare $T_m$ with a row multiplier, which is contractive for every $K_j$.

\begin{lemma}\label{column-est}
Let $B$ be a matrix on $\ell_2$ satisfying
\begin{equation}\label{budget}
\|B\|_{\HS}^2+\sum_{j\ge1}w_j^2\calK_j(B)^2\le1 .
\end{equation}
For $m=m_n$, $n\ge1$, let
\[
\alpha_l:=\left(1-\frac{l}{m}\right)_+,\quad D_m:=\sum_{l\ge0}\alpha_l\chi(2^l|B|),
\quad T_m:=BD_m=\sum_{l\ge0}\alpha_l B_l.
\]
Then there is a constant $C$ independent of $B$ such that
\begin{equation}\label{bound}
\sup_n\sum_i\|T_{m_n}e_i\|_X^2\le C .
\end{equation}
\end{lemma}
\begin{proof}
Since $w_k^2\ge k$ and $\calK_j(B)$ decreases in $j$, we have
\[
\frac{j(j+1)}{2}\calK_j(B)^2\le\sum_{k=1}^j k\calK_k(B)^2\le1 .
\]
In particular, $\calK_j(B)\le2/j$, so Lemma~\ref{strip} applies with $C_0=2$. Let $\mu_{pl}:=\|R_p B_l\|_{\HS}^2$ and $r:=r_n$. We first prove that
\begin{equation}\label{tails}
\sum_{|p-l|>r}|p-l|^2\mu_{pl}\le\frac{C}{n^4}.
\end{equation}
For each integer $d>r$ we have $d^2\le C\sum_{s=r/2}^d s$. Interchanging the nonnegative sums and enlarging the inner index set, we obtain
\[
 \sum_{|p-l|>r}|p-l|^2\mu_{pl}
 \le C\sum_{s\ge\frac{r}{2}}s\sum_{|p-l|\ge s}\mu_{pl}.
\]
We apply Lemma~\ref{far} to the inner sum. Since $r=16s_n$, each $s\ge r/2$ satisfies $\lfloor s/4\rfloor\ge s_n$. At most four values of $s$ correspond to the same $j=\lfloor s/4\rfloor$, and each is at most $4j+3$. Hence
\[
 \sum_{s\ge\frac{r}{2}}s\,\calK_{\lfloor\frac{s}{4}\rfloor}(B)^2
 \le 4\sum_{j\ge s_n}(4j+3)\calK_j(B)^2
 \le C\sum_{j\ge s_n} j\calK_j(B)^2.
\]
Combining these estimates, we obtain
\[
\sum_{|p-l|>r}|p-l|^2\mu_{pl}
\le C\sum_{s\ge\frac{r}{2}}s2^{-s}
+C\sum_{j\ge s_n} j\calK_j(B)^2
\le C r2^{-\frac{r}{2}}+Cn^{-4}.
\]
In the second inequality we used $w_j^2\ge n^4 j$ for $j\ge s_n$ by~\eqref{dy-lower}, together with~\eqref{budget}. Since $r\ge2^{n+8}$, this proves~\eqref{tails}.

Suppose first that $j>5m$ and let $k:=j-2m$. The multiplier $D_m$ is a contraction. Since $\alpha_l=0$ for $l\ge m$ and $\chi(t)=0$ for $t\le1/2$, it vanishes on the spectral subspace of $|B|$ corresponding to $[0,2^{-m}]$. Hence
\[
\rk D_m\le2^{2m}\|B\|_{\HS}^2\le2^{2m},\quad \|D_m\|_{\HS}\le2^m.
\]
Choose $V$ as in~\eqref{K-choice} with $j$ replaced by $k$. Applying the Cauchy--Schwarz Inequality to the expansion of $VD_me_i$ in the columns of $V$ gives
\[
\|VD_me_i\|_1\le L(V)\|D_me_i\|_2,\quad
L(VD_m)\le L(V)\|D_m\|_{\HS}.
\]
By~\eqref{K} with $G=VD_m$,
\[
\calK_j(T_m)\le\|(B-V)D_m\|_{\HS}+2^{-j}L(VD_m)
\le (2+2^{1-m})\calK_k(B).
\]
It follows from~\eqref{shift} and~\eqref{budget} that
\[
\sum_{j>5m}w_j^2\calK_j(T_m)^2\le C\sum_{k>3m}w_k^2\calK_k(B)^2\le C.
\]

For $j\le5m$ we compare $T_m$ with $C_m:=\sum_p\alpha_pR_p B$. Since the rows omitted by the projections $R_p$ are zero, we have
\[
m(T_m-C_m)=\sum_{p,l}m(\alpha_l-\alpha_p)R_p B_l,
\]
and $m|\alpha_l-\alpha_p|\le\min(m,|l-p|)$. Denote the part of this sum with $|l-p|>r$ by $U$. Combining~\eqref{overlap} and~\eqref{tails}, we obtain
\[
 \|U\|_{\HS}^2\le 2\sum_{|p-l|>r}|p-l|^2\mu_{pl}\le Cn^{-4}.
\]
On the remaining bands the coefficients have modulus at most $r$. Apply Lemma~\ref{strip} to $m(T_m-C_m)-U$ with $\varepsilon=n^{-2}$. Since $M(2,r,n^{-2})\le m$ by~\eqref{choice}, the resulting matrix $V$ satisfies
\[
\|m(T_m-C_m)-V\|_{\HS}\le\frac{C}{n^2},\quad L(V)\le m.
\]
Taking $G=V/m$ in~\eqref{K} yields
\[
\calK_j(T_m-C_m)\le\frac{C}{mn^2}+2^{-j}.
\]
Since $\calK_j(C_m)\le\calK_j(B)$, the triangle inequality yields
\[
 \calK_j(T_m)\le\calK_j(B)+\frac{C}{mn^2}+2^{-j}.
\]
Squaring and summing with weights $w_j^2$, we deduce from~\eqref{budget} and~\eqref{dy-head} that
\[
\sum_{j\le5m} w_j^2\calK_j(T_m)^2
\le C\left(1+\frac{(n+1)^4m^2}{m^2 n^4}
+\sum_{j\ge1}4^{-j}w_j^2\right)\le C'.
\]
Combining the estimates for $j>5m$ and $j\le5m$ with $\|T_m\|_{\HS}\le1$, we conclude from~\eqref{space} that
\[
 \sum_i\|T_m e_i\|_X^2
 =\|T_m\|_{\HS}^2+\sum_{j\ge1}w_j^2\calK_j(T_m)^2\le C.
\]
Here the equality follows by interchanging two sums of nonnegative terms. This proves~\eqref{bound}.
\end{proof}

We now apply~\eqref{bound} to a hypothetical representation of zero on a subspace $W$. We take all finite-rank traces on $\ell_2$, so the argument does not presuppose the AP on $W$. The column estimate allows us to pass to the limit in the diagonal sums.

\begin{proposition}\label{hap}
Every closed subspace of $X$ has the AP.
\end{proposition}
\begin{proof}
Suppose a closed subspace $W\subseteq X$ fails the AP. Choose $(z_i,h_i)$ as in~\eqref{zero-series}, omitting zero terms. Let
\[
D:=\sum_i\|z_i\|_X\|h_i\|,\quad
t_i:=\left(\frac{\|h_i\|}{D\|z_i\|_X}\right)^{\frac{1}{2}}.
\]
Replacing $(z_i,h_i)$ by $(a_i,g_i):=(t_iz_i,t_i^{-1}h_i)$ preserves~\eqref{zero-series} and ensures that
\[
\sum_i\|a_i\|_X^2=1,\quad \sum_i\|g_i\|^2=D^2.
\]
Let $\iota:W\to\ell_2$ be the coordinate inclusion, which is contractive by~\eqref{space}. Define
\[
B_W:\ell_2\to W,\quad B_W c:=\sum_i c_i a_i,\quad B:=\iota B_W.
\]
By the Cauchy--Schwarz Inequality, $\sum_i|c_i|\|a_i\|_X\le\|c\|_2$, so the series converges in $W$ and $\|B_W\|\le1$. By~\eqref{space},
\[
 \|B\|_{\HS}^2+\sum_{j\ge1}w_j^2\calK_j(B)^2
 =\sum_i\|a_i\|_X^2=1.
\]
Thus Lemma~\ref{column-est} applies to $B$.

Define $H:W\to\ell_2$ by $Hw=(g_i(w))_i$. Since $\sum_i\|g_i\|^2=D^2$, we have $\|H\|\le D$. The middle identity in~\eqref{zero-series} implies $B_WH=0$. Thus $H(W)\subseteq\ker B_W=\ker B$, and the multiplier $D_m$ of Lemma~\ref{column-est} vanishes on $H(W)$. For $m=m_n$, we use the finite rank of $D_m$ and cyclicity of the trace on $\ell_2$ to write
\[
 \sum_i g_i(B_WD_me_i)=\tr_{\ell_2}(HB_WD_m)
 =\tr_{\ell_2}(D_mHB_W)=0.
\]
All traces in this identity are taken on $\ell_2$ and require no approximation property of $W$.

Let $P$ be the orthogonal projection onto $(\ker B)^\perp$. Since $\|D_m\|_{\op}\le1$ and $D_m$ vanishes on $\ker B$, we have for each $c\in\ell_2$, as $n\to\infty$,
\[
 \|(D_m-P)c\|_2^2
 =\sum_k\Big|1-\sum_l\alpha_l\chi(2^l\sigma_k)\Big|^2
 |\langle c,v_k\rangle|^2\to0.
\]
Indeed, the inner sum tends to one for each $k$, and the summands are bounded by $|\langle c,v_k\rangle|^2$. Since $\ker B_W=\ker B$, we have $B_W P=B_W$ and hence
\[
\|B_WD_me_i-a_i\|_X=\|B_W(D_m-P)e_i\|_X\le\|(D_m-P)e_i\|_2\to0.
\]
To pass to the limit in the series, we use~\eqref{bound} in the form
\[
 \sup_n\sum_i\|B_WD_{m_n}e_i\|_X^2
 =\sup_n\sum_i\|T_{m_n}e_i\|_X^2\le C,
\]
where we identify $W$ with its image under $\iota$ and use $T_m=\iota B_W D_m$. By the Cauchy--Schwarz Inequality,
\[
\sup_n\sum_{i>L}|g_i(B_WD_{m_n}e_i)|
\le C^{\frac{1}{2}}\left(\sum_{i>L}\|g_i\|^2\right)^{\frac{1}{2}}\to0.
\]
Letting $n\to\infty$ in the first $L$ terms and then $L\to\infty$, we obtain $\sum_i g_i(a_i)=0$, contrary to~\eqref{zero-series}.
\end{proof}

\subsection{A quotient without the approximation property}\label{operator}
Having proved the HAP, we turn to the quotient. We shall specify the rows $f_{ni}$ of $Aq$ in successive coordinate blocks. Each row will vanish on $Y$ and hence descend to $X/Y$ without a change of norm. Since the coordinate vectors of $X$ have the same norm, it suffices for nuclearity to arrange that
\[
 \sum_{n,i}\|f_{ni}\|_{X^*}<\infty.
\]
For a finitely supported functional $v(x)=\sum_i v_i x_i$, we write $\|v\|_2$ and $\|v\|_\infty$ for the corresponding norms of its coefficient sequence. If $\|v\|_2\le1$ and $\|v\|_\infty\le2^{-J}$ for some integer $J\ge2$, then
\begin{equation}\label{flat}
\|v\|_{X^*}\le\frac{C}{J c(J)}.
\end{equation}
Indeed, for $y\in\ell_1$ and $1\le j\le J$,
\[
|v(x)|\le\|x-y\|_2+2^{-J}\|y\|_1\le\|x-y\|_2+2^{-j}\|y\|_1 .
\]
Taking the infimum over $y$ yields $|v(x)|\le K_j(x)$. For $J/2\le j\le J$, applying~\eqref{weight-comparison} to $J,j$ yields $c(j)\ge c(J)/4$. Thus
\[
\|x\|_X^2\ge |v(x)|^2\sum_{\frac{J}{2}\le j\le J}j c(j)^2
\ge 2^{-6}J^2c(J)^2 |v(x)|^2,
\]
which proves~\eqref{flat}.

We use sums and differences of adjacent orthogonal blocks as in~\cite{Davie} and~\cite[(1)]{Sz09}. Let
\[
k_n:=2^n\quad(n\ge0),\quad N_n:=k_{n-1}+k_n\quad(n\ge1).
\]
We divide the coordinates into successive blocks of lengths $N_n$ and denote the $n$th block of $x$ by $x_n$. For each $n$ we choose a real orthogonal matrix $[U_n\ V_n]$, where $U_n$ has $k_{n-1}$ columns and $V_n$ has $k_n$ columns. Let
\[
b_0(x):=0\in\C^{k_0},\quad b_n(x):=\frac{V_n^t x_n+U_{n+1}^t x_{n+1}}{k_n}\quad(n\ge1).
\]
Since the matrices have real entries, their transposes are also their complex Hilbert space adjoints. Each $b_n$ is a continuous complex-linear map on $X$. Let $q$ be the quotient map for
\begin{equation}\label{kernel}
Y:=\bigcap_{n\ge1}\ker b_n,\quad Q:=X/Y,\quad q:X\to Q.
\end{equation}
For $x\in X$, consider the formal sequence of blocks
\begin{equation}\label{blocks}
z_n(x):=V_n b_n(x)-U_n b_{n-1}(x),\quad f_{ni}(x):=(z_n(x))_i\quad(1\le i\le N_n).
\end{equation}
Each block depends only on $qx$. By orthogonality,
\begin{equation}\label{recover-block}
V_n^t z_n(x)=b_n(x),\quad U_{n+1}^t z_{n+1}(x)=-b_n(x).
\end{equation}
These identities explain the choice of signs in~\eqref{blocks}. The first recovers $b_n(x)$ from $z_n(x)$, while their sum gives $b_n(z(x))=0$ as soon as we know that $z(x)\in X$. It remains to show that $qx\mapsto z(x)$ defines a nuclear operator into $X$. Substituting the expressions for $b_n$ into~\eqref{blocks}, we obtain the two nonzero blocks of the first block row,
\[
\frac{V_1V_1^t}{k_1},\quad \frac{V_1U_2^t}{k_1}.
\]
For $n\ge2$, the blocks in columns $n-1,n,n+1$ are
\begin{equation}\label{three-blocks}
-\frac{U_nV_{n-1}^t}{k_{n-1}},\quad
\frac{V_nV_n^t}{k_n}-\frac{U_nU_n^t}{k_{n-1}},\quad
\frac{V_n U_{n+1}^t}{k_n}.
\end{equation}
All other blocks vanish.

The dual estimate~\eqref{flat} requires rows whose largest entry is small relative to the upper bound on their Euclidean norm. We obtain the extra factor $N_n^{-1/8}$ by adapting the choice of orthogonal columns and signs in~\cite[Section~2, (2.1)--(2.6)]{CGJ}.

\begin{lemma}\label{blocksize}
We can choose the orthogonal matrices $[U_n\ V_n]$ so that the rows in~\eqref{blocks} satisfy
\begin{equation}\label{row-bounds}
\|f_{ni}\|_2\le C N_n^{-1},\quad
\|f_{ni}\|_\infty\le C N_n^{-\frac{9}{8}}\quad(1\le i\le N_n).
\end{equation}
\end{lemma}
\begin{proof}
Every block in row $n$ has operator norm at most $2/k_{n-1}$, including the two blocks for $n=1$. Hence $\|f_{ni}\|_2\le2\sqrt3/k_{n-1}$. For the second estimate we choose the matrices successively. Let $m:=k_{n-1}$ and $N:=N_n=3m$. We use three copies of the normalized Walsh matrix $H_m$, defined by
\[
H_1:=(1),\quad H_{2m}:=\frac{1}{\sqrt2}\begin{pmatrix}H_m&H_m\\ H_m&-H_m\end{pmatrix}.
\]
Let $h_{ja}$ denote column $j$ of the $a$th diagonal block of $I_3\otimes H_m$, extended by zeros. For $1\le j\le m$, choose $a_j$ uniformly in $\{1,2,3\}$ and $\epsilon_j$ uniformly in $\{-1,1\}$, with all choices independent. We define $U_n$ by
\[
 U_ne_j:=\epsilon_j h_{j a_j}\quad(1\le j\le m)
\]
and take the remaining $2m$ columns in their original order for $V_n$.

Fix the choices through level $n-1$, where $n\ge2$. With $v_j:=V_{n-1}e_j$, the middle and left blocks in~\eqref{three-blocks} are, respectively,
\[
\sum_{j=1}^m\sum_{a=1}^3
\frac{1-3\mathbf1_{\{a=a_j\}}}{2m} h_{ja}h_{ja}^t,
\quad -\sum_{j=1}^m\frac{\epsilon_j}{m}h_{j a_j}v_j^t .
\]
Since $\Pr(a=a_j)=1/3$ and $\E\epsilon_j=0$, each entry is a sum of $m$ independent centered terms, one per triple. For fixed row and column indices, at most one of the three products in the middle block is nonzero for each $j$. Since $\|h_{ja}\|_\infty=m^{-\frac{1}{2}}$ and $\|v_j\|_\infty\le(m/2)^{-\frac{1}{2}}$, the terms in the middle and left blocks have modulus at most
\[
 \frac{2}{2m}\cdot\frac{1}{m}=\frac{1}{m^2},
 \quad \frac{1}{m}\cdot\frac{1}{\sqrt m}\cdot\sqrt{\frac{2}{m}}
 =\frac{\sqrt2}{m^2},
\]
respectively. Both bounds are at most $CN^{-2}$.

Let $\xi$ be an entry of either block. In the expansion of $\E|\xi|^8$, independence and centering imply that a term vanishes if any index occurs just once. Thus at most four distinct indices occur in a nonzero term, and there are at most $Cm^4$ such terms. The moment estimate and Markov's Inequality yield
\[
\E|\xi|^8\le C m^4 N^{-16}\le C'N^{-12},\quad
\Pr\{|\xi|>N^{-\frac{9}{8}}\}\le N^9\E|\xi|^8\le C'N^{-3}.
\]
There are at most $2N^2$ entries in the two blocks. By the union bound, the probability that any entry exceeds $N^{-\frac{9}{8}}$ in modulus is at most $2C'/N$. For all sufficiently large $n$ this bound is less than one, uniformly in the choices through level $n-1$. We may therefore choose the matrices successively, making arbitrary choices of the indicated form at the finitely many initial levels and increasing $C$ to cover these levels. Finally, the right block at level $n$ is the negative transpose of the left block at level $n+1$, even for $n=1$. Its entries therefore have modulus at most $CN_{n+1}^{-9/8}=C2^{-9/8}N_n^{-9/8}$. This proves~\eqref{row-bounds}.
\end{proof}

We fix the matrices of Lemma~\ref{blocksize}. For large $n$ let $J:=\lfloor(\log N_n)/8\rfloor$. By~\eqref{row-bounds}, with $C$ dominating both constants,
\[
\left\|\frac{N_n f_{ni}}{C}\right\|_2\le1,\quad
\left\|\frac{N_n f_{ni}}{C}\right\|_\infty\le N_n^{-\frac{1}{8}}\le2^{-J}.
\]
Since $J\asymp n$, applying~\eqref{weight-comparison} in both directions yields $c(J)\asymp c(n)$. By~\eqref{flat}, $\|f_{ni}\|_{X^*}\le C''/(N_n J c(J))$. Hence the $n$th block satisfies
\[
\sum_{i=1}^{N_n}\|f_{ni}\|_{X^*}\le \frac{C'}{n c(n)}.
\]
By Lemma~\ref{weights}, the sum over $n$ is finite. It follows from~\eqref{kernel} and~\eqref{blocks} that every $f_{ni}$ vanishes on $Y$. The quotient norm satisfies $\|qx\|=\inf_{y\in Y}\|x+y\|_X$. Taking the infimum in $|f_{ni}(x)|\le\|f_{ni}\|_{X^*}\|x+y\|_X$ and using $\|qx\|\le\|x\|_X$ for the reverse inequality, we obtain
\[
\bar f_{ni}(qx):=f_{ni}(x),\quad \bar f_{ni}\in Q^*,\quad \|\bar f_{ni}\|_{Q^*}=\|f_{ni}\|_{X^*}.
\]
For the coordinate vectors $e_{ni}$ of block $n$ it follows that
\[
\sum_{n,i}\|e_{ni}\|_X\|\bar f_{ni}\|_{Q^*}
=\|e_1\|_X\sum_{n,i}\|f_{ni}\|_{X^*}<\infty .
\]
Consequently
\[
A:=\sum_{n,i}e_{ni}\otimes\bar f_{ni}:Q\to X
\]
is nuclear and $(Aqx)_n=z_n(x)$ for each $x\in X$.

We now combine Proposition~\ref{hap} with the nuclear representation just obtained. The identities in~\eqref{recover-block} determine the kernel and range condition, while absolute convergence allows us to compute the trace block by block.

\begin{proof}[Proof of Theorem~\ref{main}]
By Subsection~\ref{estimates} and Proposition~\ref{hap}, $X$ is separable and reflexive, has a $1$-symmetric basis and has the HAP. For the nuclear operator $A$ constructed above, we deduce from~\eqref{recover-block} that
\[
Aqx=0\ \Longleftrightarrow\ b_n(x)=0\ \text{for all }n\ge1\ \Longleftrightarrow\ x\in Y,
\]
where the reverse implication also uses~\eqref{blocks}. Moreover,
\[
b_n(Aqx)=\frac{b_n(x)-b_n(x)}{k_n}=0\quad(n\ge1).
\]
Thus $Aqx\in Y$ for every $x$, and $qA=0$ by surjectivity of $q$.

By the nuclear representation of $A$,
\[
 \sum_{n,i}|f_{ni}(e_{ni})|
 \le\sum_{n,i}\|\bar f_{ni}\|_{Q^*}\|e_{ni}\|_X<\infty .
\]
Since $X$ has the AP, we may compute the trace by summing the diagonal blocks. By orthonormality of the columns,
\[
 \tr(V_nV_n^t)=\tr(V_n^tV_n)=k_n,\quad
 \tr(U_nU_n^t)=\tr(U_n^tU_n)=k_{n-1}.
\]
The first diagonal block therefore has trace $k_1/k_1=1$. For $n\ge2$ the trace of the middle block in~\eqref{three-blocks} is $k_n/k_n-k_{n-1}/k_{n-1}=0$. Hence
\[
\tr_X(Aq)=\sum_{n,i}f_{ni}(e_{ni})
=\tr\left(\frac{V_1V_1^t}{k_1}\right)+\sum_{n\ge2}(1-1)=1.
\]
On $Q$ the corresponding series is $\sum_{n,i}qe_{ni}\otimes\bar f_{ni}$. It represents $qA=0$, yet its diagonal sum is $\sum_{n,i}\bar f_{ni}(qe_{ni})=1$, as in~\eqref{zero-series}.

Proposition~\ref{factor} now implies that $Q$ and $Q^*$ fail the AP and that $(X,Y)$ fails the AP. Hence $X$ is not jointly HAP. Finally, $(Aq)^2=A(qA)q=0$, so the sum of the eigenvalues of $Aq$ is zero, whereas $\tr_X(Aq)=1$.
\end{proof}

\begin{remark}\label{real-quotients}
The answers to Problems~\ref{prob-quot-ap} and~\ref{prob-quot-hap} remain negative over $\R$. Indeed, all the block matrices are real. In the proof of the HAP we can take real singular systems and apply Lemma~\ref{band-perturb} to the complexified Hilbert space matrices. The cutoffs are real on real inputs, and the finite-rank trace identity in Proposition~\ref{hap} holds on real $\ell_2$ as well.
\end{remark}

Returning to the complex case, we apply~\eqref{flat} to the rows of the Fourier matrix to obtain a lower bound for the determinant roots of $X$.

\begin{proposition}\label{fast}
For the space $X$ of Theorem~\ref{main}, let $J=\lfloor\frac{1}{2}\log_2 N\rfloor$. For all sufficiently large $N$,
\[
d_N(X)\ge\Gamma_N(X)\ge c_* J c(J),\quad
\lim_{N\to\infty}\frac{\Gamma_N(X)}{\log N}=\infty
\]
for an absolute $c_*>0$, with $c(J)$ as in~\eqref{weight-functions}.
\end{proposition}
\begin{proof}
For $N$ independent test vectors in~\eqref{det-def}, restrict the functionals to their span $E$. By~\eqref{det-iso}, $\Gamma_N(E)\le d(E,\ell_2^N)\le d_N(X)$. Dependent vectors contribute zero. For the lower bound on $\Gamma_N(X)$ we take
\[
x_j:=\frac{e_j}{\|e_1\|_X},\quad
v_a(e_j):=\frac{1}{\sqrt N}\exp\left(\frac{2\pi\mathrm{i}\,aj}{N}\right)
\quad(1\le a,j\le N)
\]
with each $v_a$ zero off the first $N$ coordinates. The matrix $[v_a(e_j)]$ is unitary. Since $\|v_a\|_2=1$ and $\|v_a\|_\infty=N^{-\frac{1}{2}}\le2^{-J}$, the functionals $f_a=Jc(J)v_a/C$ belong to $B_{X^*}$ by~\eqref{flat}. Therefore
\[
\Gamma_N(X)\ge|\det[f_a(x_j)]|^{\frac{1}{N}}
=\frac{Jc(J)}{C\|e_1\|_X}.
\]
The norm $\|e_1\|_X$ has an absolute upper bound by~\eqref{space} and $c(j)\le(1+\log_2j)^2$. Now $J\asymp\log N$ and $c(J)\to\infty$ by~\eqref{dy-lower}.
\end{proof}

In particular, the estimate $d_N(X)\ge\Gamma_N(X)$ implies that the local Euclidean distances of this example grow faster than $\log N$. We next show that sufficiently slow growth along a subsequence forces the trace formula even on subquotients. These two results leave open the growth rate at which the formula can fail.

\section{Slow local Euclidean growth and the trace formula}\label{s-slow}

To pass from approximation on finite-dimensional subspaces to uniform approximation on compact sets, we need a common norm bound for operators preserving a fixed nest. Proposition~\ref{transfer} bounds the norm linearly in the distortion $D$. The quantitative argument for Theorem~\ref{trace-main} starts with Proposition~\ref{quant-transfer}, which provides the explicit dimension estimate needed for the averaging argument in Section~\ref{averaging-section}. We then prove the trace formula and pass to subquotients.

\subsection{Rank estimates for nest-preserving operators}
For a closed subspace $Y\subseteq X$, let $Q_Y:X\to X/Y$ be the quotient map. For a nest $\F$, $x\in X$ and $f\in X^*$, let
\[
b_{\F}(x,f):=\sup_{Y\in\F}\big\|Q_Y(x\otimes f)|_Y\big\|
=\sup_{Y\in\F}\dist(x,Y)\,\|f|_Y\|.
\]
Indeed, $Q_Y(x\otimes f)y=f(y)Q_Yx$ for $y\in Y$. Hence $b_\F(x,f)=0$ if and only if $x\otimes f\in\A(\F)$. When $b_\F(x,f)$ is small, we can perturb the two factors so that their product preserves every member of the nest.

\begin{lemma}\label{cut}
Let $\F$ be a nest in a reflexive space $X$. If $a,b>0$ and $b_\F(x,f)\le ab$, there are $y\in X$ and $g\in X^*$ with
\[
y\otimes g\in\A(\F),\quad \|y-x\|\le a,\quad \|g-f\|\le b .
\]
\end{lemma}
\begin{proof}
We divide the nest according to the distance from $x$. Let
\[
\mathcal I:=\{Y\in\F:\dist(x,Y)>a\},\quad M:=\overline{\operatorname{span}}\bigcup_{Y\in\mathcal I}Y.
\]
For $Y\in\mathcal I$ we have $\|f|_Y\|\le ab/\dist(x,Y)<b$. Each finite sum of vectors from these spaces belongs to the largest of the finitely many spaces involved. By continuity,
\[
|f(v)|\le b\|v\|\quad(v\in M).
\]
By the Hahn--Banach Theorem, $f|_M$ has an extension $\phi\in X^*$ with $\|\phi\|=\|f|_M\|\le b$. Thus
\[
g:=f-\phi,\quad g|_M=0,\quad\|g-f\|\le b.
\]

If $Y\in\F\setminus\mathcal I$, then $\dist(x,Y)\le a$. A bounded minimizing sequence in $Y$ has a weak cluster point in $Y$ by reflexivity and weak closedness. By weak lower semicontinuity of the norm, this point minimizes the distance to $x$. Thus the sets $Y\cap(x+aB_X)$ are nonempty. They are nested and weakly closed in the weakly compact ball $x+aB_X$, so we can choose
\[
y\in\bigcap_{Y\in\F\setminus\mathcal I}\big(Y\cap(x+aB_X)\big).
\]
Then $\|y-x\|\le a$, and $y\otimes g$ vanishes on the members of $\mathcal I$ and has range in every remaining member.
\end{proof}

We next balance the errors in the two factors to estimate the distance in operator norm.

\begin{corollary}\label{rank-one-distance}
Let $\F$ be a nest in a reflexive space $X$, and let
\[
\mathcal R:=\{y\otimes g:y\in X,\ g\in X^*,\ y\otimes g\in\A(\F)\}.
\]
For $x\in X$, $f\in X^*$ and $u:=b_\F(x,f)$, we have
\[
\dist(x\otimes f,\mathcal R)\le 2\sqrt{\|x\|\|f\|u}+u .
\]
\end{corollary}
\begin{proof}
If $u=0$, then $x\otimes f\in\mathcal R$. Otherwise let
\[
a:=\sqrt{\frac{u\|x\|}{\|f\|}},\quad b:=\frac{u}{a},\quad a\|f\|=b\|x\|.
\]
For the pair $y,g$ from Lemma~\ref{cut},
\begin{align*}
\|x\otimes f-y\otimes g\|
&\le  \|x-y\|\|f\|+\|y\|\|f-g\|\\
&\le  a\|f\|+(\|x\|+a)b=2\sqrt{u\|x\|\|f\|}+u.
\end{align*}
\end{proof}

We use the finite-rank decomposition of~\cite[Theorem~2]{Sp}, in the form proved in~\cite[Section~2, Lemma~1(2)]{FJ} for a complete nest containing $0,X$. In fact, for any nest $\F$ and any $S\in\A(\F)$ of finite rank $r$, we have
\begin{equation}\label{nest-decomposition}
S=\sum_{j=1}^r u_j\otimes f_j,\quad u_j\otimes f_j\in\A(\F)\quad(1\le j\le r).
\end{equation}
Indeed, let $R=S(X)$. The chain $\{R\cap Y:Y\in\F\}$ has at most $r+1$ distinct members, since strict inclusion increases dimension. By extending bases successively, choose a basis $u_1,\ldots,u_r$ of $R$ with coordinate functionals $u_j^*$ such that
\[
 R\cap Y=\operatorname{span}\{u_1,\ldots,u_{k(Y)}\},\quad k(Y)=\dim(R\cap Y).
\]
Let $f_j=u_j^*\circ S$. Since $S(Y)\subseteq R\cap Y$, we have
\[
 j\le k(Y)\ \Longrightarrow\ u_j\in Y,\quad
 j>k(Y)\ \Longrightarrow\ f_j|_Y=0.
\]
Thus each $u_j\otimes f_j$ preserves every $Y\in\F$, proving~\eqref{nest-decomposition}.

We now fix the distortion $D$, the dimension $n$ and the error $\theta$. An approximant on an ultraproduct need not come with representatives preserving the component nests. By the decomposition~\eqref{nest-decomposition}, it suffices to estimate $b_{\F_i}$ for each rank-one summand in each component. Lemma~\ref{cut} then restores exact invariance.

\begin{proposition}\label{transfer}
Let $n$ be a positive integer, and fix $D\ge1$ and $0<\theta\le1/2$. There is an integer $p=p(n,D,\theta)\ge n$ with the following property. If $X$ is reflexive and $d_p(X)\le D$, then for each nest $\F$ in $X$ and each subspace $E\subseteq X$ with $\dim E\le n$, there exists $S\in\A(\F)$ such that
\[
\rk S\le p,\quad \|S\|\le4D,\quad
\|(S-\Id)|_E\|\le\theta .
\]
\end{proposition}
\begin{proof}
The proof is divided into four steps.

Suppose that for some fixed $n,D,\theta$ no integer $p\ge n$ has the stated property. For each $i\ge n$ choose a reflexive space $X_i$, a nest $\F_i$ and a subspace $E_i\subseteq X_i$ with
\[
d_i(X_i)\le D,\quad \dim E_i\le n
\]
such that no $S_i\in\A(\F_i)$ satisfies all three estimates with $p=i$. We construct an approximant of finite rank $r$ on the ultraproduct, with norm at most $2D$ and error less than $\theta/2$. These stricter estimates leave room to perturb its rank-one summands in the component spaces. The resulting ranks will be at most $r$, hence at most $i$ for all sufficiently large $i$.

Fix a free ultrafilter $\U$ on $I_0=\{i\in\N:i\ge n\}$. It contains every cofinite subset of $I_0$. For bounded scalars $a_i$ we write
\[
 L=\lim_\U a_i\quad\Longleftrightarrow\quad
 \{i:|a_i-L|<\varepsilon\}\in\U\quad(\varepsilon>0).
\]
Indeed the compact sets $\overline{\{a_i:i\in A\}}$, $A\in\U$, have the finite intersection property. Any point of their intersection satisfies the displayed condition, since otherwise the complement of one of the indicated sets would belong to $\U$. Disjoint neighborhoods exclude two distinct limits. For the Banach space ultraproduct~\cite{H}, let
\[
\mathcal B:=\{(z_i):z_i\in X_i,\ \|(z_i)\|_\infty:=\sup_i\|z_i\|<\infty\},
\quad\mathcal N:=\{(z_i)\in\mathcal B:\lim_\U\|z_i\|=0\}.
\]
Then
\[
Z:=(X_i)_\U:=\mathcal B/\mathcal N,\quad \|[z_i]\|=\lim_\U\|z_i\|.
\]
Indeed, the ultralimit $L$ on the right is independent of the representative and does not exceed the supremum norm of any representative. Replacing $z_i$ by zero where $\|z_i\|>L+\varepsilon$ leaves the class unchanged and yields a representative with supremum norm at most $L+\varepsilon$. This proves the quotient norm formula. Since $\mathcal N$ is closed in $\mathcal B$, the space $Z$ is complete.

\emph{Step 1.} We construct an equivalent Hilbert norm on $Z$ with distortion at most $2D$. Let $z^1=[z_i^1],\ldots,z^m=[z_i^m]$ be a basis of a finite-dimensional subspace $G\subseteq Z$. For each $i\ge m$, the bound $d_i(X_i)\le D$ allows us to choose a Hilbert norm $|\cdot|_i$ on $\operatorname{span}\{z_i^1,\ldots,z_i^m\}$ with $\|v\|\le |v|_i\le2D\|v\|$. Take the entrywise ultralimit of the Gram matrices of $z_i^1,\ldots,z_i^m$, ignoring the finitely many indices $i<m$. The resulting matrix defines an inner product on $G$, since for $z=\sum_{j=1}^m c_jz^j$ we have
\[
\|z\|^2\le \langle z,z\rangle_G
=\lim_\U\Big|\sum_{j=1}^m c_j z_i^j\Big|_i^2
\le (2D)^2\|z\|^2 .
\]
For each finite-dimensional $G_0\subseteq Z$ let
\[
 \mathcal C(G_0):=\{G\subseteq Z:\dim G<\infty,\ G_0\subseteq G\}.
\]
Since $\mathcal C(G_1)\cap\mathcal C(G_2)=\mathcal C(G_1+G_2)$, these sets have the finite intersection property. Choose an ultrafilter $\mathcal V$ containing them all. For fixed $z,w\in Z$, let $\langle z,w\rangle_G=0$ when $G$ does not contain both vectors. The bound $|\langle z,w\rangle_G|\le (2D)^2\|z\|\|w\|$ allows us to define
\[
\langle z,w\rangle:=\lim_{\mathcal V}\langle z,w\rangle_G,\quad
\|z\|\le |z|:=\langle z,z\rangle^{\frac{1}{2}}\le2D\|z\|.
\]
Each sesquilinear identity holds on the set of all $G$ containing the span of the vectors involved, and hence passes to the limit. The equivalent norm $|\cdot|$ is complete, so $Z$ is reflexive.

We next represent each functional on $Z$ by a bounded family of functionals on the spaces $X_i$. Define
\[
J:(X_i^*)_\U\to Z^*,\quad J([f_i])([x_i]):=\lim_\U f_i(x_i).
\]
The inequality
\[
|\lim_\U f_i(x_i)|\le(\lim_\U\|f_i\|)(\lim_\U\|x_i\|)
\]
shows that the pairing is independent of both representatives and $\|J\|\le1$. Choosing $x_i\in B_{X_i}$ with $f_i(x_i)=|f_i(x_i)|\ge\|f_i\|-1/i$, we obtain
\[
\|J([f_i])\|=\lim_\U\|f_i\|.
\]
To prove surjectivity, fix $z=[z_i]$. For each $i$, the Hahn--Banach Theorem gives $f_i\in B_{X_i^*}$ such that $f_i(z_i)=\|z_i\|$. Hence
\[
\|z\|=\sup_{\phi\in J(B_{(X_i^*)_\U})}|\phi(z)|.
\]
Since $J$ is an isometry, its range is closed in $Z^*$. If the range were proper, the Hahn--Banach Theorem would give a nonzero $z^{**}\in Z^{**}$ vanishing on the range of $J$. By reflexivity, $z^{**}$ is evaluation at some nonzero $z\in Z$. Every functional in the supremum above would then vanish at $z$, forcing $\|z\|=0$. This contradiction proves that $J$ is onto. In particular, every $f\in Z^*$ has a bounded representative $(f_i)$.

\emph{Step 2.} We construct an approximant on $Z$. For $Y_i\in\F_i$ let
\[
(Y_i)_\U:=\{[y_i]:(y_i)\in\mathcal B,\ y_i\in Y_i\text{ for all }i\},\quad
\F_{\rm int}:=\{(Y_i)_\U:Y_i\in\F_i\}.
\]
By the norm formula, each $(Y_i)_\U$ is a complete subspace of $Z$. For two families $(Y_i)$ and $(W_i)$, one of the sets $\{i:Y_i\subseteq W_i\}$ and $\{i:W_i\subseteq Y_i\}$ belongs to $\U$. In the first case, replacing representatives by zero off that set yields $(Y_i)_\U\subseteq(W_i)_\U$. In the second case the reverse inclusion holds. Let $\widehat{\F}$ be the completion of this chain under intersections and closed linear spans.

We approximate the identity on $E:=(E_i)_\U$. Since $0\le\dim E_i\le n$, there is an $m\le n$ such that $\{i:\dim E_i=m\}\in\U$. In fact $m\ge1$, since the zero operator would work for $E_i=0$. For each $i$ in this set choose an Auerbach basis $e_{1i},\ldots,e_{mi}$ of $E_i$. Then
\[
\max_{1\le j\le m}|c_j|\le\Big\|\sum_{j=1}^m c_j e_{ji}\Big\|
\le\sum_{j=1}^m |c_j| .
\]
Extend the $e_{ji}$ by zero elsewhere. The first inequality implies that the classes $[e_{ji}]$ are linearly independent. For each $z\in E$ choose a bounded representative $(z_i)$ with $z_i\in E_i$. On the chosen set of indices we have $z_i=\sum_{j=1}^m c_{ji}e_{ji}$, and the first inequality implies $|c_{ji}|\le\|z_i\|$. Extending the coordinates by zero as well, we deduce from the second inequality that
\[
\left[\sum_{j=1}^m c_{ji}e_{ji}\right]=\sum_{j=1}^m(\lim_\U c_{ji})[e_{ji}].
\]
Thus $\dim E=m$.

To apply the Nest Density Theorem in the separable case, fix a basis $v_1,\ldots,v_m$ of $E$ and let $P_Y$ denote the orthogonal projection onto $Y\in\widehat{\F}$ for the norm $|\cdot|$. For $Y\subseteq W$ and $v\in E$,
\[
|P_Wv-P_Yv|^2=|P_Wv|^2-|P_Yv|^2,\quad P_WP_Y=P_{W\cap Y}.
\]
For fixed $v$, any two points of the orbit $\{P_Yv:Y\in\widehat{\F}\}$ are at distance equal to the square root of the absolute difference of their squared norms. Thus the orbit is separable, since the set of squared norms is a subset of $\R$. Let
\[
H_0:=\overline{\operatorname{span}}\{P_Yv_j:Y\in\widehat{\F},\ 1\le j\le m\}.
\]
Then $H_0$ is separable and contains $E$ since $Z\in\widehat{\F}$. The second identity shows that each $P_Y$ leaves $H_0$ invariant. Since $P_Y$ is self-adjoint, it also leaves $H_0^\perp$ invariant. Hence the orthogonal projection $P_0$ onto $H_0$ satisfies
\[
P_0 P_Y=P_Y P_0,\quad P_0 Y\subseteq Y\cap H_0.
\]

We apply the Erdos Nest Density Theorem~\cite{E}, in the form recalled in~\cite[Section~1]{FJ}, to the completion of the chain
\[
\{Y\cap H_0:Y\in\widehat{\F}\}
\]
in the separable Hilbert space $H_0$. There is a net of finite-rank contractions $A_\alpha$ preserving this nest with $|A_\alpha v-v|\to0$ for each $v\in H_0$. For a finite $\varepsilon$-net $F_\varepsilon$ of the Hilbert unit ball of $E$, we have
\[
\sup_{x\in E,\,|x|\le1}|A_\alpha x-x|
\le 2\varepsilon+\max_{v\in F_\varepsilon}|A_\alpha v-v|.
\]
Choose $\varepsilon<\theta/(16D)$ and then $\alpha$ so that the maximum on the right is less than $\theta/(8D)$. Let $A=A_\alpha$ and define $S=AP_0$. For $Y\in\widehat{\F}$ we have
\[
 S(Y)\subseteq A(Y\cap H_0)\subseteq Y .
\]
Since $P_0|_E=I_E$ and $\|z\|\le|z|\le2D\|z\|$, we obtain
\[
\|S\|\le 2D,\quad
\|(S-I)|_E\|\le 2D\sup_{\substack{x\in E\\ |x|\le 1}}|Ax-x|<\frac{\theta}{2}.
\]

\emph{Step 3.} We estimate the error in invariance for each summand on the component spaces. Applying~\eqref{nest-decomposition} to $S\in\A(\widehat{\F})$ and using Step~1, we obtain
\[
S=\sum_{j=1}^r u_j\otimes f_j,\quad u_j\otimes f_j\in\A(\widehat{\F}),\quad
u_j=[u_{ji}],\quad f_j=J([f_{ji}]).
\]
For each internal subspace $Y=(Y_i)_\U\in\F_{\rm int}$,
\[
\dist(u_j,Y)=\lim_\U\dist(u_{ji},Y_i),\quad
\|f_j|_Y\|=\lim_\U\|f_{ji}|_{Y_i}\|.
\]
For the first equality choose $y_i\in Y_i$ with $\|u_{ji}-y_i\|\le\dist(u_{ji},Y_i)+1/i$. Then $\|y_i\|\le2\|u_{ji}\|+1/i$, so $[y_i]\in Y$. For the second choose $w_i\in B_{Y_i}$ with $|f_{ji}(w_i)|\ge\|f_{ji}|_{Y_i}\|-1/i$. The reverse inequalities follow by taking ultralimits in
\[
 \dist(u_{ji},Y_i)\le\|u_{ji}-z_i\|,\quad
 |f_{ji}(z_i)|\le\|f_{ji}|_{Y_i}\|\|z_i\|
\]
for each bounded family $z_i\in Y_i$.

Fix $j$ and write $b_{ji}:=b_{\F_i}(u_{ji},f_{ji})$. To control this supremum, choose a nearly maximizing subspace in each component \emph{before} taking the ultralimit. This produces a single member of $\widehat{\F}$ to which invariance applies. More precisely, choose $Y_{ji}\in\F_i$ such that
\[
b_{ji}-\frac{1}{i}\le\dist(u_{ji},Y_{ji})\,\|f_{ji}|_{Y_{ji}}\|\le b_{ji}.
\]
As $u_j\otimes f_j$ preserves $Y_j:=(Y_{ji})_\U\in\widehat{\F}$, the two ultralimit identities imply
\begin{equation}\label{defect-id}
\lim_\U b_{ji}=\dist(u_j,Y_j)\,\|f_j|_{Y_j}\|=0 .
\end{equation}

\emph{Step 4.} We now correct each summand. Let $t_{ji}:=\sqrt{b_{ji}}+1/i$. Since $X_i$ is reflexive and $b_{ji}\le t_{ji}^2$, Lemma~\ref{cut} with $a=b=t_{ji}$ yields
\[
v_{ji}\otimes g_{ji}\in\A(\F_i),\quad \|v_{ji}-u_{ji}\|\le t_{ji},\quad\|g_{ji}-f_{ji}\|\le t_{ji}.
\]
The families $(u_{ji})_i$ and $(f_{ji})_i$ are bounded, and $b_{ji}\le\|u_{ji}\|\|f_{ji}\|$. Thus the $t_{ji}$ are bounded and tend to zero along $\U$ by~\eqref{defect-id}. It follows that
\[
\|v_{ji}\otimes g_{ji}-u_{ji}\otimes f_{ji}\|
\le t_{ji}(\|f_{ji}\|+t_{ji})+t_{ji}\|u_{ji}\|\to0
\quad\text{along }\U.
\]
Consequently
\[
S_i:=\sum_{j=1}^r v_{ji}\otimes g_{ji}\in\A(\F_i),\quad
\rk S_i\le r,\quad\sup_i\|S_i\|<\infty.
\]
For each $x=[x_i]\in Z$ we have
\[
[S_i x_i]
=\Big[\sum_{j=1}^{r} f_{ji}(x_i)u_{ji}\Big]
=\sum_{j=1}^{r}\big(\lim_{\U} f_{ji}(x_i)\big)u_j=Sx .
\]
Indeed, the sum is finite and $\lim_\U|f_{ji}(x_i)-f_j(x)|=0$ for each $j$.

To pass to operator norms, consider uniformly bounded operators $L_i:F_i\to X_i$ on subspaces $F_i\subseteq X_i$. Define $L[x_i]=[L_ix_i]$ on $(F_i)_\U$ and choose $w_i\in B_{F_i}$ with $\|L_iw_i\|\ge\|L_i\|-1/i$. Then
\[
\|L[x_i]\|\le(\lim_\U\|L_i\|)\|[x_i]\|,\quad
\|L[w_i]\|=\lim_\U\|L_i\|.
\]
Since $\|[w_i]\|\le1$, these two relations give $\|L\|=\lim_\U\|L_i\|$. Apply this identity first to $S_i$ on $X_i$ and then to $(S_i-\Id)|_{E_i}$ on $E_i$. We obtain
\[
\lim_\U\|S_i\|=\|S\|\le2D,\quad
\lim_\U\|(S_i-\Id)|_{E_i}\|=\|(S-\Id)|_E\|<\frac{\theta}{2}.
\]
Both limits are strictly below the respective thresholds $4D$ and $\theta$. Since $\{i:i\ge r\}$ is cofinite, we have
\[
 I_*:=\{i:i\ge r\}\cap\{i:\|S_i\|\le4D\}
 \cap\{i:\|(S_i-\Id)|_{E_i}\|\le\theta\}\in\U .
\]
Choose $i\in I_*$. Then $\rk S_i\le r\le i$, so $S_i\in\A(\F_i)$ satisfies all three estimates, contrary to the choice of $X_i,\F_i,E_i$.
\end{proof}

The preceding proof yields a bound linear in $D$ for the norm of the approximant. To estimate the dimension required for Theorem~\ref{trace-main}, we now allow a quadratic bound. We first choose a common finite-dimensional range for a finite nest. This makes it possible to pass from local operators to a single operator on $X$ by duality.

\begin{proposition}\label{quant-transfer}
Let $n$ be a positive integer, $D\ge1$ and $0<\theta\le1/2$. Set
\begin{equation}\label{explicit-rank}
\begin{aligned}
 \rho&=\frac{\theta}{96D^2},\qquad
 r=\left\lceil n+(2+1/\rho)(1+2/\rho)^{2n}\right\rceil,\\
 P(n,D,\theta)&=r+r(r+1)+5^{2r}.
\end{aligned}
\end{equation}
Suppose that $d_{P(n,D,\theta)}(X)\le D$. For each finite nest $\F$ in $X$ and each subspace $E\subseteq X$ of dimension at most $n$, there is an $S\in\A(\F)$ with
\[
 \rk S\le r,\qquad \|S\|\le16D^2,\qquad \|(S-I)|_E\|\le\theta.
\]
If $X$ is reflexive, the conclusion holds for every nest.
\end{proposition}
\begin{proof}
The proof is divided into four steps. We may assume $E\ne\{0\}$.

\emph{Step 1.} Adjoin the endpoints and write the finite nest as
$0=Y_0\subsetneq Y_1\subsetneq\cdots\subsetneq Y_m=X$.
Choose a $\rho$-net $\mathcal N$ in $B_E$ with at most $(1+2/\rho)^{2n}$ points. Indeed, the disjoint open balls of radius $\rho/2$ about a maximal $\rho$-separated set lie in $(1+\rho/2)B_E$, and the real dimension is at most $2n$.
For $v\in\mathcal N$ and $0\le k\le\lceil1/\rho\rceil$, let $Y$ be the smallest member with $\dist(v,Y)\le k\rho$. Choose $w_{v,k}\in Y$ with $\|v-w_{v,k}\|\le(k+1)\rho$.
Let $F$ be the span of $E$ and these vectors. Then $\dim F\le r$ and
\begin{equation}\label{common-range}
 \dist(u,F\cap Y_i)\le\dist(u,Y_i)+4\rho\|u\|
 \qquad(u\in E).
\end{equation}
Indeed, for $\|u\|=1$, choose $v$ within $\rho$ of $u$ and take
$k=\lceil\dist(v,Y_i)/\rho\rceil$. Then $w_{v,k}\in F\cap Y_i$ and
$\|u-w_{v,k}\|\le\dist(v,Y_i)+3\rho$. Homogeneity proves the estimate.

\emph{Step 2.} The interpolation we need for a finite nest in Hilbert space follows from a theorem of Katsoulis, Moore and Trent~\cite[Theorem~2]{KMT}. We include a direct construction to track the error on $E$ while keeping the prescribed range $F$.

Let $F\subseteq G\subseteq X$ with $\dim G\le P(n,D,\theta)$. We construct a map $V:G\to F$ satisfying
\begin{equation}\label{local-map}
 V(G\cap Y_i)\subseteq F\cap Y_i,\qquad
 \|V\|\le8D^2,\qquad \|(V-I)|_E\|\le\theta/3.
\end{equation}
Equip $G$ with a Hilbert norm $|\cdot|$ such that $\|x\|\le |x|\le2D\|x\|$. Write $G_i=G\cap Y_i$, $F_i=F\cap Y_i$,
$U_i=G_i\ominus G_{i-1}$ and $W_i=F_i\ominus F_{i-1}$.
With orthogonal projections for this norm put
$J_i=P_{U_i}|_E$ and $K_i=(4D)^{-1}P_{W_i}|_E$.
For $u\in E$, the two tail norms are the Hilbert distances to $G_{i-1}$ and $F_{i-1}$, respectively, with the latter divided by $4D$. Thus~\eqref{common-range} yields
\[
 \left(\sum_{j=i}^m |K_j u|^2\right)^{1/2}
 \le \tfrac12\dist(u,Y_{i-1})+2\rho\|u\|
 \le \tfrac12\left(\sum_{j=i}^m|J_j u|^2\right)^{1/2}+2\rho|u|.
\]
In $G\oplus_2 E\oplus_2 F$, the estimate below shows that $(0,0,u/(4D))$ is no farther from $G_{i-1}\oplus 0\oplus F_{i-1}$ than $(u,4\rho u,0)$ is. This is the interpolation condition in~\cite[Theorem~2]{KMT}. To construct the contraction, take adjoints in the chosen Hilbert norm and set
\[
 B_i=16\rho^2 I_E+\sum_{j=i}^m(J_j^*J_j-K_j^*K_j)
 \quad(1\le i\le m+1).
\]
Squaring the preceding tail estimate and using $(a+b)^2\le2a^2+2b^2$ shows that
\[
 \langle B_iu,u\rangle\ge8\rho^2|u|^2+
 \tfrac12\sum_{j=i}^m|J_ju|^2\qquad (u\in E).
\]
Thus $B_i\ge0$. Put $A_i=B_i^{1/2}$, so that $A_{m+1}=4\rho I_E$. Subtracting consecutive identities for the $B_i$ yields
$|A_{i+1}u|^2+|J_i u|^2=|A_i u|^2+|K_i u|^2$.
Hence the rule
\[
 (A_{i+1}u,J_i u)\longmapsto(A_i u,K_i u)
\]
defines an isometry on its domain. Extend it by zero on the orthogonal complement to a contraction $C_i:E\oplus_2 U_i\to E\oplus_2 W_i$.

Given $b\in E$ and $x=\sum_i x_i$ with $x_i\in U_i$, put $b_{m+1}=b$ and recursively set
$(b_i,z_i)=C_i(b_{i+1},x_i)$ for $i=m,\ldots,1$.
Adding the squared norm inequalities gives
\[
 |b_1|^2+\sum_i|z_i|^2\le |b|^2+|x|^2.
\]
Thus $T(b,x)=\sum_i z_i$ is a contraction in the Hilbert norms. For $u\in E$ the recursion gives $T(4\rho u,u)=u/(4D)$. Set $Vx=4D\,T(0,x)$. If $x\in G_i$, then $x_j=0$ for $j>i$, so the recursion with $b=0$ gives $z_j=0$ for $j>i$. Consequently $Vx\in F_i$. Moreover,
\[
 |Vx|\le4D|x|,\qquad |Vu-u|=4D|T(4\rho u,0)|\le16D\rho|u|.
\]
Returning to the original norm proves~\eqref{local-map}, since $32D^2\rho=\theta/3$.

\emph{Step 3.} We pass to $X$ while keeping the same range space $F$. Put
$\mathcal P=X\widehat\otimes_\pi F^*$ and let $\mathcal W$ be the closed linear span in $\mathcal P$ of
\[
 y\otimes f,\qquad y\in Y_i,\quad f\in F_i^\perp\subseteq F^*,
 \quad 0\le i\le m,
\]
where $F_i^\perp$ is the annihilator of $F_i$ in $F^*$. Under the pairing
$\langle x\otimes f,S\rangle=f(Sx)$, the dual of $\mathcal P$ is $\mathcal L(X,F)$ since $F$ is finite dimensional. Indeed, bounded bilinear forms on $X\times F^*$ correspond isometrically to maps $X\to F^{**}=F$. Thus $\mathcal W^\perp$ consists precisely of maps $S:X\to F$ with $S(Y_i)\subseteq F_i$ for every $i$.

For the inclusion $\iota:E\to F$ and $z\in E\otimes F^*$ we claim that
\begin{equation}\label{tensor-sep}
 |\langle z,\iota\rangle|
 \le \tfrac{\theta}{3}\|z\|_{E\otimes_\pi F^*}
      +16D^2\dist_{\mathcal P}(z,\mathcal W).
\end{equation}
Here we use the image of $z$ in $\mathcal P$ only in the distance term. Fix $\varepsilon>0$ and choose a finite sum $w$ of generators of $\mathcal W$ such that
$\|z+w\|_{\mathcal P}\le\dist_{\mathcal P}(z,\mathcal W)+\varepsilon$.
Group its terms by the subspace $F_i$. There are at most $r+1$ distinct subspaces, since they form a chain in $F$. In each group expand all functionals in one basis of the common annihilator and collect coefficients. Each resulting source vector belongs to the largest $Y_i$ in that group, whose intersection with $F$ is still the same subspace. Hence $w$ is a sum of at most $r(r+1)$ generators.

This representation of $w$ keeps track of the nest constraints. To control the projective norm we use a separate representation of $z+w$. Write $z+w=\sum_l x_l\otimes f_l$ with $\|f_l\|=1$ and
$\sum_l\|x_l\|\le\|z+w\|_{\mathcal P}+\varepsilon$, by the definition of the projective norm. Choose a $1/2$-net $\mathcal M$ in $B_{F^*}$ of size at most $5^{2r}$. Its convex hull contains $\tfrac12 B_{F^*}$, since each real linear functional attains on the net at least half its supremum on the ball, and the Hahn--Banach Theorem separates a point from a compact convex set. Expressing each $f_l/2$ as a convex combination and collecting terms gives
\[
 z+w=\sum_{f\in\mathcal M}v_f\otimes f,\qquad
 \sum_f\|v_f\|\le2\sum_l\|x_l\|.
\]
Take $G$ to be the span of $F$, the source vectors in the grouped representation of $w$, and the $v_f$. Its dimension is at most $P(n,D,\theta)$. The identity for $z+w$ holds in $G\otimes F^*$ as well, since the inclusion into $X\otimes F^*$ is injective. For the map $V$ from Step~2 we have $\langle w,V\rangle=0$. Therefore
\[
\begin{aligned}
 |\langle z,\iota\rangle|
 &\le \|\iota-V|_E\|\,\|z\|_{E\otimes_\pi F^*}
       +|\langle z+w,V\rangle|\\
 &\le \tfrac{\theta}{3}\|z\|_{E\otimes_\pi F^*}
       +16D^2\big(\dist_{\mathcal P}(z,\mathcal W)+2\varepsilon\big).
\end{aligned}
\]
Letting $\varepsilon$ decrease to zero proves~\eqref{tensor-sep}.

The set $\mathcal C=\{S|_E:S\in \mathcal W^\perp,\ \|S\|\le16D^2\}$ is compact in $\mathcal L(E,F)$ by the Banach--Alaoglu Theorem and weak-star continuity of the restriction into this finite-dimensional space. By duality for $\mathcal P/\mathcal W$,
\[
 \sup_{U\in\mathcal C}\operatorname{Re}\langle z,U\rangle
 =16D^2\dist_{\mathcal P}(z,\mathcal W).
\]
Every real linear functional on $\mathcal L(E,F)$ has the form
$U\mapsto\operatorname{Re}\langle z,U\rangle$ with norm $\|z\|_{E\otimes_\pi F^*}$.
If $\iota$ lay outside the compact convex set $\mathcal C+(\theta/3)B_{\mathcal L(E,F)}$, the separation form of the Hahn--Banach Theorem would yield a tensor $z$ such that
\[
 \operatorname{Re}\langle z,\iota\rangle>
 16D^2\dist_{\mathcal P}(z,\mathcal W)+
 \tfrac{\theta}{3}\|z\|_{E\otimes_\pi F^*},
\]
contrary to~\eqref{tensor-sep}. Hence
$\iota\in\mathcal C+(\theta/3)B_{\mathcal L(E,F)}$. The corresponding map $S:X\to F\subseteq X$ has rank at most $r$ and satisfies all the required estimates.

\emph{Step 4.} Suppose $X$ is reflexive. Direct the finite subnests by inclusion and take a weak operator cluster point of the corresponding maps in the ball of radius $16D^2$, which is compact in this topology by reflexivity. For each member of the nest the invariance condition holds eventually and is weak operator closed. The error bound passes to the limit by weak lower semicontinuity. The rank bound passes to the limit as well, since it is equivalent to the vanishing of all determinants $\det[f_i(Sx_j)]_{i,j=1}^{r+1}$, by the Hahn--Banach Theorem.
\end{proof}

\subsection{Approximation under slow Euclidean growth}\label{averaging-section}
The norm bound $16D^2$ in Proposition~\ref{quant-transfer} grows with the allowed distortion $D$. To improve the norm bound at the cost of a larger rank, we adapt the averaging argument of~\cite[Section~2, Lemmas~1 and~2]{JS12}. Fix a uniformly convex norm on $X$ and a nest $\F$. All approximants will belong to $\A(\F)$.

We use uniform convexity at separation $1/2$. Choose $\eta>0$ such that
\[
x,y\in B_X,\quad\|x-y\|\ge\frac{1}{2}
\quad\Longrightarrow\quad
\Big\|\frac{x+y}{2}\Big\|\le1-\eta .
\]
Fix $0<\delta<\min\{1/8,\eta/2\}$. For every nonzero rank-$r$ operator $T$, we cover
\[
K_T:=\{x\in B_X:\|Tx\|\ge(1-\delta)\|T\|\}
\]
by at most $a^r$ subsets of $K_T$ of diameter at most $1/2$, with $a$ independent of $T$.

Normalize $\|T\|=1$ and choose a maximal $\delta/2$-separated set $F$ in the unit ball of its range. The open balls of radius $\delta/4$ about these points are disjoint and lie in the ball of radius $1+\delta/4$. Volume comparison in real dimension $2r$ yields
\[
|F|\left(\frac{\delta}{4}\right)^{2r}\le\left(1+\frac{\delta}{4}\right)^{2r}.
\]
By maximality the balls of radius $\delta/2$ cover the unit ball of the range. Intersect their inverse images with $K_T$. For $x,y$ in the same intersection, $\|Tx-Ty\|\le\delta$, and
\[
\left\|\frac{x+y}{2}\right\|
\ge \left\|\frac{Tx+Ty}{2}\right\|
\ge \|Tx\|-\frac{1}{2}\|Tx-Ty\|
\ge 1-\frac{3}{2}\delta > 1-\eta .
\]
Uniform convexity now implies $\|x-y\|<1/2$. For the covering constant $a$ and the factor $\beta$ in the averaging argument below we may take
\[
a:=\left\lceil\left(1+\frac{4}{\delta}\right)^2\right\rceil,\quad
\beta:=\max\left\{\frac{7}{8},1-\frac{\delta}{2}\right\}<1.
\]

Let $P(n,D,\theta)$ be as in~\eqref{explicit-rank}. It is nondecreasing in $n$. For fixed $a,D,\theta$ define
\begin{equation}\label{ranks-iter}
R_0(n):=P(n,D,\theta),\quad R_{j+1}(n):=R_j(n)+R_j\big(n+a^{R_j(n)}\big).
\end{equation}
The recursion counts two ranks. The first approximant $T$ acts almost as the identity on $E$. The second must do so on the span of $E$ and one representative from each set in the cover of $K_T$, adding at most $a^{R_j(n)}$ dimensions. On $K_T$ we control the second operator by the diameter bound. On $B_X\setminus K_T$ we already have $\|Tx\|<(1-\delta)\|T\|$.

\begin{lemma}\label{iter}
Let $\F$ be a nest in a uniformly convex Banach space $X$. Fix integers $n\ge1$ and $j\ge0$, and let $D\ge1$ and $0<\theta\le1/2$. If $d_{R_j(n)}(X)\le D$, then for every subspace $E\subseteq X$ with $\dim E\le n$ there is an operator $T\in\A(\F)$ such that
\[
\rk T\le R_j(n),\quad
\|T\|\le\max\{8,16D^2\beta^j\},\quad
\|(T-\Id)|_E\|\le\theta .
\]
\end{lemma}
\begin{proof}
We argue by induction on $j$. Since uniformly convex spaces are reflexive, the case $j=0$ follows from Proposition~\ref{quant-transfer}. Assume the assertion at level $j$ for every dimension and suppose $d_{R_{j+1}(n)}(X)\le D$. With $q=n+a^{R_j(n)}$, it follows from~\eqref{ranks-iter} that
\[
 d_{R_j(n)}(X)\le D,\quad d_{R_j(q)}(X)\le D .
\]

For $E=0$ take the zero operator. Otherwise apply the induction hypothesis to $E$ to obtain $T\ne0$, since $\theta<1$. Choose a set $F$ of representatives, one from each nonempty member of the cover of $K_T$. Then
\[
E':=E+\operatorname{span}F,\quad \dim E'\le n+a^{\rk T}\le q.
\]
Applying the induction hypothesis to $E'$ with dimension bound $q$, we obtain $S\in\A(\F)$. In particular,
\[
 \max\{\|T\|,\|S\|\}\le L:=\max\{8,16D^2\beta^j\}.
\]

For the average $U=(T+S)/2$,
\[
\|(U-\Id)|_E\|\le\frac{1}{2}\|(T-\Id)|_E\|+\frac{1}{2}\|(S-\Id)|_E\|\le\theta .
\]
Also $U\in\A(\F)$ and $\rk U\le R_j(n)+R_j(q)=R_{j+1}(n)$. For $x\in B_X\setminus K_T$,
\[
2\|Ux\|\le (1-\delta)\|T\|+\|S\|\le (2-\delta)L .
\]
For $x\in K_T$, choose a representative $y$ in the same member of the cover. Then $\|x-y\|\le1/2$ and $\|Sy\|\le\|y\|+\|(S-I)y\|\le1+\theta\le2$. Since $L\ge8$,
\[
\|Ux\|\le\frac{1}{2}\bigl(\|Tx\|+\|Sy\|+\|S\|\|x-y\|\bigr)
\le \frac{3}{4} L+1 \le \frac{7}{8} L .
\]
The two cases together imply
\[
\|U\|\le\max\left\{1-\frac{\delta}{2},\frac{7}{8}\right\}L
=\max\{8\beta,16D^2\beta^{j+1}\}\le\max\{8,16D^2\beta^{j+1}\}.
\]
\end{proof}

The constants $a$ and $\beta$ depend on the uniformly convex norm. We estimate the number of iterations in~\eqref{ranks-iter} for each fixed pair of constants and show that the same function $h$ works for all such pairs.

\begin{proposition}\label{base}
Let $h$ be as in~\eqref{tower-rate}. If
\[
 \liminf_{n\to\infty}\frac{d_n(X)}{h(n)}<\infty,
\]
then $X$ is a Lidskii space.
\end{proposition}
\begin{proof}
The proof is divided into four steps. We first estimate the dimensions in the averaging argument. We then establish superreflexivity, apply the estimates in a uniformly convex norm and deduce the trace formula.

\emph{Step 1.} Fix a positive integer $m$, an integer $a\ge2$, $0<\theta\le1/2$, $0<\beta<1$ and $C_1\ge1$. For a large integer $N$ set
\[
 H=L(N),\qquad D=C_1h(N),\qquad
 j=\left\lceil\frac{\log(2D^2)}{\log(1/\beta)}\right\rceil .
\]
Then $16D^2\beta^j\le8$. We claim that for the recursion~\eqref{ranks-iter} with parameters $a,D,\theta$,
\begin{equation}\label{rank-budget}
 R_j(m)\le N\qquad\text{for all sufficiently large }N.
\end{equation}
Put $B=\max\{16,m,a,\lceil D\rceil,\lceil1/\theta\rceil\}$. Suppose that $s,B\le T_u$ and write $t=T_u$. For $u$ above an absolute constant $u_0$, formula~\eqref{explicit-rank} with $n=s$ gives
\[
 \rho^{-1}\le96t^3,\qquad
 r\le t+1+(2+96t^3)(1+192t^3)^{2t}\le 2^{t^3}.
\]
The last bound follows by taking logarithms, since the logarithm of the middle expression is $O(t\log t)$. As $P(s,D,\theta)\le 2^{6r}$ and $6\cdot 2^{t^3}\le 2^{2^t}$ for sufficiently large $t$, we have the convenient bounds
\[
 R_0(s)\le T_{u+6},\qquad s+a^s\le t+t^t\le T_{u+3}.
\]
These estimates hold uniformly for $u\ge u_0$ and $s,B\le T_u$.
With the same absolute starting index $u_0$, induction on $k$ yields $R_k(s)\le T_{u+c_k}$ for every $k\ge0$ whenever $u\ge u_0$ and $s,B\le T_u$, where
\[
 c_0=6,\qquad c_{k+1}=2c_k+4,\qquad c_k=10\cdot2^k-4.
\]
Indeed, $R_k(s)\ge s$, so $s+a^{R_k(s)}\le T_{u+c_k+3}$. Applying the induction hypothesis at this new index bounds the second summand in~\eqref{ranks-iter} by $T_{u+2c_k+3}$. The sum is at most $T_{u+2c_k+4}$ since $2T_v\le T_{v+1}$.

This uniformity allows us to take $k=j(N)$ even though $j(N)$ may grow with $N$. Take $u=\max\{u_0,L(B)\}$. As $H\to\infty$, we have $B=O(\log(2+H))$, so $u=o(H)$. Also
\[
 2^j\le 2(2D^2)^{\log 2/\log(1/\beta)}=o(H),
\]
since $D=O(\log(2+H))$ and $\beta$ is fixed. Hence $u+c_j<H$ eventually, and $R_j(m)\le T_{H-1}<N$. This proves~\eqref{rank-budget}.

\emph{Step 2.} We prove that the underlying real space $X_{\R}$ is superreflexive. The same argument applies to a real space with real local Euclidean distances. Choose $B_0\ge1$ and integers $N_i\to\infty$ with $d_{N_i}(X)\le B_0h(N_i)$. We shall use
\[
 h(N)=o\big(\sqrt{\log\log N}\big).
\]
Indeed, for $H=L(N)\ge3$ we have $\log_2\log_2 N>T_{H-3}\ge H-2$, whereas $h(N)\le\log_2(2+H)$.

Let $\mathcal T_m$ be the complete binary tree of depth $m$ with the path metric in which each edge has length one. For a metric space $V$, define
\[
c_V(\mathcal T_m)
:=\inf_{f:\mathcal T_m\hookrightarrow V}
\operatorname{Lip}(f)\operatorname{Lip}(f^{-1}),
\quad
\operatorname{Lip}(f):=\sup_{u\ne v}\frac{d_V(f(u),f(v))}{d_{\mathcal T_m}(u,v)},
\]
where $f^{-1}$ is defined on the image. We use Bourgain's Tree Theorem on superreflexivity~\cite{B} and the Hilbert space distortion estimate recalled in~\cite[Introduction]{LNP}. They give, respectively,
\[
X_{\R}\text{ is superreflexive}\ \Longleftrightarrow\
c_X(\mathcal T_m)\to\infty,
\]
\[
c_{\ell_2}(\mathcal T_m)\ge c_0\sqrt{\log m}\quad(m\ge2).
\]
Since the trees are nested, $c_X(\mathcal T_m)$ is nondecreasing. If the underlying real space $X_{\R}$ were not superreflexive, we could choose embeddings $f_m:\mathcal T_m\to X$ of distortion at most a fixed $D_0$. For large $i$, let
\[
m_i:=\lfloor\log_2 N_i\rfloor-1,\quad
G_i:=\operatorname{span} f_{m_i}(\mathcal T_{m_i}),\quad
\dim G_i\le2^{m_i+1}-1\le N_i.
\]
We take the span over the scalar field of $X$. For every isomorphism $V_i:G_i\to\ell_2^{\dim G_i}$, the distortion of $V_i f_{m_i}$ is at most $D_0\|V_i\|\|V_i^{-1}\|$. A complex Euclidean space has the same metric as its underlying real Hilbert space. Taking the infimum over $V_i$, we obtain
\[
c_0\sqrt{\log m_i}\le D_0 d_{N_i}(X)
\le D_0 B_0 h(N_i)=o\big(\sqrt{\log\log N_i}\big).
\]
This contradicts the fact that $\log m_i$ is comparable to $\log\log N_i$.

\emph{Step 3.} In finite dimension the identity already has finite rank and preserves every nest. Otherwise, Step~2 and the Uniformly Convex Renorming Theorem for superreflexive spaces (see~\cite[Section~2]{JS12}) give an equivalent uniformly convex real norm $\rho$ with $c\|x\|\le\rho(x)\le C\|x\|$ for some $0<c\le C$. For the complex space let
\[
\|x\|':=\sup_{|\zeta|=1}\rho(\zeta x),\quad c\|x\|\le\|x\|'\le C\|x\|.
\]
This is a complex norm. If $\|x\|',\|y\|'\le1$ and $\|x-y\|'\ge\varepsilon$, then
\[
\rho(\zeta x),\rho(\zeta y)\le1,\quad
\rho\big(\zeta(x-y)\big)\ge\frac{c}{C}\varepsilon\quad(|\zeta|=1).
\]
Uniform convexity of $\rho$ therefore yields a common upper bound strictly below one for $\rho(\zeta(x+y)/2)$, and hence for $\|(x+y)/2\|'$. For the local distances in this norm we have, by restriction to finite-dimensional subspaces,
\[
 d'_{N_i}(X)\le\frac{C}{c}d_{N_i}(X)\le C_1 h(N_i),
 \qquad C_1:=B_0C/c .
\]
Fix a nest $\F$ and take $a,\beta$ for $\|\cdot\|'$ as in Lemma~\ref{iter}. For a finite-dimensional $E\subseteq X$ and an integer $\ell\ge2$, apply Step~1 with $m=\max\{1,\dim E\}$ and $\theta=1/\ell$. For $N=N_i$ sufficiently large, the corresponding $D$ and $j$ satisfy
\[
 d'_{R_j(m)}(X)\le d'_{N_i}(X)\le D,\qquad 16D^2\beta^j\le8 .
\]
By Lemma~\ref{iter} there is a finite-rank $S_{E,\ell}\in\A(\F)$ such that
\[
 \|S_{E,\ell}\|'\le8,\qquad \|(S_{E,\ell}-I)|_E\|'\le1/\ell.
\]

We direct the pairs $(E,\ell)$ by inclusion in the first coordinate and the usual order in the second. In the original norm,
\[
\|S_{E,\ell}\|\le\frac{8C}{c},\quad
\|(S_{E,\ell}-\Id)x\|\le \frac{C}{c\ell}\|x\|
\quad(x\in E).
\]
To pass to a nonempty compact set $K\subseteq X$, take a finite $\eta$-net $A\subseteq K$. For $x\in K$ choose $v\in A$ with $\|x-v\|\le\eta$. If $F\supseteq\operatorname{span} A$, then
\[
 \|S_{F,m}x-x\|\le (\|S_{F,m}\|+1)\|x-v\|+\|(S_{F,m}-I)v\|.
\]
It follows that
\[
\sup_{x\in K}\|S_{F,m}x-x\|
\le \left(1+\frac{8C}{c}\right)\eta+\frac{C}{cm}\max_{v\in A}\|v\|.
\]
Choosing $\eta$ small and then $m$ large proves uniform convergence on $K$. Since $\F$ was arbitrary, $X$ has the nest approximation property.

\emph{Step 4.} For the trivial nest $\{0,X\}$ this is precisely the AP. By~\cite[Theorem~3.2]{FJ}, the nest approximation property then implies~\eqref{trace-eq} for each nuclear $T$ with absolutely summable eigenvalues. Thus $X$ is a Lidskii space.
\end{proof}

\subsection{Subquotients and applications}
To pass to subquotients we adapt the argument in~\cite[proof of Theorem~4.1]{JS12}. We lift a finite net in the unit ball of a finite-dimensional subspace of the quotient. The size of the net bounds the dimension of the span of the lifts.

\begin{lemma}\label{quot}
Let $b(n):=5^{2n}$ for $n\ge1$. For every subquotient $Z$ of $X$ we have
\[
d_n(Z)\le 2d_{b(n)}(X),\quad d_n(X^*)\le 2d_{b(n)}(X).
\]
\end{lemma}
\begin{proof}
Let $Z=W/Y$, where $Y\subseteq W\subseteq X$, and let $q:W\to Z$ be the quotient map. Fix a subspace $E\subseteq Z$ with $1\le\dim E\le n$. The volume argument preceding Lemma~\ref{iter} with separation $1/2$ yields a $1/2$-net $D\subseteq B_E$ of cardinality at most $5^{2n}$. For $\varepsilon>0$ choose
\[
w_v\in W,\quad qw_v=v,\quad \|w_v\|\le 1+\varepsilon\quad(v\in D),
\quad F:=\operatorname{span}\{w_v:v\in D\}.
\]
Then $qF\subseteq E$ and $\dim F\le b(n)$. For $z\in B_E$ let $z_0:=z$. Inductively choose $v_j\in D$ so that
\[
\|2^jz_j-v_j\|\le\frac{1}{2},\quad
z_{j+1}:=z_j-2^{-j}v_j,\quad \|z_{j+1}\|\le2^{-j-1}.
\]
Thus $2^jz_j\in B_E$ at every step. The geometric series of lifts converges in $F$, with
\[
w:=\sum_{j\ge0}2^{-j}w_{v_j}\in F,\quad
qw=\lim_{k\to\infty}(z-z_k)=z,\quad
\|w\|\le2(1+\varepsilon).
\]
The induced map satisfies
\[
\widetilde q:F/(F\cap Y)\overset{\sim}{\to}E,\quad
\|\widetilde q\|\le1,\quad\|\widetilde q^{-1}\|\le2(1+\varepsilon).
\]
For a Hilbert norm with $\|v\|\le|v|\le L\|v\|$ on $F$, taking infima over each coset yields
\[
\|[v]\|\le\inf_{y\in F\cap Y}|v-y|\le L\|[v]\|.
\]
The middle expression is the Hilbert norm of the orthogonal projection of $v$ onto $(F\cap Y)^\perp$ in $F$. Taking the infimum over the permissible $L$, we obtain
\[
d(E,\ell_2^{\dim E})\le 2(1+\varepsilon)d_{b(n)}(X).
\]
Letting $\varepsilon\downarrow0$ and taking the supremum over $E$ proves the first assertion.

We next turn to the dual estimate. For $E\subseteq X^*$ with $1\le s=\dim E\le n$, let $f_1,\ldots,f_s$ be a basis and define
\[
R:X\to\C^s,\quad Rx:=(f_1(x),\ldots,f_s(x)),\quad E_\perp:=\ker R.
\]
If $R$ were not onto, a nonzero linear functional vanishing on its range would yield a nontrivial linear dependence among the $f_i$. Thus $\dim(X/E_\perp)=s$. For the quotient map $q:X\to X/E_\perp$, the adjoint $q^*$ is an isometry and
\[
 E\subseteq q^*((X/E_\perp)^*),\quad
 \dim E=\dim (X/E_\perp)^*=s .
\]
The two subspaces therefore coincide. Taking adjoints of isomorphisms and applying the first assertion to $X/E_\perp$, we obtain
\[
d(E,\ell_2^s)\le d(X/E_\perp,\ell_2^s)\le 2d_{b(n)}(X).
\]
\end{proof}

We can now prove Theorem~\ref{trace-main}.

\begin{proof}[Proof of Theorem~\ref{trace-main}]
Suppose $d_{N_i}(X)\le M h(N_i)$ for some $M\ge1$ and $N_i\to\infty$. Step~2 of the proof of Proposition~\ref{base} shows that $X$ is superreflexive, in particular reflexive. This allows us to use the same dimension bound $b(n)=5^{2n}$ for subquotients of $X^*$ as for those of $X$.

We claim that $d_n(Z)\le2d_{b(n)}(X)$ for every subquotient $Z$ of either $X$ or $X^*$. Lemma~\ref{quot} treats subquotients of $X$. Now let $Z=W/Y$ with $Y\subseteq W\subseteq X^*$ and let $q:W\to Z$ be the quotient map. For $E\subseteq Z$ with $1\le\dim E\le n$, put $V=q^{-1}(E)$. Thus $E$ is isometric to $V/Y$. For $M_0\subseteq X^*$ write $(M_0)_\perp=\{x\in X:f(x)=0\text{ for all } f\in M_0\}$. We have an isometric identification
\[
 E^*\cong Y_\perp/V_\perp .
\]
For $x\in Y_\perp$ define $(Jx)(qv)=v(x)$ for $v\in V$. Since $x$ annihilates $Y$, this is well defined and
\[
 |(Jx)(qv)|\le\|x\|\inf_{y\in Y}\|v+y\|=\|x\|\|qv\|.
\]
Thus $J:Y_\perp\to E^*$ is a contraction with kernel $V_\perp$. For $\phi\in E^*$, the quotient norm gives $\|\phi\circ(q|_V)\|=\|\phi\|$. By the Hahn--Banach Theorem, this functional extends from $V$ to $X^*$ with the same norm. Reflexivity identifies the extension with an $x\in Y_\perp$ such that $Jx=\phi$ and $\|x\|=\|\phi\|$. This proves the isometric identification. By finite-dimensional duality and Lemma~\ref{quot},
\[
 d(E,\ell_2^{\dim E})=d(E^*,\ell_2^{\dim E})\le2d_{b(n)}(X).
\]
Taking the supremum proves the claim. Put $n_i=\lfloor(\log_5 N_i)/2\rfloor$. Then $n_i\to\infty$ and
\[
 5^{2n_i}\le N_i<5^{2(n_i+1)}.
\]
If $v=L(n_i)$, then $5^{2(n_i+1)}\le 5^{2(T_v+1)}\le T_{v+2}$ for all large $v$, since $2(T_v+1)\log_2 5\le 2^{T_v}$ eventually. Consequently
\[
 L(n_i)\le L(N_i)\le L(n_i)+2,\qquad h(N_i)\le h(n_i)+1
\]
for all large $i$. Hence $d_{n_i}(Z)\le2d_{5^{2n_i}}(X)\le4M h(n_i)$ eventually. Proposition~\ref{base} applied to $Z$ completes the proof. Taking $Z=X$ answers Problem~\ref{prob-trace}.
\end{proof}

We apply Theorem~\ref{trace-main} to a complexification of the Orlicz space in~\cite[Theorem~3.1]{JS12}. The passage to complex scalars requires a bound in real dimension $2n$ to control complex dimension $n$.

\begin{proof}[Proof of Corollary~\ref{sym}]
With $h$ as in Theorem~\ref{trace-main}, let
\[
 \delta_j:=1+h(\lceil\frac{j}{2}\rceil)\quad(j\ge1).
\]
Since $\delta_j>1$ and $\delta_j\to\infty$, it follows from~\cite[Theorem~3.1]{JS12} that there is a real Orlicz sequence space $V$ such that
\[
V\not\simeq\ell_2,\quad d_j(V)\le\delta_j\le1+h(j)\quad(j\ge1).
\]
By the real case of Step~2 in the proof of Proposition~\ref{base}, $V$ is reflexive. The defining sums $\sum_k M(|x_k|/t)$, with $M$ nondecreasing and $t>0$, are invariant under permutations and monotone in the coordinate moduli. The same holds for the norm. Thus the coordinate truncations of each $x\in V$ form a bounded sequence. By reflexivity they lie in a weakly compact ball, and every weak cluster point agrees with $x$ in each coordinate. Hence the truncations converge weakly to $x$. The closed linear span of the coordinate vectors is weakly closed and therefore equals $V$.

Let $X$ be the completion of the complex finitely supported sequences in the norm
\[
\|z\|_X:=\|(|z_k|)_k\|_V.
\]
The coordinate projections are contractive. By density of the finitely supported sequences, the initial projections converge pointwise to the identity. Thus the coordinate vectors normalized by their common norm form a $1$-symmetric basis $(e_j)$. The real coordinate subspace is isometric to $V$ by the density just proved. If $X$ were isomorphic to a Hilbert space, $V$ would be isomorphic to a closed real subspace of a Hilbert space, a contradiction.

Let $z_1,\ldots,z_n$ be a basis of an $n$-dimensional complex subspace $E\subseteq X$. Define
\[
 F:=\operatorname{span}_{\R}\{\Re z_j,\Im z_j:1\le j\le n\}\subseteq V .
\]
Then $E\subseteq F+iF$ and $\dim_{\R}F\le2n$. Choose a Euclidean norm on $F$ with $\|u\|_V\le |u|\le 2\delta_{2n}\|u\|_V$. For $u,v\in F$ we have
\[
\|u+iv\|_X\le\|u\|_V+\|v\|_V
\le\sqrt2(|u|^2+|v|^2)^{\frac{1}{2}}
\le4\delta_{2n}\|u+iv\|_X.
\]
Indeed, coordinatewise monotonicity implies $\|u\|_V,\|v\|_V\le\|u+iv\|_X$. The expression $\sqrt2(|u|^2+|v|^2)^{\frac{1}{2}}$ is a Hilbert norm on the complexification of $F$, and $E$ is a complex subspace of that space. Its restriction to $E$ shows that
\[
d_n(X)\le4\delta_{2n}=4(1+h(n)).
\]
By Theorem~\ref{trace-main} all subquotients of $X$ and $X^*$ are Lidskii spaces.

We now verify in the complex case the restriction on symmetric bases recalled in~\cite{JS12}. Suppose that $X$ is asymptotically Hilbertian. Choose $C$ and, for each $n$, a finite-codimensional subspace $Y_n\subseteq X$ with $d_n(Y_n)\le C$. By the estimate for $d_n(X)$ above, Step~2 of the proof of Proposition~\ref{base} implies that $X$ is reflexive. Every weak cluster point of $(e_j)$ has all coordinates zero. Weak compactness of $B_X$ therefore implies $e_j\to0$ weakly. For fixed $n$, the quotient $X/Y_n$ is finite dimensional, so
\[
\dist(e_j,Y_n)=\|e_j+Y_n\|_{X/Y_n}\to0.
\]

For $0<\varepsilon<1$, choose $j_1<\cdots<j_n$ and $y_i\in Y_n$ with $\|e_{j_i}-y_i\|\le\varepsilon/n$. By symmetry and contractivity of coordinate projections,
\[
\left\|\sum_{i=1}^n a_i(e_{j_i}-y_i)\right\|
\le\varepsilon\max_i|a_i|
\le\varepsilon\left\|\sum_{i=1}^n a_ie_i\right\|.
\]
Let $E_n:=\operatorname{span}\{e_i:1\le i\le n\}$ and define $T:E_n\to Y_n$ by $Te_i:=y_i$. By symmetry,
\[
(1-\varepsilon)\|u\|\le\|Tu\|\le(1+\varepsilon)\|u\|\quad(u\in E_n).
\]
Thus $d(E_n,\ell_2^n)\le C(1+\varepsilon)/(1-\varepsilon)$, and letting $\varepsilon\downarrow0$ yields $d(E_n,\ell_2^n)\le C$. The initial projections $P_m$ converge to $I$ uniformly on the unit ball of each finite-dimensional $E\subseteq X$, by compactness and $\|P_m\|\le1$. For large $m$ we therefore have
\[
\|(I-P_m)|_E\|<\varepsilon
\quad\Longrightarrow\quad
d(E,\ell_2^{\dim E})\le\frac{d(E_m,\ell_2^m)}{1-\varepsilon}\le\frac{C}{1-\varepsilon}.
\]
Thus all finite-dimensional subspaces of $X$ admit Euclidean norms of uniformly bounded distortion. Taking the ultralimit of the corresponding inner products over the finite-dimensional subspaces, as in Step~1 of the proof of Proposition~\ref{transfer}, we obtain an equivalent Hilbert norm on $X$. Since $X$ is separable and infinite dimensional, $X\simeq\ell_2$, a contradiction. By~\cite[Theorem~3.1 and Corollary~4.1]{JS14}, every $\Gamma$-space is asymptotically Hilbertian and Lidskii. Hence the inclusion of $\Gamma$-spaces in the class of Lidskii spaces is strict. Every Lidskii space has the HAP by~\cite{JS12}. The square-zero operator of trace one in Theorem~\ref{main} proves that this inclusion is also strict.
\end{proof}

\section{Determinants and Hilbertian structure}\label{s-geometry}

We prove the four parts of Theorem~\ref{det-main} in order. A bordered determinant gives a projection onto a prescribed subspace. Interpolating a sequence of blocks then separates convergence of the determinant roots from uniform bounds on Euclidean distances. Repeating a single block gives a prescribed limit for the roots. Finally, we compare determinants of nearby orders to obtain a Hilbert space isomorphism under an eventual linear bound.

\subsection{Bounded determinants and projections}
\begin{proof}[Proof of Theorem~\ref{det-main}(1)]
We follow the determinant argument in~\cite[Appendix]{Mascioni} and~\cite[proof of Proposition~3.3]{JS14}.
Let $E\subseteq X$ have dimension $r\ge1$ and choose an Auerbach basis $(e_i)_{i=1}^r$ of $E$. By the Hahn--Banach Theorem, its coordinate functionals have norm-one extensions $f_i\in X^*$. Define $P$ by
\[
 \|e_i\|=\|f_i\|=1,\quad f_i(e_j)=\delta_{ij},\quad
 Px=\sum_{i=1}^r f_i(x)e_i,\quad P|_E=I_E .
\]
It follows that $P(X)=E$ and $P^2=P$. For $E=\{0\}$ we simply take $P=0$.
For $x\in B_X$ and $f\in B_{X^*}$, we subtract $f(e_i)$ times row $i$ from the last row for each $1\le i\le r$ and obtain
\[
 \det\begin{pmatrix}
 I_r & (f_i(x))_{i=1}^r\\[2pt]
 (f(e_j))_{j=1}^r & f(x)
 \end{pmatrix}
 = f(x)-\sum_{i=1}^r f(e_i)f_i(x)=f((I-P)x).
\]
The test vectors and functionals lie in their respective unit balls. Taking the supremum over $x$ and $f$ yields
\begin{equation}\label{proj}
          \|I-P\|\le G_{r+1}(X),\quad \|P\|\le 1+G_{r+1}(X).
\end{equation}
Suppose $M=\sup_nG_n(X)<\infty$. By~\eqref{proj},
\[
 \sup_{\substack{E\subseteq X\\1\le\dim E<\infty}}
 \inf\{\|Q\|:Q\in\mathcal L(X),\ Q^2=Q,\ Q(X)=E\}\le1+M.
\]
Thus the finite-dimensional subspaces of $X$ are uniformly complemented in $X$. The Lindenstrauss--Tzafriri Complementation Theorem~\cite{LT} implies that $X$ is isomorphic to a Hilbert space.
\end{proof}

\subsection{The asymptotic behavior of determinant roots}
To prove Theorem~\ref{det-main}(2), we first need two facts about complex interpolation. We use Calder\'on's method with its isometric normalization~\cite[Chap.~4]{BL}. Each couple $(U_0,U_1)$ below consists of two norms on the same finite-dimensional complex vector space. For $0<t<1$, let
\[
 U_t=[U_0,U_1]_t,\quad
 \|x\|_{U_t}=\inf_{F(t)=x}\max_{j=0,1}\sup_{s\in\R}\|F(j+is)\|_{U_j}.
\]
The infimum is over bounded continuous functions on $0\le\operatorname{Re}z\le1$ with values in this vector space, analytic in the open strip and tending to zero on each boundary line as $|\operatorname{Im}z|\to\infty$.

\begin{lemma}\label{int}
For $n\ge1$ and $0<t<1$ we have
\begin{equation}\label{logconv}
        \Gamma_n(U_t)\le \Gamma_n(U_0)^{1-t}\Gamma_n(U_1)^t .
\end{equation}
For any finite family of such couples $(U_{0,k},U_{1,k})_{k=1}^m$, one has the isometric identity
\[
 \left[\Big(\bigoplus_{k=1}^m U_{0,k}\Big)_2,
       \Big(\bigoplus_{k=1}^m U_{1,k}\Big)_2\right]_t
 =\Big(\bigoplus_{k=1}^m[U_{0,k},U_{1,k}]_t\Big)_2 .
\]
\end{lemma}
\begin{proof}
If $n>\dim U_0$, both sides of~\eqref{logconv} vanish. Otherwise, consider the $2n$-linear form
\[
 (x_1,\ldots,x_n,f_1,\ldots,f_n)\longmapsto\det[f_i(x_j)]_{i,j=1}^n.
\]
Its norm on $n$ copies of $U_j$ and $n$ copies of $U_j^*$ is $G_n(U_j)$ for $j=0,1$. The two norms are defined on the same finite-dimensional space, so by the Duality Theorem for Complex Interpolation~\cite[Corollary~4.5.2]{BL} we have the isometric identity
\[
 (U_t)^*=[U_0^*,U_1^*]_t.
\]
Applying the Multilinear Interpolation Theorem~\cite[Theorem~4.4.1]{BL} to the determinant form yields
\[
 G_n(U_t)\le G_n(U_0)^{1-t}G_n(U_1)^t.
\]
Taking $n$-th roots proves~\eqref{logconv}.

To prove the second assertion, denote the spaces on the left and right by $W$ and $V$, respectively. For $x=(x_k)\in V$ let $a_k=\|x_k\|_{[U_{0,k},U_{1,k}]_t}$. For $\varepsilon>0$, choose admissible functions $F_k$ with $F_k(t)=x_k$ and boundary norms at most $a_k+\varepsilon$. Then $F=(F_k)$ is admissible for $W$, and
\[
 \|x\|_W\le \max_{j=0,1}\sup_{s\in\R}
     \Big(\sum_k\|F_k(j+is)\|_{U_{j,k}}^2\Big)^{\frac{1}{2}}
 \le\Big(\sum_k(a_k+\varepsilon)^2\Big)^{\frac{1}{2}}.
\]
Letting $\varepsilon\downarrow0$, we obtain $\|x\|_W\le\|x\|_V$. For the reverse inequality we apply this estimate to the dual couples. The Cauchy--Schwarz Inequality and norm attainment in finite dimensions give
\[
 \left(\Big(\bigoplus_{k=1}^m U_{j,k}\Big)_2\right)^*
 =\Big(\bigoplus_{k=1}^m U_{j,k}^*\Big)_2\quad(j=0,1)
\]
isometrically. By the Duality Theorem for Complex Interpolation applied to the sum and to each summand, $\|f\|_{W^*}\le\|f\|_{V^*}$. Hence
\[
 \|x\|_V=\sup_{f\in B_{V^*}}|f(x)|
 \le\sup_{f\in B_{W^*}}|f(x)|=\|x\|_W.
\]
\end{proof}

We next estimate how much a finite-dimensional summand can increase a pairing determinant.

\begin{lemma}\label{sum}
For finite-dimensional spaces $A,B$ and $n\ge1$,
\begin{equation}\label{mixed}
 G_n(A\oplus_2 B)\le
 \sum_{k=0}^{\min(n,\dim A)}\binom{n}{k}^{\!2}G_k(A)G_{n-k}(B).
\end{equation}
In particular, if $h=\dim A$ and $G_s(B)\le b^s$ for $1\le s\le n$, $b\ge1$, then
\begin{equation}\label{head}
    G_n(A\oplus_2 B)\le L_h n^{2h} b^n,\quad
    L_h=1+\sum_{k=1}^h k^{\frac{k}{2}}.
\end{equation}
\end{lemma}
\begin{proof}
Take $(a_j,b_j)\in B_{A\oplus_2 B}$ and $(f_i,g_i)\in B_{(A\oplus_2 B)^*}$ for $1\le i,j\le n$. Their pairing matrix is $S+T$, where
\[
 S=[f_i(a_j)]_{i,j=1}^n,\quad T=[g_i(b_j)]_{i,j=1}^n.
\]
For $I,J\subseteq[n]=\{1,\ldots,n\}$, let $S[I,J]$ denote the corresponding submatrix and let $\sigma(I)=\sum_{i\in I}i$. Expansion by multilinearity in the columns followed by Laplace expansion yields
\[
 \det(S+T)=\sum_{k=0}^n
 \sum_{\substack{I,J\subseteq[n]\\ |I|=|J|=k}}
 (-1)^{\sigma(I)+\sigma(J)}
 \det S[I,J]\,\det T[I^c,J^c],
\]
with empty determinants equal to one. The coordinate projections on both the sum and its dual are contractive, so $a_j\in B_A$, $b_j\in B_B$, $f_i\in B_{A^*}$ and $g_i\in B_{B^*}$. Thus
\[
 |\det S[I,J]|\le G_k(A),\quad
 |\det T[I^c,J^c]|\le G_{n-k}(B).
\]
There are $\binom nk^2$ pairs $(I,J)$, and $\rk S\le\dim A$. Taking absolute values and then the supremum, we obtain~\eqref{mixed}, as in~\cite[Lemma~5.1]{JS14}. For $h=\dim A$, use $G_k(A)\le k^{k/2}$ for $k\ge1$, $\binom nk\le n^k$ and $b\ge1$ to obtain
\[
 G_n(A\oplus_2 B)\le b^n\left(1+
       \sum_{k=1}^{\min(n,h)}n^{2k} k^{\frac{k}{2}}\right)
       \le L_h n^{2h} b^n .
\]
\end{proof}

The construction in Theorem~\ref{det-main}(2) starts with a weak Hilbert space whose finite-dimensional coordinate subspaces have unbounded distances to Euclidean space.
Let $V=T^{(2)}$ be the complex $2$-convexification of the Figiel--Johnson Tsirelson space $T$. Thus $V$ is the completion of the finitely supported complex sequences for the lattice norm
\[
 \|a\|_V=\big\|(|a_i|^2)_i\big\|_T^{\frac{1}{2}}.
\]
The coordinate vectors form a normalized $1$-unconditional basis. The real coordinate subspace $V_{\rm r}$ is a weak Hilbert space and is not isomorphic to a Hilbert space~\cite{ACK,Pisier}.

We verify both assertions over $\C$. If $x_j=u_j+iv_j\in B_V$, then $u_j,v_j\in B_{V_{\rm r}}$ by the lattice norm. For $f_i\in B_{V^*}$ we have
\[
 f_i|_{V_{\rm r}}=g_i+ih_i,\quad g_i,h_i\in B_{V_{\rm r}^*}.
\]
Expanding the determinant first in the columns and then in the rows produces at most $4^n$ real pairing determinants with unimodular coefficients. Hence
\[
 G_n(V)\le4^n G_n(V_{\rm r}),\quad
 \Gamma_n(V)\le4\Gamma_n(V_{\rm r}).
\]
An isomorphism from $V$ onto a complex Hilbert space would restrict to a real isomorphism from $V_{\rm r}$ onto a real Hilbert subspace. This is impossible. The determinant characterization~\cite{Pisier,JS14} and the preceding estimate imply
\[
 C=\sup_{n\ge1}\Gamma_n(V)<\infty .
\]
Let $V_d$ be the span of the first $d$ coordinate vectors and let $H_d=\ell_2^d$ in the same coordinates. Since the coordinate vectors of $T$ have norm one,
\[
 \|a\|_{V_d}^2=\big\|(|a_i|^2)_{i=1}^d\big\|_T
 \le\sum_{i=1}^d|a_i|^2=\|a\|_2^2.
\]
We claim that
\begin{equation}\label{Rd}
 R_d=\sup_{a\ne0}\frac{\|a\|_2}{\|a\|_{V_d}}\to\infty .
\end{equation}
Indeed, the sequence $(R_d)$ is nondecreasing. A uniform bound would make the two norms equivalent on all finitely supported sequences, so the coordinate identity would extend to an isomorphism of $V$ onto $\ell_2$.

In the next proposition the interpolation parameter controls the determinant roots uniformly in the block dimension. For each fixed $t\in(0,1)$, the distance to Hilbert space grows with the dimension.

\begin{proposition}\label{block}
For $d\ge1$ and $0<t<1$, let
\[
 E(d,t)=[H_d,V_d]_t,\quad K=4C.
\]
For every finite-dimensional Hilbert space $H$ we have
\begin{align}
  \Gamma_n(E(d,t)\oplus_2 H)&\le K^t \quad(n\ge1),\label{oneblock}\\
  d(E(d,t),H_d)&=R_d^{\,t}.\label{lower}
\end{align}
\end{proposition}
\begin{proof}
By the Hahn--Banach Theorem, every functional in $B_{V_d^*}$ extends to a functional in $B_{V^*}$. Hence $G_k(V_d)\le G_k(V)\le C^k$ for $k\ge1$. Since $G_k(H)\le1$ and $C\ge1$, it follows from~\eqref{mixed} that
\[
 G_n(V_d\oplus_2 H)\le\sum_{k=0}^n\binom nk^2 C^k
 \le C^n\binom{2n}n\le (4C)^n.
\]
The other endpoint $H_d\oplus_2 H$ is Hilbert. Applying Lemma~\ref{int} to these endpoints yields
\[
 \Gamma_n(E(d,t)\oplus_2 H)
 \le \Gamma_n(H_d\oplus_2 H)^{1-t}\Gamma_n(V_d\oplus_2 H)^t
 \le K^t.
\]
This proves~\eqref{oneblock} uniformly in $d,n$ and $\dim H$.

To prove the lower bound in~\eqref{lower}, note that coordinate sign changes are isometries on both endpoints and hence on $E(d,t)$. The Complex Interpolation Theorem applied to the coordinate maps $\lambda\mapsto\lambda e_i$ and $x\mapsto e_i^*(x)$ gives $\|e_i\|_{E(d,t)}\le1$ and $\|e_i^*\|_{E(d,t)^*}\le1$. Since $e_i^*(e_i)=1$, both norms equal one. Fix an isomorphism $U:E(d,t)\to H_d$. Then $\|Ue_i\|_2\ge\|U^{-1}\|^{-1}$. Averaging over independent symmetric signs $\varepsilon_i$ and using sign invariance, we obtain
\[
 \frac{\|a\|_2^2}{\|U^{-1}\|^2}
 \le\sum_i |a_i|^2\|Ue_i\|_2^2
 =\mathbb E\left\|U\sum_i\varepsilon_i a_i e_i\right\|_2^2
 \le \|U\|^2\|a\|_{E(d,t)}^2 .
\]
For $a\ne0$, let $\rho=\|a\|_2/\|a\|_{V_d}$ and $F(z)=\rho^{z-t}a$. Then $F(t)=a$ and
\[
 \|F(is)\|_2=\|F(1+is)\|_{V_d}
 =\|a\|_2^{1-t}\|a\|_{V_d}^{\,t}\quad(s\in\R).
\]
The functions $e^{\varepsilon(z-t)^2}F(z)$ are admissible for $\varepsilon>0$ and their boundary norms increase by a factor of at most $e^\varepsilon$. Letting $\varepsilon\downarrow0$, we obtain
\[
 \|a\|_{E(d,t)}\le\|a\|_2^{1-t}\|a\|_{V_d}^{\,t}.
\]
Combining the preceding inequalities, we get
\[
 \|U\|\|U^{-1}\|
 \ge \frac{\|a\|_2}{\|a\|_{E(d,t)}}
 \ge \left(\frac{\|a\|_2}{\|a\|_{V_d}}\right)^{t}.
\]
Taking the supremum over $a$ and then the infimum over $U$ yields $d(E(d,t),H_d)\ge R_d^{\,t}$. As with sign changes, interpolation shows that every unimodular coordinate multiplier is an isometry. Thus the basis is $1$-unconditional over $\C$.

For the reverse inequality, interpolation of the coordinate identity in both directions yields
\[
 \|I:H_d\to E(d,t)\|\le 1,\quad
 \|I:E(d,t)\to H_d\|\le R_d^{\,t},
\]
since $\|I:H_d\to V_d\|\le1$ and $\|I:V_d\to H_d\|=R_d$ by~\eqref{Rd}. Thus $d(E(d,t),H_d)\le R_d^{\,t}$, which proves~\eqref{lower}.
\end{proof}

We now choose the blocks in Theorem~\ref{det-main}(2). For $N_j\le n<N_{j+1}$ there are three contributions to $\Gamma_n$. The preceding blocks have fixed total dimension, so Lemma~\ref{sum} controls them once $N_j$ is large. Proposition~\ref{block} controls the $j$th block independently of its dimension, leaving us free to choose $D_j$ large. Each later block is introduced by interpolation with a parameter small enough to control all orders below its own threshold.
\begin{proof}[Proof of Theorem~\ref{det-main}(2)]
Let $\varepsilon_j=2^{-j}$ and $N_0=1$. We choose positive integers $N_j,D_j$ and numbers $0<t_j<1$ inductively. At stage $j$ the dimension $h=\sum_{i<j}D_i$ is fixed. Since $(\log L_h+2h\log n)/n\to0$, we can choose $N_j>N_{j-1}$ so large that
\begin{equation}\label{N}
          (L_h n^{2h})^{\frac{1}{n}}\le e^{\varepsilon_j}
          \quad\text{for every integer }n\ge N_j.
\end{equation}
Next choose $t_j$ small enough that
\begin{equation}\label{t}
     t_j\log K\le\varepsilon_j,\quad
     \frac{1}{2} t_j\log N_j\le\varepsilon_j .
\end{equation}
Finally, by~\eqref{Rd}, we can choose $D_j$ so that $R_{D_j}^{\,t_j}\ge j$. Let
\[
 E_j=E(D_j,t_j),\quad X_0=\Big(\bigoplus_{j\ge1}E_j\Big)_2.
\]
If $U:X_0\to H$ were an isomorphism onto a Hilbert space, its restriction to $E_j$ would map $E_j$ onto the $D_j$-dimensional Hilbert space $U(E_j)$. By~\eqref{lower},
\[
 j\le R_{D_j}^{\,t_j}=d(E_j,\ell_2^{D_j})
       \le\|U\|\|U^{-1}\|\quad(j\ge1),
\]
a contradiction. As a countable $\ell_2$-sum of finite-dimensional spaces, $X_0$ is separable and reflexive. The concatenated block bases form a normalized $1$-unconditional basis.

We first estimate $\Gamma_n$ on finite sums. Fix $N_j\le n<N_{j+1}$ and $M\ge j$ such that $\sum_{i\le M}D_i\ge n$. We replace the Hilbert summands one at a time. For $j\le m\le M$, let
\[
 Z_{m,M}=
 \Big(\bigoplus_{i\le m}E_i\Big)_2\oplus_2
 \Big(\bigoplus_{m<i\le M} H_{D_i}\Big)_2 .
\]
Consider first $Z_{j,M}$. The first $j-1$ blocks have total dimension $h$. By~\eqref{oneblock},
\[
 G_s\Big(E_j\oplus_2\Big(\bigoplus_{j<i\le M}H_{D_i}\Big)_2\Big)
 \le (K^{t_j})^s\quad(s\ge1).
\]
Applying~\eqref{head} with $b=K^{t_j}$ and using~\eqref{N} and~\eqref{t}, we obtain
\begin{equation}\label{first}
     \Gamma_n(Z_{j,M})\le (L_h n^{2h})^{\frac{1}{n}}K^{t_j}
                           \le e^{2\varepsilon_j}.
\end{equation}

For $j<m\le M$, let $W_{m,M}$ be the space obtained from $Z_{m-1,M}$ by replacing $H_{D_m}$ with $V_{D_m}$. It follows from Lemma~\ref{int} that
\[
 Z_{m,M}=[Z_{m-1,M},W_{m,M}]_{t_m}
\]
isometrically. Hadamard's Determinant Inequality gives $\Gamma_n(W_{m,M})\le\sqrt n$. Since $\dim Z_{m-1,M}\ge n$, we also have $\Gamma_n(Z_{m-1,M})\ge1$. Thus~\eqref{logconv} gives
\begin{align*}
 \Gamma_n(Z_{m,M})
  &\le  \Gamma_n(Z_{m-1,M})^{1-t_m}\Gamma_n(W_{m,M})^{t_m}\\
  &\le  \Gamma_n(Z_{m-1,M})\, n^{\frac{t_m}{2}}
 \le \Gamma_n(Z_{m-1,M})\,e^{\varepsilon_m},
\end{align*}
where the last inequality follows from~\eqref{t} since $n<N_{j+1}\le N_m$. Iterating from~\eqref{first} and using $\sum_{m>j}\varepsilon_m=\varepsilon_j$, we obtain uniformly in $M$
\begin{equation}\label{end}
 \Gamma_n\Big(\Big(\bigoplus_{i=1}^M E_i\Big)_2\Big)
 \le \exp\Big(2\varepsilon_j+\sum_{m=j+1}^{M}\varepsilon_m\Big)
 \le e^{3\varepsilon_j}.
\end{equation}
To pass to $X_0$, let $P_M$ be the contractive projection onto the first $M$ blocks. For $x_b\in B_{X_0}$ and $f_a\in B_{X_0^*}$ we have
\[
 P_Mx_b\in B_{P_M X_0},\quad\|f_a|_{P_M X_0}\|\le1,\quad
 \|P_Mx_b-x_b\|^2=\sum_{i>M}\|(x_b)_i\|_{E_i}^2\to0.
\]
By continuity of the determinant and~\eqref{end},
\[
 \big|\det[f_a(x_b)]\big|^{\frac{1}{n}}
   =\lim_{M\to\infty}\big|\det[f_a(P_Mx_b)]\big|^{\frac{1}{n}}
   \le e^{3\varepsilon_j}.
\]
Taking the supremum and applying the Auerbach lower bound yields
\[
       1\le\Gamma_n(X_0)\le e^{3\cdot 2^{-j}}
                         \quad(N_j\le n<N_{j+1}).
\]
As $n\to\infty$, we have $j\to\infty$, so $\Gamma_n(X_0)\to1$. This proves part~(2). In particular, $\log G_n(X_0)=o(n)$. Since $X_0$ is not isomorphic to a Hilbert space, it follows from part~(1) that $\sup_n G_n(X_0)=\infty$.

\end{proof}

\begin{remark}\label{weak-hilbert-example}
Since $\Gamma_n(X_0)\to1$, the roots are bounded. Thus $X_0$ is a weak Hilbert space by~\cite{Pisier}. In particular, $X_0$ is a $\Gamma$-space and hence is both Lidskii and CAH by~\cite[Theorem~3.1 and Corollary~4.1]{JS14}. Theorem~\ref{cah-main} also gives the UAP with projections for $X_0$, although $X_0$ is not isomorphic to a Hilbert space.
\end{remark}

For part~(3), we replace the sequence of different blocks by copies of a single finite-dimensional space.
\begin{proof}[Proof of Theorem~\ref{det-main}(3)]
Fix $L\ge1$ and choose an integer $m\ge2$ with $\sqrt m\ge L$. As $p$ runs from $1$ to $2$, the number $m^{\frac{1}{p}-\frac{1}{2}}$ decreases continuously from $\sqrt m$ to $1$. Choose $p$ and its conjugate exponent $q$ so that
\[
 m^{\frac{1}{p}-\frac{1}{2}}=L,\quad \frac{1}{p}+\frac{1}{q}=1,
\]
with $1/\infty=0$. Group the coordinates of $\ell_2$ into successive blocks of length $m$. The inequalities $\|a\|_2\le\|a\|_p\le L\|a\|_2$ on each block imply
\[
 X_L=\Big(\bigoplus_{j\ge1}\ell_p^m\Big)_2,\quad
 \|x\|_2\le\|x\|_{X_L}\le L\|x\|_2.
\]
By~\eqref{det-iso}, $\Gamma_n(X_L)\le d(X_L,\ell_2)\le L$. For the lower bound, take the coordinate vectors of one block and the functionals represented by the rows of the Fourier matrix
\[
 A=m^{-1/q}\left(\exp\left(\frac{2\pi\mathrm{i}\,ab}{m}\right)\right)_{a,b=0}^{m-1}.
\]
Each row has $\ell_q$-norm one, including the case $q=\infty$. Extending these functionals by zero on the other blocks preserves their norms. By orthogonality,
\[
 AA^*=m^{1-\frac{2}{q}}I_m=L^2I_m,\quad
 |\det A|^2=\det(AA^*)=L^{2m}.
\]
Thus $|\det A|=L^m$.

We repeat the block as in~\cite[proof of Proposition~3.2]{JS14}. For $n=km+r$, $0\le r<m$, use $k$ disjoint copies and append $r$ coordinate pairs from an unused block. The resulting pairing matrix is block diagonal with $k$ copies of $A$ and a final block $I_r$ if $r>0$. Thus
\[
 L^{km}\le G_n(X_L)\le L^n.
\]
For $r=0$ the bounds coincide, so $G_{km}(X_L)=L^{km}$. In particular, $L=\Gamma_m(X_L)\le d(X_L,\ell_2)\le L$. For arbitrary $n$, taking $n$-th roots yields
\[
       L^{1-\frac{r}{n}}\le\Gamma_n(X_L)\le L,\quad 0\le \frac{r}{n}<\frac{m}{n}\to0 .
\]
This proves the asserted limit. In particular, for $m=2,p=1$ we have $G_{2k}=2^k$.
\end{proof}

\subsection{An eventual linear bound on determinants}\label{s-linear}
The example in Theorem~\ref{det-main}(2) satisfies $\log G_n=o(n)$. Can the determinants of a space that is not isomorphic to a Hilbert space grow arbitrarily slowly? To prove part~(4), we compare determinants of orders $m$ through $m+3$. A small increase over these three steps yields a projection of norm close to one onto a subspace where both $G_2$ and $G_3$ are close to one. Lemmas~\ref{rot}--\ref{near-euclidean} convert these bounds into finite-dimensional Euclidean estimates. We then iterate the splitting.

Throughout this subsection let $X$ be infinite dimensional and suppose $G_n(X)\le n$ for all sufficiently large $n$. We write $C$ for an absolute constant that may change from line to line.

Let $Y\subseteq X$ be a closed infinite-dimensional subspace. The Hahn--Banach Theorem gives $G_j(Y)\le G_j(X)$ by norm-preserving extension of the test functionals. We also have $1\le G_j(Y)\le G_{j+1}(Y)$. For the second inequality, append a unit vector in the common kernel of the test functionals and a norm-one functional taking the value one at that vector. The enlarged matrix is block triangular with the same determinant.

\begin{lemma}\label{det-comparison}
Let $Y\subseteq X$ be an infinite-dimensional closed subspace. For $m\ge1$, take $x_1,\ldots,x_m\in B_Y$ and $f_1,\ldots,f_m\in B_{Y^*}$ with $A=[f_i(x_j)]$ and $\Delta=|\det A|>0$. Put
\[
 B=\operatorname{span}\{x_j\},\quad Z=\bigcap_i\ker f_i\subseteq Y.
\]
Then $Y=B\oplus Z$, and the projection $Q$ onto $Z$ along $B$ satisfies
\begin{equation}\label{det-split}
 \|Q\|\le \frac{G_{m+1}(Y)}{\Delta},\qquad
 G_s(Z)\le \frac{G_{m+s}(Y)}{\Delta}\quad(s\ge1).
\end{equation}
\end{lemma}
\begin{proof}
Since $A$ is invertible, we may define
\[
 Qx=x-\sum_{j=1}^m\bigl(A^{-1}(f_i(x))_{i=1}^m\bigr)_j x_j
 \quad(x\in Y).
\]
Then $f_i(Qx)=0$ for every $i$, $Q|_Z=I_Z$ and $Qx_j=0$ for every $j$. Thus $Q$ is the projection onto $Z$ along $B$. For $x\in B_Y$ and $f\in B_{Y^*}$ the Schur complement formula reads
\[
 \det\begin{pmatrix}A&(f_i(x))_i\\ (f(x_j))_j& f(x)\end{pmatrix}
       =(\det A)f(Qx).
\]
Taking the supremum over $x$ and $f$ gives the first estimate. For the second, take $s$ test vectors in $B_Z$ and $s$ test functionals in $B_{Z^*}$. Extend the latter to $Y$ without increasing their norms by the Hahn--Banach Theorem. Appending these vectors and functionals to the original families gives a block triangular matrix. Its upper right block is zero because each $f_i$ vanishes on $Z$. Its determinant is therefore $\det A$ times the test determinant on $Z$. Taking absolute values and then the supremum gives the second estimate.
\end{proof}
We shall choose $m$ and $\Delta$ so that the right-hand sides in~\eqref{det-split} are close to one for $s=2,3$. We first derive the geometric consequences for $Z$.

Our growth assumption implies $\Gamma_j(X)\to1$. By~\cite[Theorem~3.1]{JS14}, $X$ is therefore asymptotically Hilbertian. In particular, every infinite-dimensional closed subspace $Y\subseteq X$ admits complex linear maps $T_N:\ell_2^N\to Y$ such that
\[
 |v|_2\le\|T_Nv\|\le L|v|_2\quad(v\in\C^N)
\]
with $L$ independent of $N$. Indeed, intersect $Y$ with the finite-codimensional subspace provided by the AH condition at dimension $N$ and choose an $N$-dimensional subspace of the intersection. The proof of Lemma~\ref{rot} uses only these uniform embeddings of finite-dimensional Hilbert spaces into $Y$.

The next lemma adjoins two Euclidean directions to a fixed finite-dimensional space while retaining the determinant bounds of $Y$. We need the additional directions to test determinants of orders two and three with the same two-variable norm.

\begin{lemma}\label{rot}
Let $Y\subseteq X$ be infinite dimensional. For each finite-dimensional $E\subseteq Y$ there is a norm $p$ on $E\oplus\C^2$ which agrees with the original norm on $E$, is Euclidean on $\C^2$, depends only on $u$ and $|z|_2$ at $(u,z)$, and satisfies
\[
 G_j(E\oplus\C^2,p)\le G_j(Y)\quad(j\ge1).
\]
\end{lemma}
\begin{proof}
A standard circular complex Gaussian vector $g\in\C^N$ has independent coordinates $(\xi_j+i\eta_j)/\sqrt2$, where all $\xi_j,\eta_j$ are independent standard real Gaussians. In particular $\E|g_j|^2=1$. For a complex $d\times N$ matrix $A$ and $w\in\C^d$, the real Gaussian $\Re(w^*Ag)$ has variance $|A^*w|_2^2/2$. Hence
\[
 \E\exp(i\Re(w^*Ag))=\exp\left(-\frac{w^*AA^*w}{4}\right).
\]
By the Uniqueness Theorem for Characteristic Functions, the distribution of $Ag$ depends only on its covariance $AA^*$. We shall use this fact here and in Lemma~\ref{near-euclidean}.

Take an independent copy $h$ of $g$. Since $\sum_{i=1}^N|g_i|\le\sqrt N\,|g|_2$, we have
\[
 a_N:=\E\|T_Ng\|\ge\E|g|_2\ge \frac{1}{\sqrt N}\sum_{i=1}^N\E|g_i|=\sqrt N\,\E|g_1|.
\]
Consider the random seminorm and its expectation
\[
 p_N(u,z)=\|u+a_N^{-1}T_N(z_1g+z_2h)\|,\quad q_N=\E p_N .
\]
By circular Gaussian invariance, $q_N(u,z)=q_N(u,(|z|_2,0))$. By Jensen's Inequality and symmetry,
\[
 \max\{\|u\|,|z|_2\}\le q_N(u,z)\le\|u\|+|z|_2 .
\]
Indeed, $q_N(0,z)=|z|_2$ and $q_N(u,z)=q_N(-u,z)$, so by convexity $q_N(0,z)\le q_N(u,z)$. The upper bound makes the norms $q_N$ equicontinuous. By the Arzel\`a--Ascoli Theorem on the unit sphere for $\|u\|+|z|_2$, a subsequence converges uniformly there. Homogeneity gives uniform convergence on bounded sets to a norm $p$ with the stated symmetries.

For fixed $(u,z)$ we have $\operatorname{Var}p_N(u,z)\le C L^2|z|_2^2/a_N^2$. Indeed the Lipschitz constant as a function of $(g,h)$ is at most $L|z|_2/a_N$. For completeness, if $F$ is $b$-Lipschitz and $G,G'$ are independent real standard Gaussians, let $G_t=G\cos t+G'\sin t$. For smooth $F$, we apply the Cauchy--Schwarz Inequality to the integral of $\nabla F(G_t)\cdot\dot G_t$ and use the independence of $G_t$ and $\dot G_t$ to obtain
\[
 2\operatorname{Var} F(G)\le\frac{\pi}{2}\int_0^{\frac{\pi}{2}}
 \E|\nabla F(G_t)\cdot\dot G_t|^2\,dt\le\frac{\pi^2}{4}b^2 .
\]
The Lipschitz case follows by smoothing. The real and imaginary coordinates here have variance $1/2$, which only decreases the bound.

Let $S$ be the unit sphere for $\|u\|+|z|_2$ and put $\eta_k=2^{-k-1}$. Fix a finite $\eta_k$-net in $S$. Along the subsequence above choose $N_k>N_{k-1}$, starting with $N_0=0$, so that $\sup_S|q_{N_k}-p|\le\eta_k$ and the probability that $|p_{N_k}-q_{N_k}|>\eta_k$ at any net point is less than one. This is possible by the variance bound, Chebyshev's Inequality and a union bound. Fix a realization for which every net error is at most $\eta_k$.

Write $\eta=\eta_k$ and $M=\sup_S p_{N_k}$. Comparison with a net point gives $M\le1+\eta+\eta M$, whence $M\le(1+\eta)/(1-\eta)$. A second comparison gives $\sup_S|p_{N_k}-q_{N_k}|\le\eta M+2\eta$. Consequently
\[
 \varepsilon_k:=\sup_S|p_{N_k}-p|\le 6\eta_k\to0.
\]
Since $p(u,z)\ge\max\{\|u\|,|z|_2\}\ge1/2$ on $S$, homogeneity implies
\[
 (1-2\varepsilon_k)p\le p_{N_k}\le(1+2\varepsilon_k)p.
\]
Thus for large $k$ the defining linear map into $Y$ is injective and has distortion at most $(1+2\varepsilon_k)/(1-2\varepsilon_k)$. Write $Y_k$ for its range. The Hahn--Banach Theorem gives $G_j(Y_k)\le G_j(Y)$. Applying~\eqref{det-iso} to the isomorphism onto $Y_k$ and letting $k\to\infty$ for each fixed $j$ proves the assertion.
\end{proof}

The next lemma explains why we use determinants of both orders. The bound on $G_2$ controls a sum evaluated at complementary weights $q$ and $1-q$. The bound on $G_3$ controls the corresponding sum when we split $q$ into two weights. Subtracting the sums leads to an approximate additivity relation.

\begin{lemma}\label{two-orders}
Let $Y\subseteq X$ be infinite dimensional and suppose $G_2(Y),G_3(Y)\le e^\delta$ for some $\delta\ge0$. For every finite-dimensional $E\subseteq Y$ we have
\[
 G_2(E\oplus_2\C)\le e^{13\delta}.
\]
\end{lemma}
\begin{proof}
We may suppose that $E\ne\{0\}$. Let $p$ be the norm in Lemma~\ref{rot}. Fix a unit vector $u\in E$. On $\C u\oplus\C^2$ the norm has the form $N(|a|,|z|_2)$ at $(au,z)$ by complex homogeneity and rotational invariance. Here $N$ is a normalized absolute norm on $\C^2$. It may depend on $u$, but the same $N$ works for both dimensions below. For $j=2,3$, set $V_j=\C u\oplus\C^{j-1}$ with the norm induced by $p$. Taking suprema over the phases and the Euclidean direction of $z$ shows that the dual norm on $V_j^*$ has the same form with $N$ replaced by $N^*$. Each coordinate vector and each coordinate functional has norm one. The Hahn--Banach Theorem and Lemma~\ref{rot} give
\[
 G_j(V_j)\le G_j(E\oplus\C^2,p)\le G_j(Y)\le e^\delta .
\]

For $0<q<1$ put
\[
 D(q)=\log\max_{\substack{N(a,b)\le1\\a,b\ge0}}
      \left(\frac{a}{\sqrt q}\right)^q\left(\frac{b}{\sqrt{1-q}}\right)^{1-q},\quad D(0)=D(1)=0.
\]
The function $D$ is continuous on $(0,1)$ by compactness of the unit ball. Comparison with the maximum and sum norms shows that $2|D(q)|\le -q\log q-(1-q)\log(1-q)$, so $D$ is continuous at the endpoints as well. For the dual norm the corresponding function is $-D$. Indeed, at a maximizing pair $(a,b)$ both entries are positive. For $s,t\ge0$ with $N(s,t)\le1$, the directional derivative of the logarithm toward $(s,t)$ is nonpositive, so
\[
 \frac{q(s-a)}{a}+\frac{(1-q)(t-b)}{b}\le0.
\]
Since $N$ is absolute, $(q/a,(1-q)/b)$ is a norm-one supporting functional. For any positive dual pair $(c,d)$ in its unit ball, the weighted arithmetic--geometric mean inequality implies
\[
 \left(\frac{ac}{q}\right)^q\left(\frac{bd}{1-q}\right)^{1-q}\le ac+bd\le1,
\]
with equality for that functional.

Let $j=2$ or $3$, and choose positive $q_i$ with $\sum_{i=1}^j q_i=1$. Take a real orthogonal matrix with columns $(\sqrt{q_i},w_i)$, so $|w_i|_2=\sqrt{1-q_i}$. Use maximizing pairs $(a_i,b_i)$ for $D(q_i)$ and set $c_i=b_i/\sqrt{1-q_i}$. The columns $(a_i,c_i w_i)$ have norm one on $\C u\oplus\C^{j-1}$. Factoring out the $c_i$ and expanding along the first row, we obtain
\[
 \left|\det[(a_i,c_iw_i)]_{i=1}^j\right|
 =\Big(\prod_i c_i\Big)\sum_i\sqrt{q_i}\,\frac{a_i}{c_i}
 \ \ge\ \exp\Big(\sum_i D(q_i)\Big).
\]
The first identity uses the fact that the cofactors of the first row of an orthogonal matrix agree with that row up to a common sign. The inequality follows by applying the weighted arithmetic--geometric mean inequality to $\sum_i q_i a_i/(\sqrt{q_i}c_i)$. The coordinate functionals show that the determinant has modulus at most $G_j(V_j)\le e^\delta$. In the dual of this $j$-dimensional space the same argument applies, since the primal and dual pairing determinants have the same supremum by transposition and finite-dimensional biduality. Thus
\begin{equation}
 \left|\sum_i D(q_i)\right|\le\delta\quad(j=2,3).\label{add}
\end{equation}

For $x,y>0$ with $x+y<1$, subtract the sums in~\eqref{add} for $(x,y,1-x-y)$ and $(x+y,1-x-y)$. Thus $|D(x)+D(y)-D(x+y)|\le2\delta$. For $x+y=1$ the two-term estimate suffices. For $0<x,y<1$ with $x+y>1$, put $r=x+y-1$. The identity
\[
 D(x)+D(y)-D(r)=D(y)+D(1-y)-\big(D(r)+D(1-y)-D(x)\big)
\]
implies $|D(x)+D(y)-D(r)|\le\delta+2\delta$, since $r+1-y=x<1$. Since $D(0)=0$, the three cases combine to yield
\[
 |D(x)+D(y)-D((x+y)\bmod 1)|\le3\delta\quad(0\le x,y<1).
\]
Integration in $y$ cancels the two translates by invariance of Lebesgue measure modulo one. Thus
\[
 |D(x)|=\left|\int_0^1\big(D(x)+D(y)-D((x+y)\bmod 1)\big)\,dy\right|\le3\delta.
\]
For $a,b>0$ with $N(a,b)\le1$, take $q=a^2/(a^2+b^2)$. Both factors inside the maximum defining $D(q)$ then have base $(a^2+b^2)^{1/2}$. Thus $(a^2+b^2)^{1/2}\le e^{D(q)}\le e^{3\delta}$. The same bound holds on the axes by normalization and on the entire unit ball by absoluteness. Applying it to $N^*$ as well and using duality gives
\[
 e^{-3\delta}(\|v\|^2+|z|_2^2)^{\frac{1}{2}}\le p(v,z)
 \le e^{3\delta}(\|v\|^2+|z|_2^2)^{\frac{1}{2}}\quad(v\in E).
\]
Indeed, for $v\ne0$ we take $u=v/\|v\|$ in the preceding argument. The bounds are independent of $u$, and the case $v=0$ follows from $p(0,z)=|z|_2$.
Thus the identity from $(E\oplus\C^2,p)$ to $E\oplus_2\C^2$ has distortion at most $e^{6\delta}$. After restriction to one extra coordinate, it follows from~\eqref{det-iso} that
\[
 G_2(E\oplus_2\C)\le e^{12\delta}G_2(Y)\le e^{13\delta}.
\]
\end{proof}

\begin{lemma}\label{near-euclidean}
Let $Y\subseteq X$ be infinite dimensional and suppose $G_2(Y),G_3(Y)\le e^\delta$ for some $\delta\ge0$. Set $\rho=8\sqrt{e^{13\delta}-1}$. If $\rho<1/2$, then for every $d$-dimensional subspace $V\subseteq Y$, $d\ge1$,
\begin{equation}
 d(V,\ell_2^d)\le
 \left(\frac{1+\rho}{1-\rho}\right)^{\frac{\lceil\log_2(d^2+1)\rceil}{2}}
 \le\exp(C\sqrt\delta\log(d+1)).\label{finite}
\end{equation}
\end{lemma}
\begin{proof}
The proof is divided into two steps. We first derive an approximate parallelogram identity. To control its accumulated error in dimension $d$, we compare two Gaussian sums with the same covariance, built from the two sets of extremal directions for an optimal Euclidean norm.

\emph{Step 1.}
For unit vectors $x,y\in Y$ let $E=\operatorname{span}\{x,y\}$. We use Lemma~\ref{two-orders} on $E\oplus_2\C$. Take norm-one functionals $f,g$ with $f(x)=g(y)=1$, restricted to $E$. Set $a=f(y)$, $b=\overline{g(x)}$, $t=-(a+b)/2$. In $E\oplus_2\C$, pair $(x,1),(y,t)$ with $(f,1),(g,\bar t)$. The determinant is
\[
 2(1+|t|^2)-(a+t)(\bar b+\bar t)
 =2(1+|t|^2)+\frac{|a-b|^2}{4} .
\]
The product of all four norms is $2(1+|t|^2)$. Dividing by this product and using $|t|\le1$, we obtain
\[
 1+\frac{|a-b|^2}{16}\le 1+\frac{|a-b|^2}{8(1+|t|^2)}
 \le G_2(E\oplus_2\C)\le e^{13\delta}.
\]
Hence $|a-b|\le\kappa:=4\sqrt{e^{13\delta}-1}$.
For each $v\in Y$ choose $Jv\in Y^*$ with $\|Jv\|=\|v\|$ and $(Jv)(v)=\|v\|^2$. For nonzero $v,w$, apply the preceding estimate to $v/\|v\|$ and $w/\|w\|$ with the norming functionals $Jv/\|v\|$ and $Jw/\|w\|$, respectively. Multiplying by $\|v\|\|w\|$, we obtain
\[
 |(Jv)(w)-\overline{(Jw)(v)}|\le\kappa\|v\|\|w\|.
\]
The inequality also holds if either vector is zero. Expand $(J(x\pm y))(x\pm y)$ and apply this inequality to each term. After this replacement the two expressions are $\|x\|^2+\|y\|^2\pm\overline{(Jx)(y)+(Jy)(x)}$, so the mixed terms cancel on addition. Each expansion has error at most $\kappa(\|x\|+\|y\|)^2$. Thus, for arbitrary $x,y\in Y$, with $\rho=2\kappa$,
\begin{equation}
 \left|\frac12(\|x+y\|^2+\|x-y\|^2)-(\|x\|^2+\|y\|^2)\right|
 \le\rho(\|x\|^2+\|y\|^2).\label{para}
\end{equation}

\emph{Step 2.} We pass from pairs of vectors to $d$ dimensions.
Choose an optimal Euclidean norm $|\cdot|$ on $V$ and scale it so that the maximum and minimum of $\|v\|$ on $|v|=1$ are $1$ and $1/D$, where $D=d(V,\ell_2^d)$. To see that the infimum is attained, normalize a minimizing sequence of Euclidean norms $|\cdot|_j$ so that
\[
 \|v\|\le |v|_j\le \left(D+\frac{1}{j}\right)\|v\|\quad(v\in V).
\]
In any fixed basis the associated Hermitian matrices have uniformly bounded entries by the Cauchy--Schwarz Inequality. A subsequential limit defines a positive definite form by the lower inequality and has distortion at most $D$ by the upper one. Optimality forces both extrema stated above.

Identify $V$ with $\C^d$ in these Euclidean coordinates. The real space of Hermitian matrices has dimension $d^2$. By Carath\'eodory's Theorem, each point in the convex hull of the matrices $vv^*$ over either extreme set is a convex combination of at most $d^2+1$ of these matrices. Each hull is compact, as it is the continuous image of the product of a compact simplex and $d^2+1$ copies of the corresponding extreme set.

We claim that these two convex hulls intersect. Otherwise, the two hulls are disjoint compact convex sets. By the strict separation form of the Hahn--Banach Theorem, a real linear functional on the space of Hermitian matrices strictly separates them. Since $\tr(vv^*)=1$ on the sphere, we can subtract a scalar multiple of the identity to obtain a Hermitian matrix $H$ with $v^*Hv>0$ on the maximum set and $v^*Hv<0$ on the minimum set. For small $\tau>0$ the form $I+\tau H$ is positive definite. The extrema of the original norm on the new Euclidean unit sphere are the extrema, on $|v|=1$, of
\[
 R_\tau(v)=\frac{\|v\|}{\sqrt{1+\tau v^*Hv}} .
\]
By compactness there are neighborhoods $U_+,U_-$ of the maximum and minimum sets, respectively, and $c>0$ such that $v^*Hv\ge c$ on $U_+$ and $v^*Hv\le-c$ on $U_-$. Hence
\[
 \sup_{U_+}R_\tau\le (1+\tau c)^{-\frac{1}{2}}<1,\quad
 \inf_{U_-}R_\tau\ge D^{-1}(1-\tau c)^{-\frac{1}{2}}>D^{-1}.
\]
On the complement of $U_+$ the original maximum is strictly below $1$, and on the complement of $U_-$ the original minimum is strictly above $D^{-1}$. Both strict bounds persist for small $\tau$ by uniform convergence to $R_0$. The ratio of the new extrema is therefore less than $D$, contradicting optimality.

Representing a point in the intersection in both ways, we obtain probability weights $a_i,b_j$ and maximizing and minimizing Euclidean unit vectors $x_i,y_j$, respectively, with at most $d^2+1$ terms on either side and
\[
 \sum_i a_i x_i x_i^*=\sum_j b_j y_j y_j^* .
\]
Thus for independent standard circular complex Gaussian variables $g_i,g'_j$ the vectors
\[
 \sum_i\sqrt{a_i}\,g_i x_i,\quad \sum_j\sqrt{b_j}\,g'_j y_j
\]
have the same covariance and hence the same distribution. For two independent symmetric random vectors $U,W$ in $V$ with finite second moments, $\E\|U+W\|^2=\E\|U-W\|^2$. By~\eqref{para}, with $S=\E\|U\|^2+\E\|W\|^2$,
\[
 (1-\rho)S\le \E\|U+W\|^2\le (1+\rho)S.
\]
Pad both sums with zeros to length $2^l$, where $l=\lceil\log_2(d^2+1)\rceil$, and combine the terms in disjoint pairs at each of $l$ successive stages. Independence and symmetry persist at each stage. The initial sums of expected squared norms are $1$ and $D^{-2}$, respectively. Comparing the final expectations yields
\[
 (1-\rho)^l\le (1+\rho)^l D^{-2}.
\]
Since $\rho<1/2$ and $\rho\le C\sqrt\delta$ in this range, this proves~\eqref{finite}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{det-main}(4)]
The proof is divided into three steps. We use the growth hypothesis to find successive splittings with summable errors. The key is to control both the Euclidean distortion of each finite-dimensional block and its angle with the remaining subspace.

\emph{Step 1.} We construct a decreasing sequence of subspaces.
Set $\delta_k=10(k+1)2^{-k}$. Choose $k_0\ge4$ so large that for every $k\ge k_0$ we have
\[
 G_{2^{k+1}}(X)\le 2^{k+1},\qquad
 8\sqrt{e^{13\delta_k}-1}<\tfrac12 .
\]
Start with $Y_{k_0}=X$. At step $k\ge k_0$, consider the integers $m=2^k+3j$ with $j\ge0$ and $m+3\le 2^{k+1}$. There are $\lfloor 2^k/3\rfloor\ge 2^k/4$ choices. A telescoping sum shows that at least one such $m$ satisfies
\[
 \log G_{m+3}(Y_k)-\log G_m(Y_k)
 \le 4\cdot2^{-k}(k+1)\log 2.
\]
Indeed, after cancellation of the intermediate terms, the sum is at most $\log G_{2^{k+1}}(X)\le(k+1)\log 2$. Choose $m$ pairs in the respective unit balls of $Y_k$ and $Y_k^*$ with determinant modulus $\Delta\ge e^{-\delta_k/2}G_m(Y_k)$. Since $4\log 2<5$, monotonicity gives, for $s=1,2,3$,
\[
 \frac{G_{m+s}(Y_k)}{\Delta}
 \le e^{\delta_k/2}\frac{G_{m+3}(Y_k)}{G_m(Y_k)}
 \le e^{\delta_k}.
\]
Lemma~\ref{det-comparison} therefore gives
\[
 Y_k=B_k\oplus Y_{k+1},\quad Q_k:Y_k\to Y_{k+1},\quad
 \ker Q_k=B_k,\quad \dim B_k=m,
\]
\[
 \|Q_k\|\le e^{\delta_k},\quad
 G_2(Y_{k+1}),\,G_3(Y_{k+1})\le e^{\delta_k}.
\]
Each new space is closed and still infinite dimensional.

\emph{Step 2.} We compare the splittings with orthogonal sums.
By our choice of $k_0$, Lemma~\ref{near-euclidean} applies in $Y_k$ with $\delta=\delta_{k-1}$ for every $k>k_0$. Since $\dim B_k\le 2^{k+1}$, the exponent in~\eqref{finite} for $B_k$ is at most $C(k+1)\sqrt{\delta_{k-1}}$. This quantity tends to zero, so the distances of the blocks to Euclidean spaces are uniformly bounded. The initial block $B_{k_0}$ has finite dimension and can be treated separately.

For $k>k_0$, take $b\in B_k$ and $y\in Y_{k+1}$. Equip their span with a Euclidean norm $|\cdot|$ satisfying
$\|\cdot\|\le|\cdot|\le D_k\|\cdot\|$, where $D_k=\exp(C\sqrt{\delta_{k-1}}\log3)$. In this norm the restriction of $Q_k$ has norm at most $D_ke^{\delta_k}$. When both vectors are nonzero, minimizing $|y+t b|$ over complex $t$ shows that
\[
 |\langle b,y\rangle|\le \alpha_k |b|\,|y|,\quad
 \alpha_k=\sqrt{1-D_k^{-2}e^{-2\delta_k}} .
\]
In fact $|y|\le D_ke^{\delta_k}|y+t b|$ for every $t$. It follows for all such $b,y$ that
\[
 \frac{1-\alpha_k}{D_k^2}(\|b\|^2+\|y\|^2)
 \le\|b+y\|^2\le
 D_k^2(1+\alpha_k)(\|b\|^2+\|y\|^2).
\]
Here $\alpha_k\le C(\delta_{k-1}^{1/4}+\delta_k^{\frac{1}{2}})$, by $1-e^{-t}\le t$ for $t\ge0$.
The products of the lower and upper factors stay bounded away from zero and infinity since $\sum_{k>k_0}(\log D_k+\alpha_k)<\infty$. The first splitting also has finite comparison constants by boundedness of $Q_{k_0}$ and $I-Q_{k_0}$.

\emph{Step 3.} We obtain a uniform Euclidean estimate on each finite-dimensional subspace without assuming that $\bigcap_k Y_k=\{0\}$. Fix a nonzero finite-dimensional $H\subseteq X$. For $x\in H$ put $y_{k_0}=x$ and define recursively
\[
 y_{k+1}=Q_k y_k,\quad b_k=y_k-y_{k+1}\in B_k.
\]
For $K>k_0$ put $H_K=Q_{K-1}\cdots Q_{k_0}H$ and define the linear map
\[
 J_K:H\longrightarrow\Big(\bigoplus_{k=k_0}^{K-1} B_k\Big)_2\oplus_2 H_K,
 \quad J_Kx=(b_{k_0},\ldots,b_{K-1},y_K).
\]
Let $l_k,u_k$ denote the lower and upper comparison factors in Step~2, with $0<l_k\le1\le u_k$, including the first splitting. Write
\[
 s_j=\sum_{k=k_0}^{j-1}\|b_k\|^2+\|y_j\|^2\quad(k_0\le j\le K).
\]
Since $y_j=b_j+y_{j+1}$, adding the unchanged terms to the estimates in Step~2 yields
\[
 l_j s_{j+1}\le s_j\le u_j s_{j+1}\quad(k_0\le j<K).
\]
The products $\prod_{j\ge k_0}l_j^{-1}$ and $\prod_{j\ge k_0}u_j$ are finite. Taking $A$ to be their maximum and iterating from $s_{k_0}=\|x\|^2$, we obtain
\[
 A^{-1}\|x\|^2\le \|J_Kx\|^2=\sum_{k=k_0}^{K-1}\|b_k\|^2+\|y_K\|^2\le A\|x\|^2 .
\]
Since $\dim H_K\le\dim H$ and $\delta_{K-1}\to0$, we may fix $K$ so large that $d(H_K,\ell_2^{\dim H_K})\le2$ whenever $H_K\ne0$, by~\eqref{finite} in $Y_K$. The index $K$ may depend on $H$. By Step~2 there is a constant $L\ge2$ independent of $H$ and $K$ such that each summand admits a Euclidean norm between its original norm and $L$ times that norm. Denote their Hilbert sum norm by $|\cdot|_2$. Then
\[
 A^{-\frac{1}{2}}\|x\|\le |J_Kx|_2\le LA^{\frac{1}{2}}\|x\|\quad(x\in H).
\]
Thus $x\mapsto |J_Kx|_2$ is a Hilbert norm on $H$ of distortion at most $LA$. Retaining $H_K$ avoids any assumption on the intersection of the $Y_k$.

As in Step~1 of the proof of Proposition~\ref{transfer}, the ultralimit of these inner products defines an equivalent Hilbert norm on $X$.
\end{proof}

By contraposition, every complex Banach space $W$ not isomorphic to a Hilbert space satisfies $G_n(W)>n$ for infinitely many $n$. Thus the answer to the question at the beginning of this subsection is negative. For the space $X_0$ constructed in part~(2) we now have both
\[
 \log G_n(X_0)=o(n)
 \quad\text{and}\quad G_n(X_0)>n\quad\text{for infinitely many }n.
\]
It is therefore natural to ask which subexponential upper bounds on $G_n(W)$ still force $W$ to be isomorphic to a Hilbert space.

\section{Complementation and finite-rank projections}\label{s-projections}

Theorem~\ref{det-main}(1) and Theorem~\ref{cah-main} concern two different projection requirements. For a finite-dimensional subspace $E\subseteq X$, the former produces a projection $P_E$ with $P_E(X)=E$. In the latter we seek a projection $S_E$ with
\[
 E\subseteq S_E(X),\quad \dim S_E(X)<\infty.
\]
In both cases the norm is to be bounded independently of $E$. The space $X_0$ of Theorem~\ref{det-main}(2) shows why the distinction matters. It is CAH, but a uniform norm bound for projections onto all its finite-dimensional subspaces would contradict the uniform complementation theorem~\cite{LT}.

We prove Theorem~\ref{cah-main} directly from the CAH hypothesis. Let $P$ be a projection onto one of the finite-codimensional subspaces $Y$ in the definition of CAH. We keep the identity on $\ker P$ and project $Y$ onto $P(E)$. The latter projection must have norm independent of $\dim E$.

For a finite-dimensional subspace $F\subseteq Y$, define the relative projection constant by
\[
 \lambda(F;Y)=\inf\{\|Q\|:Q\in\mathcal L(Y),\ Q^2=Q,\ Q(Y)=F\}.
\]
The estimate of Johnson and Szankowski~\cite[Corollary~1]{JS12} controls $\lambda(F;Y)$ in terms of local Euclidean distances in dimensions exponential in $r=\dim F$. We use the same trace duality as in the proof of Milman's Lemma~\cite[Lemma~3]{JS12}. We sample $m$ terms from a tensor decomposition. Their ranges, together with $F$, span a space of dimension at most $r+m$.

\begin{lemma}\label{sample-projection}
Let $F\subseteq Y$ have dimension $r\ge1$ and let $m\ge1$ be an integer. If $d_{r+m}(Y)\le C$, then
\begin{equation}\label{proj-local}
 \lambda(F;Y)\le C+2C^2\sqrt{\frac{r}{m}}.
\end{equation}
\end{lemma}
\begin{proof}
Regard $F\otimes F^*$ as a subspace of $Y\otimes F^*$ with the ambient projective norm
\[
 \pi(U)=\inf\Big\{\sum_i\|y_i\|\|a_i\|:
 U=\sum_i y_i\otimes a_i,\quad y_i\in Y,\ a_i\in F^*\Big\},
\]
where the sums are finite. To prove~\eqref{proj-local} it suffices to estimate $|\tr U|$ for $U\in F\otimes F^*$ with $\pi(U)<1$. By the Hahn--Banach Theorem, the trace functional on $F\otimes F^*$ has a norm-preserving extension to $Y\widehat\otimes_\pi F^*$. The extension corresponds to an operator $P:Y\to F^{**}=F$ of the same norm, since its value on $y\otimes a$ is $a(Py)$. For $x\in F$ we have $a(Px)=\tr(x\otimes a)=a(x)$, so $P$ is a projection onto $F$.

Choose a finite decomposition of $U$ of total cost less than one and discard zero terms. Normalize both factors of each remaining term and take the product of their original norms as its weight. Distribute the unused mass equally among terms $0\otimes a_i$ with the $a_i$ forming a normalized basis of $F^*$. We obtain
\[
 U=\sum_i p_i y_i\otimes a_i,\quad p_i>0,\quad \sum_i p_i=1,\quad
 \|y_i\|\le1,\quad \|a_i\|=1 .
\]
The added terms ensure that the $a_i$ span $F^*$. Thus the following formula defines an inner product on $F$, and the Riesz Representation Theorem for Hilbert spaces gives vectors $x_i\in F$ satisfying
\[
 \langle x,z\rangle_0=\sum_i p_i a_i(x)\overline{a_i(z)},\quad
 a_i(x)=\langle x,x_i\rangle_0 .
\]
Write $|x|_0^2=\langle x,x\rangle_0$. For $x,z\in F$ we have
\[
 \left\langle \sum_i p_i a_i(x)x_i,z\right\rangle_0
 =\sum_i p_i a_i(x)\overline{a_i(z)}=\langle x,z\rangle_0 .
\]
Thus the sum represents the identity. Taking traces and using $a_i(x_i)=|x_i|_0^2$, we obtain
\[
 I_F=\sum_i p_i x_i\otimes a_i,\quad \sum_i p_i |x_i|_0^2=r.
\]

Let $A$ take the value $y_i\otimes a_i$ with probability $p_i$, so $\E A=U$. Let $A_1,\ldots,A_m$ be independent copies of $A$ and put $W=m^{-1}\sum_{j=1}^m A_j$. For each $x\in F$ and symmetric signs $\varepsilon_j$ independent of one another and of the samples,
\[
 \E\|(U-W)x\|^2
 \le\frac{4}{m^2}\E\Big\|\sum_{j=1}^m\varepsilon_j A_j x\Big\|^2
 \le\frac{4C^2}{m}|x|_0^2 .
\]
For the first inequality let $(A'_j)$ be an independent copy of $(A_j)$. By Jensen's Inequality and symmetry of the differences,
\[
 m^2\E\|(U-W)x\|^2
 \le \E\Big\|\sum_{j=1}^m\varepsilon_j(A'_j-A_j)x\Big\|^2
 \le4\E\Big\|\sum_{j=1}^m\varepsilon_j A_jx\Big\|^2.
\]
For the second inequality fix the samples. Their ranges span a subspace of dimension at most $m$. On this space choose a Euclidean norm $|\cdot|$ with $\|\cdot\|\le|\cdot|\le C\|\cdot\|$, which is possible by compactness in finite dimension. Averaging over the signs, we obtain
\[
 \E_\varepsilon\Big\|\sum_{j=1}^m\varepsilon_j A_jx\Big\|^2
 \le \sum_{j=1}^m|A_jx|^2
 \le C^2\sum_{j=1}^m\|A_jx\|^2 .
\]
Now use $\E\|Ax\|^2\le\sum_i p_i|a_i(x)|^2=|x|_0^2$.

Averaging the error estimates at the vectors $x_i$ with weights $p_i$, we can choose one realization for which
\[
 \sum_i p_i\|(U-W)x_i\|^2\le \frac{4C^2}{m}\sum_i p_i|x_i|_0^2
 =\frac{4C^2r}{m}.
\]
For these samples let $Z=F+\sum_j\operatorname{ran} A_j$. Since $\dim Z\le r+m$, we may choose a Euclidean norm on $Z$ of distortion at most $C$. The associated orthogonal projection $R:Z\to F$ has norm at most $C$ in the original norm. For each sampled term $A_j=y_i\otimes a_i$ we have $y_i\in\operatorname{ran}A_j\subseteq Z$, so $|\tr(RA_j)|=|a_i(Ry_i)|\le C$. It follows that $|\tr(RW)|\le C$. Also, $U$ takes values in $F$, so $RU=U$. For any $B:F\to F$, the representation of $I_F$ above gives $\tr B=\sum_i p_i a_i(Bx_i)$. Applying this identity to $B=R(U-W)$ and using the Cauchy--Schwarz Inequality, we obtain
\begin{align*}
 |\tr U|&\le|\tr(RW)|+|\tr(R(U-W))|\\
 &\le C+\sum_i p_i|a_i(R(U-W)x_i)|\\
 &\le C+C\Big(\sum_i p_i\|(U-W)x_i\|^2\Big)^{\frac{1}{2}}
 \le C+2C^2\sqrt{\frac{r}{m}}.
\end{align*}
This proves~\eqref{proj-local}.
\end{proof}

For comparison, the finite net argument behind~\cite[Corollary~1]{JS12} yields
\[
 \lambda(F;Y)\le 2d_{r+5^{2r}}(Y)
\]
over the complex field. Indeed, for $U$ as in the proof of Lemma~\ref{sample-projection}, use a $1/2$-net in $B_{F^*}$ as in Step~3 of Proposition~\ref{quant-transfer}. Grouping terms by the net points, we express $U$ as a sum of at most $5^{2r}$ elementary tensors of total cost at most $2$. Let $G$ be the span of $F$ and the first factors of these tensors. A Euclidean norm on $G$ of least distortion induces a projection $R:G\to F$ with $\|R\|\le d_{r+5^{2r}}(Y)$. As $RU=U$, the grouped representation yields $|\tr U|\le2\|R\|$. Trace duality proves the estimate.

For $F=P_n(E)$ and $s=\dim E$, we have $r\le s$. Thus $n=s+5^{2s}$ would suffice in the construction below. Lemma~\ref{sample-projection} allows us to take $n$ proportional to $s$ instead.
\begin{proof}[Proof of the projection estimate in Theorem~\ref{cah-main}]
If $\dim X<\infty$, take $S_E=I$ for every $E$. The constant rank bound $\dim X$ then suffices. Suppose now that $\dim X=\infty$. Let $C,K$ be the CAH constants and fix $E\subseteq X$ with $\dim E=s\ge1$. Set $m=\lceil4C^2s\rceil$ and $n=s+m$. Choose a finite-codimensional subspace $Y=Y_n$ and a projection $P$ onto $Y$ such that
\[
 d_n(Y)\le C,\quad \|P\|\le K.
\]
Let $F=P(E)$. If $r=\dim F>0$, then $r\le s$ and $d_{r+m}(Y)\le d_n(Y)\le C$. By Lemma~\ref{sample-projection},
\[
 \lambda(F;Y)\le C+2C^2\sqrt{\frac{r}{m}}\le C+2C^2\sqrt{\frac{s}{m}}\le2C.
\]
Choose a projection $R:Y\to F$ with $\|R\|\le2C+1$. If $F=\{0\}$, take $R=0$. Define
\[
                            S=I-P+RP.
\]
Every $x\in X$ has a unique decomposition $x=z+y$ with $z\in\ker P$ and $y\in Y$. Since $R^2=R$,
\[
 S(z+y)=z+Ry,\quad S^2(z+y)=z+R^2y=S(z+y).
\]
Thus $\operatorname{ran}S=\ker P\oplus F$. For $x\in E$ we have $Px\in F$, whence
\[
 Sx=x-Px+R(Px)=x\quad(x\in E).
\]
Since $\ker P$ is isomorphic to $X/Y$, the rank and norm satisfy
\[
 \rk S=\dim(X/Y)+\dim F,\quad
 \|S\|\le1+K+(2C+1)K.
\]
If $\operatorname{codim}Y_n\le\varphi(n)$, then
\[
 \rk S\le s+\varphi(s+\lceil4C^2s\rceil),\quad \|S\|\le1+(2C+2)K.
\]
For a fixed space $X$, choose one admissible $Y_n$ for each $n$ and take $\varphi(n)=\operatorname{codim}Y_n$. The rank bound then depends only on $s$. This proves the UAP with projections.

In infinite dimension let $S_E=S$ for $E\ne\{0\}$ and $S_0=0$. We can take $\lambda=1+(2C+2)K$ in infinite dimension and $\lambda=1$ in finite dimension. To verify the BAP, let $A$ be a finite $\eta$-net in a nonempty compact set $K_0\subseteq X$. Whenever $E\supseteq\operatorname{span}A$, we have $S_E a=a$ for every $a\in A$. For each $x\in K_0$ choose $a\in A$ with $\|x-a\|\le\eta$. Then $\|S_E x-x\|\le(1+\lambda)\|x-a\|$, so
\[
 \sup_{x\in K_0}\|S_E x-x\|\le(1+\lambda)\eta .
\]
Directing the finite-dimensional subspaces by inclusion and letting $\eta\downarrow0$ proves the BAP. Every asymptotically Hilbertian space is superreflexive~\cite{JS12}. Thus $X$ is reflexive and has the AP, so $X$ has the MAP by~\cite{Groth52}.

\end{proof}

The rank bound in Theorem~\ref{cah-main} is polynomial in $\dim E$ whenever the codimensions grow at most polynomially.

\begin{corollary}\label{polynomial-rank}
Suppose an infinite-dimensional CAH space with constants $C,K$ admits witnesses with $\operatorname{codim}Y_n\le An^\alpha$, where $A>0$ and $\alpha\ge0$. For every $s$-dimensional subspace $E$ with $s\ge1$ there is a projection $S_E$ such that
\[
 S_E|_E=I_E,\quad \|S_E\|\le1+(2C+2)K,\quad
 \rk S_E\le s+A(2+4C^2)^\alpha s^\alpha.
\]
\end{corollary}
\begin{proof}
Apply Theorem~\ref{cah-main} with $\varphi(n)=An^\alpha$ and use $s+\lceil4C^2s\rceil\le (2+4C^2)s$ together with the norm estimate in the proof.
\end{proof}

The projection estimate also distinguishes the AH and CAH conditions.
\begin{proof}[Proof of the last assertion of Theorem~\ref{cah-main}]
An asymptotically Hilbertian space without the AP was constructed in~\cite[Section~2]{CGJ}. For completeness we explain why a real example $V$ suffices for the complex assertion. Equip $E_0=V+iV$ with the norm
\[
      \|x+iy\|=\sup_{\theta\in\R}\|x\cos\theta-y\sin\theta\|_V .
\]
Consider the real-linear maps $J:V\to E_0$ and $D:E_0\to V$ defined by $Jx=x+i0$ and $D(x+iy)=x$. Both have norm one and $DJ=I_V$. For any complex-linear finite-rank operator $T$ on $E_0$,
\[
 \rk_{\R}(DTJ)\le\dim_{\R}T(E_0)=2\rk_{\C}T .
\]
Since $DTJ-I_V=D(T-I_{E_0})J$, for any nonempty compact set $K\subseteq V$ we have
\[
 \sup_{x\in K}\|DTJx-x\|_V\le
 \sup_{z\in J(K)}\|Tz-z\|_{E_0}.
\]
Since $J(K)$ is compact, the AP on $E_0$ would imply the AP on $V$, a contradiction.

For each $n$ choose a finite-codimensional real subspace $W\subseteq V$ with $d_{2n}(W)\le C$. Let $U\subseteq W+iW$ have complex dimension $n$ and choose a basis $(x_j+iy_j)_{j=1}^n$ of $U$. Then
\[
 U\subseteq F+iF,\quad F=\operatorname{span}_{\R}\{x_j,y_j:1\le j\le n\},
 \quad \dim_{\R}F\le2n.
\]
Choose a Euclidean norm on $F$ with $\|x\|_V\le|x|\le2C\|x\|_V$. Equip $F+iF$ with the Hilbert norm $(|x|^2+|y|^2)^{\frac{1}{2}}$ induced by this real inner product. By the Cauchy--Schwarz Inequality and the bound $\max\{\|x\|_V,\|y\|_V\}\le\|x+iy\|$, we obtain
\[
      \|x+iy\|\le (|x|^2+|y|^2)^{\frac{1}{2}}\le 2\sqrt 2 C\|x+iy\| .
\]
Consequently $d_n(W+iW)\le2\sqrt2 C$. Since $\dim_{\C}(E_0/(W+iW))=\dim_{\R}(V/W)<\infty$, the complexification is asymptotically Hilbertian.

If $E_0$ were CAH, the preceding projection estimate would imply the BAP and hence the AP. This answers Problem~\ref{prob-cah} in the negative.
\end{proof}

\section{Finite tests for nest approximation}\label{s-app}

Proposition~\ref{transfer} bounds the rank in terms of the dimension, distortion and approximation error. Here we fix a nest $\F$ and a finite-dimensional subspace $E$ and allow the rank bound to depend on both. The question is whether one bound works for every finite list of constraints $Sx\in Y$ with $x\in Y\in\F$. For a reflexive space with the AP, each list separately admits a solution, as we show after Proposition~\ref{flag}.

For the trivial nest, the following lemma is precisely Grothendieck's Theorem on the equivalence of the AP and the MAP on reflexive spaces~\cite{Groth52}. We include the proof for a prescribed nest (see also~\cite[Section~1]{FJ}).

\begin{lemma}\label{contractive-nest}
Let $X$ be reflexive, let $\F$ be a nest in $X$, and put
\[
 \mathcal D=\{S\in\A(\F):\rk S<\infty\}.
\]
If $I$ belongs to the closure of $\mathcal D$ for the topology of uniform convergence on compact sets, then $I$ belongs to the closure of the operator-norm unit ball of $\mathcal D$ for the same topology.
\end{lemma}
\begin{proof}

Otherwise, the separation form of the Hahn--Banach Theorem gives a linear functional $\Phi$ on $\mathcal L(X)$, continuous for this topology, such that
\[
 \Re\Phi(I)>c:=\sup\{|\Phi(S)|:S\in\mathcal D,\ \|S\|\le1\},
\]
since the ball is balanced. Let $K=B_X\times B_{X^*}$, with the weak topology on $B_X$ and the weak-star topology on $B_{X^*}$. By reflexivity and the Banach--Alaoglu Theorem, $K$ is compact. For $S\in\mathcal D$, the function $(x,f)\mapsto f(Sx)$ is continuous because $S$ has finite rank. Its supremum norm is $\|S\|$, so this map identifies $\mathcal D$ isometrically with a subspace of $C(K)$. By the Hahn--Banach Theorem, $\Phi|_{\mathcal D}$ extends to $C(K)$ with norm $c$. The Riesz Representation Theorem for $C(K)$ gives a complex measure $\mu$ on $K$ with $|\mu|(K)=c$ and
\[
 \Phi(S)=\int_K f(Sx)\,d\mu(x,f)\quad(S\in\mathcal D).
\]
For Borel $B\subseteq K$ define $\nu(B)\in X^{**}=X$ by
\[
 g(\nu(B))=\int_B g(x)\,d\mu(x,f)\quad(g\in X^*).
\]
Since $\|\nu(B)\|\le|\mu|(B)$, the measure $\nu$ is countably additive in norm with variation $|\nu|\le|\mu|$. By the Radon--Nikodym property of reflexive spaces, there exists $u\in L_1(|\mu|;X)$ such that for every Borel set $B$,
\[
 \nu(B)=\int_B u\,d|\mu|,\quad
 |\nu|(B)=\int_B\|u\|\,d|\mu|\le|\mu|(B).
\]
The variation formula holds for simple densities by partitioning $B$ into sets of constancy. It passes to the $L_1$ limit since the variation of the difference of two such measures is at most the $L_1$ distance between their densities. Thus $\|u\|\le1$ almost everywhere. For $T\in\mathcal L(X)$ put
\[
 \Psi(T)=\int_K f(Tu(x,f))\,d|\mu|(x,f).
\]
The integrand is measurable for simple $u$ and hence for Bochner measurable $u$ by almost everywhere approximation. Its modulus is at most $\|T\|\|u(x,f)\|$, so $|\Psi(I)|\le c$. For $T=y\otimes g$, integrate the scalar measure identity $g(u)\,d|\mu|=g(x)\,d\mu$ against $(x,f)\mapsto f(y)$ to obtain
\[
 \Psi(T)=\int_K f(y)g(u(x,f))\,d|\mu|(x,f)
 =\int_K f(y)g(x)\,d\mu(x,f).
\]
By linearity $\Psi=\Phi$ on $\mathcal D$.

We next verify continuity of $\Psi$ for uniform convergence on compact sets. Take simple functions $u_0=0,u_1,\ldots$ with $\|u-u_j\|_{L_1(|\mu|;X)}\le2^{-j}$ for $j\ge1$. Write each difference $u_j-u_{j-1}$ as a finite sum of terms $v_i\mathbf1_{B_i}$ with disjoint sets within that difference. Enumerating the terms in order, we have
\[
 \sum_i\|v_i\|\,|\mu|(B_i)=\sum_{j\ge1}\|u_j-u_{j-1}\|_{L_1(|\mu|;X)}<\infty.
\]
Set $h_i(y)=\int_{B_i} f(y)\,d|\mu|(x,f)$, so $\|h_i\|\le|\mu|(B_i)$. Passage to the $L_1$ limit in the integral for $\Psi$ yields
\[
 \Psi(T)=\sum_i h_i(Tv_i),\quad \sum_i\|h_i\|\|v_i\|<\infty.
\]
By the rescaling in the proof of Proposition~\ref{factor}, there are a compact set $K_0\subseteq X$ and a constant $C$ such that $|\Psi(T)|\le C\sup_{z\in K_0}\|Tz\|$. Consequently $\Phi(I)=\Psi(I)$ by the assumed approximation, contradicting separation.
\end{proof}

\begin{proposition}\label{flag}
Let $X$ be reflexive. Then $X$ is a Lidskii space if and only if the following condition holds for every nest $\F$. For each finite-dimensional $E\subseteq X$ there exists an integer $r=r(\F,E)$ such that for every finite list $Y_1\subseteq\cdots\subseteq Y_m$ in $\F$ and every choice of finite-dimensional subspaces
\[
 F_1\subseteq\cdots\subseteq F_m,\quad F_j\subseteq Y_j,
\]
there exists an operator $S:X\to X$ of rank at most $r$ such that
\[
 \|S\|\le2,\quad \|(S-I)|_E\|\le\frac{1}{2},\quad S(F_j)\subseteq Y_j\quad(1\le j\le m).
\]
\end{proposition}
\begin{proof}
For necessity, the Lidskii property implies nest approximation by~\cite[Theorem~3.2]{FJ}. Applying Lemma~\ref{contractive-nest} to $\F$ and using the compactness of $B_E$, we obtain a finite-rank contraction $S\in\A(\F)$ with $\|(S-I)|_E\|\le1/2$. Its rank works for every finite list.

Conversely, fix $\F,E$ and the corresponding $r$. We use weak operator compactness twice. With $r$ fixed, it lets us impose all the invariance conditions at once. With $E$ varying, it gives an operator within distance $1/2$ of the identity, whose inverse we use to remove the approximation error.

The ball of radius two in $\mathcal L(X)$ is compact in the weak operator topology. Indeed, under $S\mapsto(Sx)_{x\in X}$ it is the closed subset of linear families in the product of weakly compact balls $\prod_{x\in X}2\|x\|B_X$. Within this ball let
\[
 \mathcal D_E=\{S:\rk S\le r,\ \|(S-I)|_E\|\le\frac{1}{2}\}.
\]
The condition $\rk S\le r$ is equivalent to the vanishing of all determinants $\det[f_i(Sx_j)]$ of order $r+1$. Indeed, if $Sx_1,\ldots,Sx_{r+1}$ are linearly independent, we can extend their coordinate functionals to $X$ by the Hahn--Banach Theorem, giving determinant one. Each determinant is continuous in the weak operator topology, so the rank constraint is closed. The error constraint is closed by weak lower semicontinuity. In $\mathcal D_E$ impose the closed conditions $Sx\in Y$ for $Y\in\F$ and $x\in Y$. For finitely many such conditions order the distinct targets as $Y_1\subseteq\cdots\subseteq Y_m$. If $D_j$ is the finite set of vectors assigned to $Y_j$, take
\[
 F_j=\operatorname{span}\bigcup_{i\le j}D_i\subseteq Y_j .
\]
By hypothesis these closed sets have the finite intersection property. Compactness yields $S_E\in\mathcal D_E\cap\A(\F)$.

Direct the finite-dimensional subspaces $E$ by inclusion. Although $r$ may depend on $E$, the operators $S_E$ all lie in the ball of radius two. By weak operator compactness, a subnet $(S_{E_\alpha})$ converges in the weak operator topology to an operator $A$. For each $x\in X$ we have $x\in E_\alpha$ eventually, so weak lower semicontinuity yields
\[
 \|(I-A)x\|\le\liminf_\alpha\|(I-S_{E_\alpha})x\|\le\frac{1}{2}\|x\|
\]
along the subnet. Each $Y\in\F$ is weakly closed, so $A$ preserves $Y$. Since $\A(\F)$ is closed in the operator norm, the Neumann series yields
\[
 A\in\A(\F),\quad\|I-A\|\le\frac{1}{2},\quad
 A^{-1}=\sum_{k=0}^\infty(I-A)^k\in\A(\F) .
\]
Along the subnet, $A^{-1}S_{E_\alpha}$ tends to $I$ in the weak operator topology, since $f\circ A^{-1}\in X^*$ for every $f\in X^*$. Moreover,
\[
 A^{-1}S_{E_\alpha}\in\A(\F),\quad \rk(A^{-1}S_{E_\alpha})<\infty,\quad
 \|A^{-1}S_{E_\alpha}\|\le 2\sum_{k=0}^\infty 2^{-k}=4 .
\]
For $x_1,\ldots,x_s\in X$, the tuples $(A^{-1}S_{E_\alpha} x_i)_{i=1}^s$ converge weakly in $X^s$ to $(x_i)_{i=1}^s$. By the separation form of the Hahn--Banach Theorem, the weak and norm closures of their convex hull coincide. Hence for every $\varepsilon>0$ some finite convex combination $T$ of the operators satisfies $\max_i\|Tx_i-x_i\|<\varepsilon$. It has finite rank, belongs to $\A(\F)$ and has norm at most four. For an $\varepsilon$-net $\{x_i\}$ of a compact set $K$ we therefore have
\[
 \sup_{x\in K}\|Tx-x\|\le\varepsilon+(\|T\|+1)\varepsilon\le6\varepsilon.
\]
Thus the identity can be approximated uniformly on compact sets by finite-rank operators preserving the fixed nest $\F$. Since $\F$ was arbitrary, $X$ has the nest approximation property and, by taking $\F=\{0,X\}$, the AP. It follows from~\cite[Theorem~3.2]{FJ} that $X$ is a Lidskii space.
\end{proof}

\begin{remark}\label{individual-tests}
Suppose that $X$ is reflexive and has the AP. Each finite test admits a solution fixing $F_m+E$ pointwise. Indeed, choose a bounded projection $P$ onto $F_m+E$. Since $X$ is reflexive and has the AP, it has the MAP by~\cite{Groth52}. Applying the MAP to the compact set $\overline{P(B_X)}$, we obtain a finite-rank contraction $T$ with $\|(I-T)P\|\le1$. Then
\[
 S=T+(I-T)P,\quad S|_{F_m+E}=I|_{F_m+E},\quad \|S\|\le2 .
\]
Here the rank may depend on the finite test.

For the space $X$ and subspace $Y$ in Theorem~\ref{main}, take $\F=\{0,Y,X\}$. If the rank estimate in Proposition~\ref{flag} held for this nest and every finite-dimensional $E\subseteq X$, the proof of sufficiency would produce approximants preserving $Y$, contrary to Proposition~\ref{factor}. Thus there is a fixed $E$ for which the least admissible ranks are unbounded as the finite-dimensional subspace $F\subseteq Y$ varies, even when we impose only one invariance condition
\[
 S(F)\subseteq Y,\quad F\subseteq Y,\quad \dim F<\infty .
\]
Indeed, the targets $0$ and $X$ impose no restriction, and among the test spaces with target $Y$ it suffices to retain the largest.
\end{remark}

We conclude by showing how a failure of the trace formula on a reflexive space with the HAP can be detected by finite tests on a separable subspace. A sequence of tests is \emph{increasing} if every operator satisfying a test also satisfies all preceding tests.

\begin{corollary}\label{separable-tests}
If a reflexive space $X$ has the HAP but is not a Lidskii space, then some separable closed subspace $W\subseteq X$ with the HAP admits a nest, a fixed finite-dimensional $E\subseteq W$, and an increasing sequence of finite tests as in Proposition~\ref{flag} for which the least admissible ranks tend to infinity.
\end{corollary}
\begin{proof}
Choose a nuclear operator $T=\sum_j x_j\otimes f_j$ on $X$ with absolutely summable eigenvalues for which~\eqref{trace-eq} fails. Let
\[
 W=\overline{\operatorname{span}}\{x_j:j\ge1\}.
\]
The space $W$ is separable and reflexive and inherits the HAP. Since $T(X)\subseteq W$, the restriction to $W$ is nuclear. By the AP on both spaces,
\[
 T|_W=\sum_j x_j\otimes(f_j|_W),\quad
 \tr_W(T|_W)=\sum_j f_j(x_j)=\tr_X T .
\]
For $\lambda\ne0$, every generalized eigenvector belongs to $W$. Indeed, for the quotient map $\pi:X\to X/W$ we have $\pi T=0$, whence
\[
 (T-\lambda I)^k x=0\ \Longrightarrow\
 0=\pi(T-\lambda I)^kx=(-\lambda)^k\pi x\ \Longrightarrow\ x\in W .
\]
Thus all nonzero eigenvalues and their algebraic multiplicities agree. The restriction still violates the trace identity.

By Proposition~\ref{flag} there are a nest and a finite-dimensional subspace $E$ in $W$ such that for each $k\ge1$ some test admits no solution of rank at most $k$. Choose one such test for each $k$. To combine the first $k$ tests, assign a basis of each test subspace to its target. Order the distinct targets as $Y_1^{(k)}\subseteq\cdots\subseteq Y_{m_k}^{(k)}$ and let $D_i^{(k)}$ be the set of all basis vectors assigned to $Y_i^{(k)}$. Put
\[
 F_j^{(k)}=\operatorname{span}\bigcup_{i\le j}D_i^{(k)}
 \subseteq Y_j^{(k)}\quad(1\le j\le m_k).
\]
Since the targets are nested, the conditions $S(F_j^{(k)})\subseteq Y_j^{(k)}$ for all $j$ are equivalent to the invariance conditions in the first $k$ tests taken together. These combined tests form an increasing sequence. Each has a solution by Remark~\ref{individual-tests}, and the least admissible rank for the $k$th combined test exceeds $k$.
\end{proof}

\section*{AI Declaration}
During the preparation of this paper, the authors used  OpenAI's GPT-6 Astra and GPT-6.2 Astra to assist in developing the constructions and improve the language and exposition. Suggestions from these AI interactions were subsequently examined, reformulated, incorporated into the manuscript and independently verified by the authors. The authors take full responsibility for all mathematical content in the final manuscript.


\begin{thebibliography}{99}
\setlength{\itemsep}{4pt plus 1pt minus .5pt}
\bibitem{ACK} G. Androulakis, P. G. Casazza and D. N. Kutzarova, Some more weak Hilbert spaces, \emph{Canad. Math. Bull.} \textbf{43} (2000), 257--267.

\bibitem{BL} J. Bergh and J. L\"ofstr\"om, \emph{Interpolation Spaces. An Introduction}, Grundlehren der mathematischen Wissenschaften, vol. 223, Springer, Berlin, 1976.

\bibitem{B} J. Bourgain, The metrical interpretation of superreflexivity in Banach spaces, \emph{Israel J. Math.} \textbf{56} (1986), 222--230.

\bibitem{CS26} G. Cai and L. Sun, Approximation properties of Banach space pairs and quotients of $\ell_p$, preprint, 2026, \href{https://arxiv.org/abs/2611.40430}{arXiv:2611.40430}.

\bibitem{CGJ} P. G. Casazza, C. L. Garc\'ia and W. B. Johnson, An example of an asymptotically Hilbertian space which fails the approximation property, \emph{Proc. Amer. Math. Soc.} \textbf{129} (2001), 3017--3023.

\bibitem{Davie} A. M. Davie, The approximation problem for Banach spaces, \emph{Bull. London Math. Soc.} \textbf{5} (1973), 261--266.

\bibitem{Enflo} P. Enflo, A counterexample to the approximation problem in Banach spaces, \emph{Acta Math.} \textbf{130} (1973), 309--317.

\bibitem{E} J. A. Erdos, Operators of finite rank in nest algebras, \emph{J. London Math. Soc.} \textbf{43} (1968), 391--397.

\bibitem{FJ15} T. Figiel and W. B. Johnson, The dual form of the approximation property for a Banach space and a subspace, \emph{Studia Math.} \textbf{231} (2015), 287--292.

\bibitem{FJ} T. Figiel and W. B. Johnson, The Lidskii trace property and the nest approximation property in Banach spaces, \emph{J. Funct. Anal.} \textbf{271} (2016), 566--576.

\bibitem{Groth52} A. Grothendieck, R\'esum\'e des r\'esultats essentiels dans la th\'eorie des produits tensoriels topologiques et des espaces nucl\'eaires, \emph{Ann. Inst. Fourier (Grenoble)} \textbf{4} (1952), 73--112.

\bibitem{Groth} A. Grothendieck, \emph{Produits tensoriels topologiques et espaces nucl\'eaires}, Mem. Amer. Math. Soc., no.~16, American Mathematical Society, Providence, RI, 1955.

\bibitem{Groth56} A. Grothendieck, La th\'eorie de Fredholm, \emph{Bull. Soc. Math. France} \textbf{84} (1956), 319--384.

\bibitem{GSS26} J. Guo, L. Sun and Y. Sun, Slow Hilbertian distortion, finite-dimensional decompositions, and hereditary approximation, preprint, 2026, \href{https://arxiv.org/abs/2612.20015}{arXiv:2612.20015}.

\bibitem{H} S. Heinrich, Ultraproducts in Banach space theory, \emph{J. Reine Angew. Math.} \textbf{313} (1980), 72--104.

\bibitem{J11} W. B. Johnson, Answer to \emph{$\operatorname{tr}(ab)=\operatorname{tr}(ba)$, part 2}, MathOverflow, October 23, 2011, \href{https://mathoverflow.net/questions/76604/trab-trba-part-2#78920}{answer 78920}.

\bibitem{J17} W. B. Johnson, \emph{Approximation properties of a Banach space and its subspaces}, Positivity 2017, \href{https://www.math.ualberta.ca/~vtroitsky/positivity2017/talks/Johnson.pdf}{conference slides}.

\bibitem{JKMR} W. B. Johnson, H. K\"onig, B. Maurey and J. R. Retherford, Eigenvalues of $p$-summing and $\ell_p$-type operators in Banach spaces, \emph{J. Funct. Anal.} \textbf{32} (1979), 353--380.

\bibitem{JS12} W. B. Johnson and A. Szankowski, Hereditary approximation property, \emph{Ann. of Math.} (2) \textbf{176} (2012), 1987--2001.

\bibitem{JS14} W. B. Johnson and A. Szankowski, The trace formula in Banach spaces, \emph{Israel J. Math.} \textbf{203} (2014), 389--404.

\bibitem{KMT} E. G. Katsoulis, R. L. Moore and T. T. Trent, Interpolation in nest algebras and applications to operator corona theorems, \emph{J. Operator Theory} \textbf{29} (1993), 115--123.

\bibitem{LNP} J. R. Lee, A. Naor and Y. Peres, Trees and Markov convexity, \emph{Geom. Funct. Anal.} \textbf{18} (2009), 1609--1659.

\bibitem{Lidskii} V. B. Lidskii, Nonselfadjoint operators with a trace, \emph{Dokl. Akad. Nauk SSSR} \textbf{125} (1959), 485--487 (Russian).

\bibitem{LT} J. Lindenstrauss and L. Tzafriri, On the complemented subspaces problem, \emph{Israel J. Math.} \textbf{9} (1971), 263--269.

\bibitem{LT76} J. Lindenstrauss and L. Tzafriri, The uniform approximation property in Orlicz spaces, \emph{Israel J. Math.} \textbf{23} (1976), 142--155.

\bibitem{Mascioni} V. Mascioni, On Banach spaces isomorphic to their duals, \emph{Houston J. Math.} \textbf{19} (1993), 27--38.

\bibitem{Pisier} G. Pisier, \emph{The Volume of Convex Bodies and Banach Space Geometry}, Cambridge Tracts in Mathematics, vol. 94, Cambridge University Press, Cambridge, 1989.

\bibitem{Reinov} O. I. Reinov, On the distribution of eigenvalues of nuclear operators, \emph{Funct. Anal. Appl.} \textbf{58} (2024), 344--346.

\bibitem{Sp} N. K. Spanoudakis, Generalizations of certain nest algebra results, \emph{Proc. Amer. Math. Soc.} \textbf{115} (1992), 711--723.

\bibitem{Sz09} A. Szankowski, Three-space problems for the approximation property, \emph{J. Eur. Math. Soc.} \textbf{11} (2009), 273--282.
\end{thebibliography}
\end{document}